\documentclass[11pt]{amsart}
\usepackage[letterpaper,margin=1.08in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage{microtype,enumitem}
\DeclareMicrotypeSet[expansion]{normalbody}{encoding={T1},size={normalsize}}
\UseMicrotypeSet[expansion]{normalbody}
\usepackage[svgnames]{xcolor}
\usepackage{hyperref}
\usepackage{orcidlink}
\hypersetup{colorlinks=true,allcolors=Navy,breaklinks=true,
  pdfauthor={Xiang Fan},
  pdftitle={Generalized Whittaker models and the homological dimension of type II theta lifting},
  pdfkeywords={Local theta correspondence, generalized Whittaker models, nilpotent orbits, Schwartz homology, projective dimension}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{example}[theorem]{Example}

\title[Whittaker models and theta homology]
  {Generalized Whittaker models and the\\
   homological dimension of type II theta lifting}

\author[Xiang Fan]{Xiang Fan\,{\protect\normalsize\orcidlink{0000-0003-2141-6657}}}
\address{School of Mathematics, Sun Yat-sen University, Guangzhou 510275, China}
\email{\href{mailto:fanx8@mail.sysu.edu.cn}{fanx8@mail.sysu.edu.cn}}


\ifdefined\pdfglyphtounicode
\pdfglyphtounicode{arrowhookleft}{02D3}
\pdfglyphtounicode{braceex}{23AA}
\pdfglyphtounicode{braceleftBig}{007B}
\pdfglyphtounicode{braceleftBigg}{007B}
\pdfglyphtounicode{braceleftbig}{007B}
\pdfglyphtounicode{braceleftbigg}{007B}
\pdfglyphtounicode{braceleftbt}{23A9}
\pdfglyphtounicode{braceleftmid}{23A8}
\pdfglyphtounicode{bracelefttp}{23A7}
\pdfglyphtounicode{bracerightBig}{007D}
\pdfglyphtounicode{bracerightbig}{007D}
\pdfglyphtounicode{bracerightbigg}{007D}
\pdfglyphtounicode{bracerightbt}{23AD}
\pdfglyphtounicode{bracerightmid}{23AC}
\pdfglyphtounicode{bracerighttp}{23AB}
\pdfglyphtounicode{bracketleftbig}{005B}
\pdfglyphtounicode{bracketleftbigg}{005B}
\pdfglyphtounicode{bracketleftbt}{23A3}
\pdfglyphtounicode{bracketleftex}{23A2}
\pdfglyphtounicode{bracketlefttp}{23A1}
\pdfglyphtounicode{bracketrightbig}{005D}
\pdfglyphtounicode{bracketrightbigg}{005D}
\pdfglyphtounicode{bracketrightbt}{23A6}
\pdfglyphtounicode{bracketrightex}{23A5}
\pdfglyphtounicode{bracketrighttp}{23A4}
\pdfglyphtounicode{circleplusdisplay}{2A01}
\pdfglyphtounicode{circleplustext}{2A01}
\pdfglyphtounicode{hatwide}{02C6}
\pdfglyphtounicode{integraldisplay}{222B}
\pdfglyphtounicode{integraltext}{222B}
\pdfglyphtounicode{logicalandtext}{22C0}
\pdfglyphtounicode{mapsto}{007C}
\pdfglyphtounicode{parenleftBig}{0028}
\pdfglyphtounicode{parenleftBigg}{0028}
\pdfglyphtounicode{parenleftbig}{0028}
\pdfglyphtounicode{parenleftbigg}{0028}
\pdfglyphtounicode{parenleftbt}{239D}
\pdfglyphtounicode{parenlefttp}{239B}
\pdfglyphtounicode{parenrightBig}{0029}
\pdfglyphtounicode{parenrightBigg}{0029}
\pdfglyphtounicode{parenrightbig}{0029}
\pdfglyphtounicode{parenrightbigg}{0029}
\pdfglyphtounicode{parenrightbt}{23A0}
\pdfglyphtounicode{parenrighttp}{239E}
\pdfglyphtounicode{productdisplay}{220F}
\pdfglyphtounicode{producttext}{220F}
\pdfglyphtounicode{radicalBig}{221A}
\pdfglyphtounicode{radicalbig}{221A}
\pdfglyphtounicode{summationdisplay}{2211}
\pdfglyphtounicode{summationtext}{2211}
\pdfglyphtounicode{tildewide}{02DC}
\pdfglyphtounicode{uniondisplay}{22C3}
\pdfglyphtounicode{vextendsingle}{007C}
\fi

\begin{document}
\begin{abstract}
We disprove the uniform form of Conjecture~5.2 in the 2025
Kunming problem list and give a sharp correction.
For type~II theta lifting from
$\operatorname{GL}_n(F)$ to $\operatorname{GL}_m(F)$ with
$F=\mathbb R$ or $\mathbb C$ and $n\leqslant m$, we classify
the nilpotent orbit pairs for which generalized
Whittaker models transfer naturally from the source contragredient
to the full lift.
All source orbits admit transfer if and only if
$m\geqslant2n-1$. In this range adding a column of height $m-n$
also transfers Whittaker support. For smaller $m$, transfer can fail
even if the target orbit may depend on the input.

For $n,m\geqslant1$ in either order, the model at a nilpotent
matrix $x$ on $F^m$ occurs in theta homology for some irreducible
input if and only if $\operatorname{rank}x\leqslant n$.
As the input varies, the degrees of occurrence then fill the
interval from zero to $h(h+1)/2$ over $\mathbb R$ and to
$\lfloor d^2/4\rfloor$ over $\mathbb C$, where
$d=\max(2n-m-\operatorname{rank}x^2,0)$ and $h=\lfloor d/2\rfloor$.
One pair of infinitesimal characters suffices for all these occurrences.
At $x=0$ the endpoint is the projective dimension of the polynomial
Gaussian module. This answers an archimedean analogue of a question
of Chen, Li, Long, Tang and Zou. For $n\leqslant m$, passage to the
small lift preserves the model at $x$ for every irreducible unitary
input exactly when $d\leqslant1$, that is, when the model cannot
occur in degree one.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

Let $G_j:=\operatorname{GL}_j(F)$ for $F=\mathbb R$ or $\mathbb C$.
For $n>m$, Geng and Xue \cite[p.~2, Theorem~1.2 with $t=n$]{GX}
show that theta lifting from $G_n$ to $G_m$ has vanishing
Euler--Poincar\'e characteristic for every input. Which degrees can contribute
for a given nilpotent orbit of $G_m$?

\subsection{The degrees of occurrence}

We work with \emph{Casselman--Wallach representations}
\cite[\S2.1]{GX} and write $\pi^\vee$ for the \emph{smooth
contragredient} of $\pi$ \cite[\S2, first paragraph]{GK}.
For the matrix action \eqref{eq:matrix-action}
\cite[\S4, p.~12]{GX}, the $i$-th
\emph{theta homology} is the \emph{Schwartz homology}
$\Theta_i(\pi):=H_i^{\mathcal S}(G_n,\omega_{n,m}\widehat\otimes
\pi^\vee)$ \cite[Definition~5.12]{CS}, with completed projective
tensor product. The \emph{full theta lift} is
$\Theta_{n,m}(\pi):=\Theta_0(\pi)$, also written $\Theta(\pi)$ \cite[Theorem~1.1]{GX}.

For a nilpotent matrix $x$ of Jordan type $\mu\vdash m$,
the \emph{generalized Whittaker model} $\operatorname{Wh}_\mu(X)$
is the space of continuous Whittaker functionals on $X$ for
the covector $-x$ under the trace pairing, with additive
character $t\mapsto\exp(2\pi i\operatorname{Re}t)$
\cite[Definition~2.5.1\textup{(ii)--(iii)}]{GGS}. The orbit occurs if this
space is nonzero. An \emph{infinitesimal character} specifies
the scalar action of the center of the complexified enveloping
algebra. Put
\[
 B_{\mathbb R}(d):=\binom{\lfloor d/2\rfloor+1}{2},\qquad
 B_{\mathbb C}(d):=\lfloor d^2/4\rfloor,\qquad t_+:=\max(t,0).
\]

\begin{theorem}\label{thm:profile}
Let $n,m\geqslant1$ in either order and let $x$ be nilpotent
of type $\mu$ on $F^m$. For $i\geqslant0$ there is an
irreducible representation $\pi$ of $G_n$ with
$\operatorname{Wh}_\mu(\Theta_i(\pi))\ne0$ if and only if
\begin{equation}\label{eq:profile}
 \operatorname{rank}x\leqslant n,\qquad
 i\leqslant B_F\bigl((2n-m-\operatorname{rank}x^2)_+\bigr).
\end{equation}
For fixed $n,m$ all such pairs $(\mu,i)$ can be realized
with a single infinitesimal character on the source and a
single infinitesimal character on the target.
\end{theorem}

The input may depend on $(\mu,i)$. For any fixed degree in the
range of the theorem, one irreducible input realizes all
permitted orbits
(Corollary~\ref{cor:maximum}). In particular, for $n>m$ every
orbit occurs in degree zero despite the vanishing alternating sum.

At $x=0$ the model is the entire continuous dual of the homology
group. Hence $B_F((2n-m)_+)$ is the highest degree in which theta
homology can be nonzero. A character attains this bound
(Theorem~\ref{thm:bound}). For $n=m\geqslant2$ the
\emph{regular orbit}, with one Jordan block, occurs in degrees
zero and one and in no others.

\subsection{Passage to the small lift}

Suppose $m\geqslant n$ and $\pi$ is irreducible. The full lift
is nonzero by \eqref{eq:square}. Its unique irreducible quotient
is the \emph{small theta lift} $\theta_{n,m}(\pi)$, or $\theta(\pi)$
\cite[\S2.2]{GX}. Write $N_\pi$ for the kernel. We call $\pi$
\emph{unitary} if it consists of the smooth vectors in an
irreducible unitary representation. We order the occurring
partitions by \emph{dominance}, writing $\alpha\preceq\beta$
if every initial row sum of $\alpha$ is at most the corresponding
sum of $\beta$.

\begin{theorem}\label{thm:kernel}
Let $m\geqslant n\geqslant1$ and let $x$ be nilpotent of type
$\mu$ on $F^m$. The natural inclusion
\[
  \operatorname{Wh}_\mu(\theta(\pi))\longrightarrow
                         \operatorname{Wh}_\mu(\Theta(\pi))
\]
is an isomorphism for every unitary $\pi$ if and only if
$2n-m-\operatorname{rank}x^2\leqslant1$.
If $\delta=2n-m\geqslant2$, a single unitary input gives
failure at every excluded orbit. For this input $N_\pi$ has
largest partition $(\delta,2^{m-n})$ in dominance order.
\end{theorem}

The orbits at which this inclusion can be proper are exactly
those that can occur in degree one. At zero we obtain irreducibility
for all unitary inputs precisely when $m\geqslant2n-1$.
Sufficiency also follows from Chen, Li, Long, Tang and Zou
\cite[Theorem~4.7]{CLLTZ} (see Corollary~\ref{cor:boundary}
and the discussion that follows). At $m=2n-2$ only the trivial
unitary input has reducible full lift. Without unitarity the
maximal orbits in dominance order can change even when all
higher homology vanishes
(Example~\ref{ex:gap}).

\subsection{Uniform transfer from the source}

Conjecture~5.2 of the Kunming problem list
\cite[pp.~8--9]{OP} proposes, for $n\leqslant m$, an isomorphism
\begin{equation}\label{eq:transfer}
 \operatorname{Wh}_{\mu}\bigl(\Theta_{n,m}(\pi)\bigr)
      \cong \operatorname{Wh}_{\lambda}(\pi^\vee)
\end{equation}
and a corresponding identity for maximal orbits. It leaves
$\lambda\mapsto\mu$ implicit. We ask which pairs give
\eqref{eq:transfer} independently of the input.
Section~\ref{sec:covers} treats the double covers. Write $\ell(\lambda)$ for the number of rows and add
partitions row by row, padding with zeros.

\begin{theorem}\label{thm:pair}
Let $1\leqslant n\leqslant m$, $r=m-n$, $\lambda\vdash n$ and
$\mu\vdash m$. The following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)},ref=\roman*]
\item\label{item:dimensions}
The two spaces in \eqref{eq:transfer} have the same dimension for
every irreducible Casselman--Wallach representation $\pi$ of $G_n$.
\item\label{item:transfer}
There is an isomorphism \eqref{eq:transfer} natural in all
Casselman--Wallach representations $\pi$ of $G_n$.
\item\label{item:diagrams}
One has $\mu=\lambda+(1^r)$ and either $\ell(\lambda)\leqslant r$
or $\ell(\lambda)=r+1$ with $\lambda_{r+1}=1$.
\end{enumerate}
\end{theorem}

Chen and Cheng \cite[Proposition~3.1]{CC} proved
\textup{(\ref{item:dimensions})} for the regular pair
$\lambda=(n)$, $\mu=(n+1)$. At the other extreme, the zero
orbit $\lambda=(1^n)$ determines the uniform range.
Every source orbit has a partner if and only if $m\geqslant2n-1$.
At equality only $(1^n)$ needs the second alternative in
\textup{(\ref{item:diagrams})}.

Below the threshold even a choice depending on the input can
fail. For one irreducible input the source model at zero has
dimension $n$, while the only finite positive dimension on the
target is $\lceil m/2\rceil<n$ (Corollary~\ref{thm:range}).

For example, take the standard representation $V$ when $n=m=2$.
The model of $V^\vee$ at zero has dimension two. On the target
the regular model is a line and the model at zero is infinite
dimensional. Over $\mathbb R$ the kernel of
$\Theta(V)\to V^\vee$ is irreducible and isomorphic to
$\Theta_1(V)$. Its contributions in degrees zero and one
cancel (Section~\ref{sec:two}).

For type~I pairs, Gomez and Zhu \cite[condition~(1.4) and
Theorem~1.1]{GZ} proved transfer when the source orbit is
obtained from an injective map between the two spaces. They
anticipated a type~II analogue \cite[Remark~2.2]{GZ}.
For our general linear groups the analogous construction uses
maps $A\colon F^n\to F^m$ and $B\colon F^m\to F^n$, both of
rank $n$, with $BA$ of type $\lambda$ and $AB$ of type $\mu$.
This gives exactly the first alternative in
\textup{(\ref{item:diagrams})} (Section~\ref{sec:pairs}).
The second alternative has no such factorization.

\subsection{Why the rank of the square enters}

All three proofs use the same descent formula. To state it,
we take the coefficient $E$ as the variable and write
\[
 T_i^{n,m}(E):=H_i^{\mathcal S}
              (G_n,\omega_{n,m}\widehat\otimes E),\qquad
 \Theta_i(\pi)=T_i^{n,m}(\pi^\vee).
\]
The functor $T_i^{n,m}$, abbreviated to $T_i$, is covariant
in $E$. Write $K_j$ for $\operatorname O(j)$ or
$\operatorname U(j)$ according to the field. For
Casselman--Wallach $E$, Geng and Xue \cite[Theorem~1.1]{GX}
proved that the homology groups $T_i(E)$ are Hausdorff
Casselman--Wallach representations and vanish for
$i>\dim_{\mathbb R}(G_n/K_n)$.

We first take the \emph{Whittaker quotient} $\mathsf J_\mu$
of the oscillator representation $\omega_{n,m}$. This is
the quotient of Gomez, Gourevitch and Sahi for $-x$
\cite[Definition~2.15(iii)]{GGS2}. Its continuous dual is the
model at $x$. The \emph{reductive centralizer} of the
target $\mathfrak{sl}_2$-triple is the product of the general
linear groups acting on rows of each fixed length. In its
action we include the square root of the absolute Jacobian
in each change of variables (Section~\ref{sec:whit}).

If $a=\operatorname{rank}x>n$, the quotient of the oscillator
vanishes. Otherwise, delete the first column of $\mu$ and
add $s=n-a$ rows of length one to obtain $\lambda\vdash n$.
Let $b$ count the rows of length one in $\mu$. Theorem~\ref{thm:descent} gives
\[
 \mathsf J_\mu(T_i^{n,m}(E))\cong
 H_i^{\mathcal S}\bigl(G_s,\omega_{s,b}\widehat\otimes
                                  \mathsf J_\lambda(E)\bigr).
\]
Here $G_s$ acts on the added rows. The isomorphism respects
the action of the entire reductive centralizer.
In degree zero, Corollary~\ref{cor:coefficients} transfers a
coefficient by theta lifting in the reverse direction, as in
the type~I formula of Gomez and Zhu \cite[Theorem~3.7(b)]{Zhu19}.

When all rows of $\mu$ have the same length $k\geqslant2$, this gives the
\emph{generalized Shalika model} in every degree
(Corollary~\ref{cor:rectangle}). In equal ranks and degree
zero, the case $k=2$ with a character recovers Geng's period
identity \cite[Theorem~7.5]{Geng}. For all $k$ in equal ranks
the determinant twists agree with Zhang's nonarchimedean
formula \cite[Theorem~1.1]{Zhang}.

Counting boxes in the first two columns gives
\[
 b=m-2a+\operatorname{rank}x^2,\qquad
 2s-b=2n-m-\operatorname{rank}x^2 .
\]
Thus the bound in \eqref{eq:profile} is precisely the bound
at zero for $(s,b)$. Two difficulties remain. First, the
restriction of $\mathsf J_\lambda(E)$ to $G_s$ need not be
\emph{admissible}. Admissibility would require every irreducible
representation of $K_s$ to occur with finite multiplicity. Second, to prove
sharpness we need a coefficient attaining the smaller bound
that actually comes from $G_n$.

For the upper bound we fix an irreducible representation
of $K_m$, or \emph{compact type}, and resolve its multiplicity
space in the oscillator over the polynomial ring on all
symmetric or Hermitian matrices. The ring acts through the
Gram matrix $yy^*$, where $*$ is transpose over $\mathbb R$
and conjugate transpose over $\mathbb C$. We then replace
this ring by the restrictions of \emph{Schwartz
functions} to the positive semidefinite cone. These are smooth
functions on the ambient space, rapidly decreasing with all
their derivatives, taken modulo those vanishing on the cone.
The resolution remains exact, including at the boundary
(Section~\ref{sec:cmp}).
On each free term we integrate against a power of the determinant
to solve the dual cocycle equation in positive degrees. This
step requires no admissibility. If the complexified Gram map
$y\mapsto yy^*$ has $d$ coordinates and its zero fibre has
codimension $c$, the resolution has length at most $d-c$.

For the reverse inequality a character attains the bound
at zero for $(s,b)$. Inducing from a block triangular subgroup
of $G_n$ realizes that character on the added rows. We then
obtain every lower degree without changing the infinitesimal
character (Section~\ref{sec:degrees}).

For unitary inputs, the multiplicity of any irreducible
constituent in $N_\pi$ is the alternating sum of its
multiplicities in positive degrees, starting with degree one.
When $2n-m\geqslant2$, the largest orbit allowed in degree one
cannot occur in any higher degree. We realize it on a unitary
input. Its contribution survives in $N_\pi$, giving a single
counterexample for all excluded orbits in
Theorem~\ref{thm:kernel} (Section~\ref{sec:kernel}).

For Theorem~\ref{thm:pair} we ask when the smaller pair
returns the source model for every input. This happens only
for $s=0$ or $s=b=1$. In the latter case we identify
$\omega_{1,1}$ with the Schwartz functions on $F^\times$
under left and right translation (Lemma~\ref{lem:mellin}).
Here all derivatives of the extension by zero must vanish
at the origin.

\subsection{Homological dimension and projectivity}

The descent formula also computes a derived functor. For every
Casselman--Wallach coefficient $E$ there is a surjection
$\widetilde E\to E$ in the same category such that the map
$T_i(\widetilde E)\to T_i(E)$ is zero for every $i>0$
(Proposition~\ref{prop:efface}). Consequently the
$\mathsf J_\mu T_i$, viewed as functors to vector spaces,
are the left derived functors of $\mathsf J_\mu T_0$.
For every orbit satisfying the rank condition,
\eqref{eq:profile} gives the \emph{homological dimension} of
$\mathsf J_\mu T_0$, the largest index of a nonzero derived
functor. For $n\leqslant m$ this functor in degree zero is
exact at a given orbit precisely when passage to the small
lift preserves its model for every unitary input.

At zero, the same number is the \emph{projective dimension},
or shortest length of a projective resolution, of the
\emph{polynomial Gaussian module} on the matrix space
(Theorem~\ref{thm:bound}). Its elements are polynomials in the
real coordinates of $y$ times $\exp(-\operatorname{tr}(yy^*))$.
We take all modules for the complexified Lie algebra of $G_n$
with a compatible locally finite $K_n$-action
\cite[Definition~2.2.1]{AGS}, without requiring admissibility.
In particular, Corollary~\ref{cor:exactness} gives
\[
 T_0^{n,m}\text{ is exact}\quad\Longleftrightarrow\quad
 \text{the polynomial Gaussian module is projective}
 \quad\Longleftrightarrow\quad m\geqslant2n-1 .
\]

For $n\leqslant m$ the threshold for exactness is also the threshold for
uniform transfer from every source orbit and for irreducibility
on all unitary inputs. Theorem~\ref{thm:cmp} compares the
homology of the polynomial and smooth models in every degree.

For archimedean type~I pairs Lang gave sufficient conditions
for projectivity of the oscillator module on the smaller member
\cite[Theorem~6.1]{Lang}. For type~II pairs with
$n\leqslant m$ over nonarchimedean local fields of characteristic
zero, Adams, Prasad and Savin
\cite[Question~6.3]{APS} asked whether the smooth Weil
representation is projective as a $G_n$-module. For $n=m=2$,
Huajian Xue \cite[Theorem~2.11 and Corollary~2.12]{Xue} used the
reducibility of the full lift of the trivial representation to
give a negative answer. Chen, Li, Long, Tang and Zou
\cite[Theorem~1.10]{CLLTZ} determined the exact threshold
$m\geqslant2n-1$ for projectivity. Below it they ask
for the projective dimension. For invariants under a compact
open subgroup of the target they give the upper bound
$\lfloor(2n-m)/2\rfloor$ \cite[after Corollary~1.11 and
Proposition~6.2]{CLLTZ}.

In the same nonarchimedean range, Droschl
\cite[pp.~2, 5 and Theorem~7.2]{Droschl} computes the positive
lifts of \emph{ladder representations} on an unramified
character line. The character is pulled back by the reduced
norm. The defining segments have integral endpoint differences,
with both sets of endpoints strictly decreasing in the same
order. For a fixed ladder
at most two consecutive positive degrees occur. The interval in
Theorem~\ref{thm:profile} concerns varying inputs over
$\mathbb R$ and $\mathbb C$.

\subsection{What the source orbit determines}

Write $\operatorname{WO}(X)$ for the set of partitions occurring
in $X$. Its maximal elements in dominance order form the
\emph{Whittaker support} $\operatorname{WS}(X)$
\cite[p.~240]{GGS2}.
When $m\geqslant2n-1$, adding a column of height $m-n$ carries
the whole support of $\pi^\vee$ to that of the full lift,
also for reducible inputs (Corollary~\ref{cor:WS}).

For $m\geqslant n$, fix only the largest partition $\kappa$
of an irreducible source. Theorem~\ref{thm:interval} determines
the intersection and the union of all resulting occurrence
sets in degree zero. Each is the occurrence set of a full lift,
though the two inputs may differ.
In particular, $\kappa$ determines the support of the full
lift exactly when $\ell(\kappa)\leqslant m-n+1$.

Transfer of the entire model requires more. For instance, when
$n=m$, occurrence of $(n)$ on the source implies its occurrence
on the target. Yet for $n\geqslant2$ the comparison
\eqref{eq:transfer} for $\lambda=\mu=(n)$ fails on some
irreducible inputs.

To compute the support of the full lift for finite-dimensional
inputs (Theorem~\ref{thm:finite}), we need the classical
theta correspondence for the smaller pair in the descent
formula. It determines the irreducible quotient of each
nonzero full lift of an irreducible representation.
For $n<m$ this quotient was described by M{\oe}glin over
$\mathbb R$ \cite[\S III.9]{Moe} and by Adams and Barbasch over
$\mathbb C$ \cite[Theorems~2.6 and 2.9]{AB}. We record an
irreducible representation by its \emph{Langlands parameter},
the multiset of essentially square-integrable inducing factors
of the standard module with that irreducible quotient
\cite[\S\S2.2.2 and 2.2.4]{Hum}. For $m\geqslant n$ the
parameter of the small lift is obtained by adjoining the
factors of the trivial representation of $G_{m-n}$ to
those of $\pi^\vee$.
The reverse operation tests nonvanishing in decreasing rank
(Theorem~\ref{thm:smallparameter}). For $n\leqslant m$,
Section~\ref{sec:support} gives a finite procedure to compute
the supports of the full and small lifts from a presentation
of the source contragredient.

When the highest degree is positive, Theorems~\ref{thm:last}
and~\ref{thm:tests} determine all irreducible inputs attaining
it. For a finite-dimensional input every nonzero
subrepresentation of the top homology has the largest
square-zero orbit as its maximum. An infinite-dimensional
input attaining the bound exists if and only if $F=\mathbb R$
and $m$ is odd. Every such input has the minimal nonzero orbit
as its largest source orbit. For $m=2u+1\geqslant3$ the largest target
partition is $(3,2^{u-1})$.
In Section~\ref{sec:last} a cycle in the highest degree
determines a filtration on the input. Its leading term detects
a component of a fibre of the Gram map, possibly over a
nonzero matrix.
Every orbit allowed by Theorem~\ref{thm:profile} attains its
own last degree on a unitary input, possibly with a different
infinitesimal character (Section~\ref{sec:unitary}).

\subsection{Normalizations}

All representations are on complex vector spaces. A
\emph{Nash map} is a smooth semialgebraic map.
A representation has \emph{moderate growth} if for each
continuous seminorm $p$ there are a continuous seminorm $q$
and a positive Nash function $f$ on the group such that
$p(gv)\leqslant f(g)q(v)$ \cite[\S1.3]{CS}.
Casselman--Wallach representations are smooth admissible
Fr\'echet representations of finite length and moderate growth.
The invariant pairing of $\pi$ with $\pi^\vee$ is continuous
and nondegenerate. On \emph{compact-finite vectors}, those
whose translates by $K_j$ span a finite-dimensional space, it
identifies the compact-finite part of $\pi^\vee$ with the
direct sum of the duals of the isotypic components of $\pi$.

At rank zero the group is trivial and the partition is empty.
We use the normalized absolute value, so
$\lvert z\rvert_{\mathbb C}=\lvert z\rvert^2$, and write
\[
 \nu_j(g):=\lvert\det g\rvert_F,\qquad
 \psi(t):=\exp(2\pi i\operatorname{Re}t).
\]
On the space of Schwartz functions of $n$ by $m$ matrices,
the oscillator action is
\begin{equation}\label{eq:matrix-action}
 (\omega_{n,m}(g,h)f)(y)
       =\nu_n(g)^{-m/2}\nu_m(h)^{n/2} f(g^{-1}yh).
\end{equation}
If either rank is zero, the matrix space consists of the origin
and the oscillator is the one-dimensional trivial representation.

A group subscript denotes \emph{Hausdorff coinvariants}, the
quotient by the closed span of all $gv-v$, unless we explicitly
take homology. In particular,
$\Theta_{n,m}(\pi)=(\omega_{n,m}\widehat\otimes\pi^\vee)_{G_n}$.
Howe duality gives a unique irreducible quotient of any nonzero
full lift of an irreducible representation also when $n>m$
\cite[\S2.2]{GX}.

For the Whittaker model of type $\eta$ we use the covector
$-e$ under the trace pairing, where $e$ sends each box in a
row of $\eta$ to the next and kills the last. Our functionals
are the continuous dual of the quotient of Gomez, Gourevitch
and Sahi \cite[Lemma~2.16 and the following paragraph]{GGS2}.
On the subgroup obtained by exponentiating a maximal
isotropic subalgebra, their convention gives
$\ell(uv)=\chi_{-e}(u)^{-1}\ell(v)$ \cite[Lemma~2.5.2]{GGS}.
Thus $\chi_{-e}(\exp Y)^{-1}=\psi(\operatorname{tr}(eY))$.

The action \eqref{eq:matrix-action} gives $\Theta_i(\pi)$ with
covariant coefficient $E=\pi^\vee$. Two real Jacobians enter
Section~\ref{sec:columns}. In \eqref{eq:columns}, conjugation
on the strictly upper block matrices for the columns of $\eta$
has Jacobian $D_\eta$ and contributes $D_\eta^{-1/2}$.
In the form of Shapiro's lemma used there
\cite[(6), Proposition~6.6 and Theorem~7.5]{CS}, the factor
$\delta_G|_H\,\delta_H^{-1}$ is the Jacobian of the $H$-action
on the tangent space of $G/H$ at the identity coset.

Corollary~\ref{cor:rectangle} gives both determinant exponents
for a rectangular partition. Corollary~\ref{cor:coefficients}
transfers a coefficient from the target to the source by taking
the full lift in the reverse direction and then its smooth
contragredient. On the metaplectic double covers, the twists in
\eqref{eq:genuine} determine the character $\alpha$ by which to
twist the smaller oscillator representation
(Section~\ref{sec:covers}).

\section{Whittaker descent for theta homology}\label{sec:descent}

Each box outside the first column of the target diagram uses
one dimension of the source. The rows of length one determine
the remaining target rank. Two choices of weights on the boxes
will let us keep the centralizer action and still compute the
quotient by Fourier transformation.

We use the linear normalization \eqref{eq:matrix-action}.
On a metaplectic double cover a representation is \emph{genuine}
if the nonidentity element over $1$ acts by $-1$.
Section~\ref{sec:covers} records the twists for genuine inputs.

\subsection{The descent formula}\label{sec:whit}

Fix a partition $\eta$ of $d$. Let $B_p$ be the multiplicity
space over $F$ of the rows of length $p$. The reductive
centralizer is $M_\eta:=\prod_p\operatorname{GL}(B_p)$.
Let $e$ move each box one step to the right, killing the last
box of each row. The semisimple element $h$ of the triple has
weight $p+1-2i$ in position $i$ of a row of length $p$. Thus
$[h,e]=-2e$. For a grading element $S$ let $\mathfrak g^S_t$
be the $t$-eigenspace of $\operatorname{ad} S$ on the matrix
algebra over $F$. Inequalities in the subscript indicate sums
of eigenspaces.

On $N^h:=\exp\mathfrak g^h_{\geqslant1}$ take the smooth
\emph{Heisenberg representation} $\rho_\eta$ with character
$\exp Y\mapsto\psi(\operatorname{tr}(eY))$ on
$\exp\mathfrak g^h_{\geqslant2}$
\cite[Definitions~2.4.1--2.4.2 and Corollary~2.4.5]{GGS}.
Its \emph{Schr\"odinger model} consists of Schwartz functions
on one of two complementary maximal isotropic subspaces of
$\mathfrak g^h_1$ for the pairing
$(A,B)\mapsto\operatorname{tr}(e[A,B])$.
We choose these subspaces invariant under $M_\eta$, as in
the proof of Proposition~\ref{prop:columns}. On a function of
$y$ the \emph{half-density} action of $c\in M_\eta$ is
$f(y)\mapsto\lvert\det_{\mathbb R}c\rvert^{-1/2}f(c^{-1}y)$,
with the determinant taken on the chosen subspace.
For the zero orbit $N^h$ is trivial and $\rho_\eta=\mathbb C$.

We call a Fr\'echet space \emph{nuclear} if the projective
and injective tensor topologies agree on tensoring it with
any Banach space. Let $X$ be a smooth representation of $G_d$
of moderate growth on such a space. The normalized
Whittaker quotient is
\[
 \mathsf J_\eta(X):=
 (X\widehat\otimes\rho_\eta^\vee)_{N^h},\qquad
 \operatorname{Wh}_\eta(X)=\mathsf J_\eta(X)' .
\]
The prime denotes the continuous dual. The representation
$\rho_\eta^\vee$ is the smooth Heisenberg representation with
the opposite character. The second equality is the functional
realization of Section~\ref{sec:intro}. At the zero orbit the
quotient is $X$ itself, also in rank zero.

Place all rows against the left margin. The $i$-th column has
space $V_i:=\bigoplus_{p\geqslant i}B_p$ and length
$d_i:=\dim_F V_i$. Denote by $q_i:V_i\longrightarrow V_{i+1}$
the natural projection.

We allow either order of the ranks and include rank zero.
Unless otherwise specified, the coefficient $E$ in
$T_i^{n,m}(E)$ is a Casselman--Wallach representation of $G_n$.
If either rank is zero, the oscillator is trivial. For
$m=0$ the chain space in degree $i$ is
$(\bigwedge^i(\mathfrak g/\mathfrak k)\otimes E)_{K_n}$,
where $\mathfrak g,\mathfrak k$ are the complexified Lie
algebras of $G_n,K_n$. It is finite dimensional by admissibility.
For $n=0$ only degree zero remains.

For $\mu\vdash m$, use the spaces $B_p,V_i$ and the numbers
$d_i$ above and put
\[
 a:=m-\ell(\mu)=\sum_{i\geqslant2}d_i,\qquad
 s:=n-a,\qquad b:=\dim_F B_1.
\]
Thus $a$ is the rank of a nilpotent matrix of type $\mu$.
When $a\leqslant n$, write $\lambda=d_n(\mu)$ for the partition
obtained by deleting the first column and adjoining $s$ rows
of length one. Set
\[
 C:=\prod_{j\geqslant2}\operatorname{GL}(B_j),\qquad
 L:=G_s,\qquad L':=G_b .
\]
Then $M_\mu=C\times L'$. The subgroup $C\times L$ of
$M_\lambda$ acts on the shortened rows and the new rows,
respectively. In particular the old rows of length two and the
new rows give separate blocks in the multiplicity space of the
rows of length one in $\lambda$.

\begin{theorem}\label{thm:descent}
If $a>n$, both $\mathsf J_\mu(\omega_{n,m})$ and
$\mathsf J_\mu(T_i^{n,m}(E))$ vanish for all $i$. If $a\leqslant n$,
there are natural topological isomorphisms of $C\times L'$-modules
\begin{equation}\label{eq:descent}
 \mathsf J_\mu(T_i^{n,m}(E))\cong
 H_i^{\mathcal S}\bigl(L,\,
       \mathsf J_\lambda(E)|_{C\times L}
                   \widehat\otimes\omega_{s,b}\bigr),
 \qquad i\geqslant0.
\end{equation}
Here $L$ acts diagonally. In particular the homology on the right
is Hausdorff even if the restricted coefficient is not admissible.
\end{theorem}

For example, take $n=4$, $m=5$ and $\mu=(3,1,1)$.
Then $\lambda=(2,1,1)$ and $s=b=2$. The action of $G_2$ on
the two new rows enters a second theta calculation. For
$\mu=(4,1)$ one has $\lambda=(3,1)$ and $s=b=1$, so
Lemma~\ref{lem:mellin} will recover the entire source model.
For the zero target orbit, \eqref{eq:descent} is the definition
of $T_i^{n,m}$.

\subsection{Column characters and half-densities}\label{sec:columns}

Changing the weights can twist the centralizer action on
the quotient. To compute the twist,
we first fix the induction convention.

We work with \emph{almost linear Nash groups}, groups with
Nash operations admitting a Nash homomorphism with finite
kernel to a real general linear group \cite[\S1.3]{CS}.
An \emph{affine Nash manifold} is Nash isomorphic to a closed
smooth semialgebraic submanifold of Euclidean space. A Nash
manifold has a finite open cover by such charts
\cite[Definitions~3.3.1--3.3.2]{AG}. On an affine chart, a
smooth function is Schwartz if it stays bounded after
any succession of multiplications by Nash functions and
differentiations along Nash vector fields
\cite[Definitions~3.5.1 and 4.1.1]{AG}. For a Fr\'echet
coefficient space we impose these bounds in each continuous
seminorm, equivalently taking the completed projective tensor
product \cite[\S2.1]{CS}.

For a bundle we sum Schwartz sections extended by zero from
a finite trivializing cover and take the quotient topology. This applies
to Nash vector bundles \cite[Definitions~3.4.2 and 5.1.2]{AG}
and to \emph{tempered vector bundles}
\cite[Definitions~2.13--2.14 and 6.1]{CS}. For the latter, the
transition maps in both directions are smooth linear families
whose Nash derivatives satisfy the moderate growth estimate
\cite[Definitions~2.6 and 2.8]{CS}.

For a Nash subgroup $H\subset G$ and a smooth Fr\'echet
$H$-module $V$ of moderate growth, \emph{Schwartz induction}
$\operatorname{ind}_H^G V$ consists of Schwartz sections on
$G/H$ with covariance $f(gh)=h^{-1}f(g)$
\cite[(40) and Proposition~6.7]{CS}. For a smooth nuclear
Fr\'echet $G$-module $X$ of moderate growth the tensor
identity \cite[Proposition~7.4]{CS}
\[
 (\operatorname{ind}_H^G V)\widehat\otimes X
       \cong\operatorname{ind}_H^G(V\widehat\otimes X|_H)
\]
sends $f\otimes x$ to $g\mapsto f(g)\otimes g^{-1}x$.
Our \emph{modular character} is
$\delta_G(g):=\lvert\det_{\mathbb R}\operatorname{Ad}(g)\rvert$.
In this convention Shapiro's lemma
\cite[Proposition~6.6 and Theorem~7.5]{CS} reads
\[
 H_i^{\mathcal S}(G,\operatorname{ind}_H^G V)
   \cong H_i^{\mathcal S}(H,V\otimes\delta_G|_H\,\delta_H^{-1})
\]
as topological vector spaces.

Return to a general partition $\eta$. Let $U_\eta$ be the upper block
unitriangular group for the ordered columns and set
\[
 \chi_\eta(u):=\psi\left(\sum_i\operatorname{tr}(q_i u_{i,i+1})\right),
 \qquad
 D_\eta(c):=\bigl\lvert\det_{\mathbb R}
   (\operatorname{Ad}(c)|_{\mathfrak u_\eta})\bigr\rvert
 \quad(c\in M_\eta).
\]
The determinant uses the underlying real Lie algebra. Write
$X_{U_\eta,\chi_\eta}$ for the quotient by the closed span of
$ux-\chi_\eta(u)x$.

\begin{proposition}\label{prop:columns}
There is a natural topological isomorphism of $M_\eta$-modules
\begin{equation}\label{eq:columns}
 \mathsf J_\eta(X)\cong D_\eta^{-1/2}\otimes X_{U_\eta,\chi_\eta}.
\end{equation}
\end{proposition}

\begin{proof}
We use the change of grading of Gomez, Gourevitch and Sahi
\cite[(4.1)--(4.2) and Lemmas~4.3--4.4]{GGS2} and track the
half-densities. Let $Z$ act by $1-p$ on each row of length $p$
and put $S_t=h+tZ$ for
$0\leqslant t\leqslant1$. The final weights are $2-2i$ on
the $i$-th column. At every $t$ the centralizer of $e$ has
nonpositive weights. Indeed, it is spanned by maps from a row
of length $p$ to one of length $q$ taking the first box to
position $v\geqslant\max(1,q-p+1)$ and commuting with $e$.
Such a map has weight
\[
 (1-t)(q-p)-2(v-1)\leqslant0.
\]
The form $(A,B)\mapsto\operatorname{tr}(e[A,B])$ pairs only
weights that sum to two. Its kernel is precisely this centralizer
by invariance and nondegeneracy of the trace pairing.
It is therefore nondegenerate on $\mathfrak g^{S_t}_1$.

Maps between rows of equal length have even weight, so
$Z$ has no zero weight on $\mathfrak g^{S_t}_1$.
Since $Z$ commutes with $e$, the trace form pairs opposite
$Z$-weights. The positive and negative $Z$-weight spaces in
$\mathfrak g^{S_t}_1$ are therefore complementary
$M_\eta$-invariant \emph{Lagrangians}, that is, maximal
isotropic subspaces. As $t$ increases, the algebra of weights
greater than one changes only when some weight passes through
one. Just before such a value it is
$\mathfrak v=\mathfrak g^{S_t}_{>1}$ enlarged by the negative
$Z$-weight Lagrangian, and just after it by the positive one.
At $t=0$ we use the positive one. On each intervening interval
both the group and the character are constant.

Let $P$ be the exponential of one such enlarged algebra and
$Q$ the complementary Lagrangian. The oscillator with opposite
character on $\exp\mathfrak g^{S_t}_{\geqslant1}$ is Schwartz
induced from the inverse character of $P$. In the model on $Q$,
$c\in M_\eta$ acts by transport times
$\lvert\det_{\mathbb R}(c|_Q)\rvert^{-1/2}$. The self-dual
Fourier transform intertwines the two realizations with these
factors, also on disconnected components. On taking coinvariants
after tensoring with $X$, integration over $Q$ contributes
$\lvert\det_{\mathbb R}(c|_Q)\rvert$. Indeed, both unipotent
groups are unimodular, so the degree-zero map in Shapiro's
lemma after the tensor identity is integration over $Q$
with values in the character quotient by $P$
\cite[Theorem~6.8]{CS}. We then pass to Hausdorff quotients.

The net factor is the inverse square root of the determinant
on the Lagrangian in $P$, since the two Lagrangians are dual.
Multiplying also by the inverse square root of the determinant
on $\mathfrak v$ gives the same normalized quotient on the two
sides of each such value of $t$. At $t=0$ this extra determinant is one.
In fact the Weyl element of the triple identifies opposite
$h$-weights equivariantly, and trace duality makes their
absolute determinants reciprocal. At $t=1$ there is no
weight-one space, and the group and character are exactly
$U_\eta,\chi_\eta$. This gives \eqref{eq:columns}.
\end{proof}

\subsection{Exactness of Whittaker quotients}

Schwartz homology carries the subquotient topology, with no
closure taken on boundaries. For the almost linear Nash groups
here, Chen and Sun \cite[Theorem~7.7]{CS} identify it
topologically with \emph{relative Lie algebra homology}.
For a maximal compact subgroup $K$ the chains are
$(\bigwedge^i(\mathfrak g/\mathfrak k)\otimes X)_K$,
with complexified Lie algebras and the usual differential
from the action and the bracket. In degree zero we get
coinvariants before separation \cite[Proposition~5.13]{CS}.
A short exact sequence is \emph{strict} if its subspace and
quotient have the induced and quotient topologies, respectively.

The restriction of a Whittaker quotient to a centralizer need
not be admissible. To prove exactness without admissibility,
we let the character of a vector group vary. Evaluation at a
point of an open orbit then has a continuous right inverse
on complexes. Wu and Zhang
\cite[Proposition~4.1 and Theorem~4.7]{WZ} prove related
vanishing results for twisted homology in the general linear
and split orthogonal cases.

For a character in an open orbit $O$, Wu and Yu
\cite[Proposition~3.8 and Corollary~3.10]{WY} prove separation
in degree zero. For a short exact sequence with first term
$X_1$, they deduce exactness when the action map
$\mathcal S(O)\widehat\otimes X_1\to X_1$ has closed image.
The following computation treats all degrees without this
closedness hypothesis.

\begin{lemma}\label{lem:open}
Let $A$ be a real vector group and let an almost linear Nash group
$B$ act by a Nash homomorphism into the linear group of $A$. Suppose that
$\xi_0\in A^*$ has open $B$-orbit $O$. For a smooth nuclear
Fr\'echet representation of moderate growth of $B\ltimes A$,
the homology of $A$ twisted by the inverse of
$a\mapsto\exp(2\pi i\xi_0(a))$ is Hausdorff in degree zero and
vanishes in positive degrees.
\end{lemma}

\begin{proof}
Write $X$ for the representation and $\sigma$ for its action.
The twisted Lie algebra complex at $\xi\in A^*$ is the
\emph{Koszul complex} on $\bigwedge^\bullet A_{\mathbb C}\otimes X$ for the
commuting operators
\[
                d\sigma(v)-2\pi i\xi(v),\qquad v\in A.
\]
The differential is the alternating sum that removes one
exterior factor and applies the corresponding operator to $X$.
Let $\xi$ vary over all of $A^*$, taking Schwartz functions
with values in this complex and applying the differential pointwise.
Evaluation at $\xi_0$ makes the original complex a continuous
retract. Indeed, the orbit map is a submersion at the identity.
Choose a local smooth section $b(\xi)$ with $b(\xi)\xi_0=\xi$
and $b(\xi_0)=1$, and a smooth function $\phi$ supported compactly
in its domain with $\phi(\xi_0)=1$. A continuous chain section
is then given by
\[
  w\otimes x\longmapsto
  \bigl[\xi\longmapsto\phi(\xi)
       \bigl(\textstyle\bigwedge^\bullet b(\xi)\bigr)w
                        \otimes\sigma(b(\xi))x\bigr].
\]
The chain identity follows from covariance and
$\xi(b(\xi)v)=\xi_0(v)$.

We compute the complex of Schwartz functions. Fourier transformation
with kernel $\exp(2\pi i\xi(a))$ turns the operators into
$d\sigma(v)-\partial_v$ on $\mathcal S(A,X)$. Multiplication by
$\sigma(a)$ is an automorphism of this space, since the action and
its derivatives have moderate growth, as do those of $\sigma(-a)$.
The identity
\[
  (d\sigma(v)-\partial_v)\bigl(\sigma(a)f(a)\bigr)
                       =-\sigma(a)\partial_v f(a)
\]
reduces the problem to ordinary derivatives. Transforming back
gives the Koszul complex of the coordinate functions on $A^*$,
up to a nonzero scalar.

In each coordinate subtract evaluation at zero times a fixed
Schwartz function of that coordinate equal to one at zero.
Division of the difference by the coordinate is continuous in
the Schwartz topology, by Taylor's formula near zero and direct
estimates elsewhere. These operations commute with the other
coordinate multipliers. Applying them successively contracts
the complex onto $X$ in degree zero. Thus positive homology
vanishes and the boundaries in degree zero are closed. Both
properties pass to the retract. In degree zero its boundary
space is the inverse image of the full boundary space under
the chain section. The argument includes
$A=0$, when there are no coordinates to remove.
\end{proof}

\begin{corollary}\label{cor:exact}
For every $\eta$ and every $X$ as in Proposition~\ref{prop:columns},
$H_i^{\mathcal S}(U_\eta,X\otimes\chi_\eta^{-1})$ vanishes for
$i>0$ and is Hausdorff for $i=0$. The functor $\mathsf J_\eta$
takes strict short exact sequences to strict short exact sequences.
\end{corollary}

\begin{proof}
Process the columns from right to left. In the group on the first
$j$ columns the last column is the normal vector group
$\operatorname{Hom}_F(V_j,V_{<j})$, where
$V_{<j}=\bigoplus_{i<j} V_i$. The dual character is given by
the surjection $V_{<j}\to V_j$ that is $q_{j-1}$ on
$V_{j-1}$ and zero elsewhere. The group
$\operatorname{GL}(V_{<j})$ preserves the characters already
imposed on columns to the right and acts transitively on the
open set of surjections. Lemma~\ref{lem:open} applies, using the
real part of the trace pairing over $\mathbb C$.

At each step, project the chains to those of the quotient group
with coefficients in the degree-zero quotient for the vector
group. Filtering by the exterior degree for the quotient group
shows that the kernel is acyclic, since its graded complexes are
the augmented vector group complexes. The projection is onto on
chains, hence also on cycles. The open mapping theorem on the
closed Fr\'echet cycle spaces gives a topological isomorphism on
homology. Iteration proves the vanishing and Hausdorff assertions.
The long exact sequence and the open mapping theorem give the
last assertion by \eqref{eq:columns}.
\end{proof}
\subsection{The Whittaker quotient of the oscillator}

Let $\mathcal W_\lambda$ be the space of Schwartz sections
on $G_n/U_\lambda$ represented by functions satisfying
$F(pu)=\chi_\lambda(u)F(p)$. The group $G_n$ acts by left
translation. We let $c\in M_\lambda$ act by
$F(p)\mapsto D_\lambda(c)^{1/2}F(pc)$. Then
\begin{equation}\label{eq:whittaker-induction}
 H_i^{\mathcal S}(G_n,\mathcal W_\lambda\widehat\otimes E)
 \cong
 \begin{cases}
 \mathsf J_\lambda(E)&i=0,\\
 0&i>0 .
 \end{cases}
\end{equation}
Indeed, $\mathcal W_\lambda$ is induced from $\chi_\lambda^{-1}$.
Both $G_n$ and $U_\lambda$ have trivial modular character.
The tensor identity and Shapiro's lemma in
Section~\ref{sec:columns} therefore reduce the calculation to
Corollary~\ref{cor:exact}. To check the action in degree zero,
write a section as the integral of a Schwartz function on $G_n$
along $U_\lambda$ against $\chi_\lambda^{-1}$. Right
translation of the section by $c$ lifts to right translation of the
function times $D_\lambda(c)^{-1}$ by the substitution
$u\mapsto cuc^{-1}$. On $E$-valued functions the remaining
integration satisfies
\[
 \int_{G_n} E(p^{-1})f(pc)\,dp
       = E(c)\int_{G_n} E(p^{-1})f(p)\,dp .
\]
Together with the action on $\mathcal W_\lambda$ this leaves
$D_\lambda(c)^{-1/2}E(c)$ on the character quotient, as in
\eqref{eq:columns}.

\begin{proposition}\label{prop:kernel}
The quotient $\mathsf J_\mu(\omega_{n,m})$ vanishes for $a>n$.
For $a\leqslant n$ there are topological
$G_n\times C\times L'$-isomorphisms
\begin{equation}\label{eq:oscillator-quotient}
 H_j^{\mathcal S}(L,\mathcal W_\lambda\widehat\otimes\omega_{s,b})
 \cong
 \begin{cases}
   \mathsf J_\mu(\omega_{n,m})&j=0,\\
   0&j>0 .
 \end{cases}
\end{equation}
\end{proposition}

\begin{proof}
For the zero orbit, including the empty partition, one has
$\lambda=(1^n)$, $\mathcal W_\lambda=\mathcal S(G_n)$ and $L=G_n$.
In this case integration in the regular variable gives the
assertion directly, as in \eqref{eq:residual-integral} below.

Assume $k=\mu_1\geqslant2$. We first take the character quotient
for $U_\mu$. Each Fourier transform will impose a surjectivity
condition, and the dimensions of the successive target spaces
will sum to $a$.

\subsubsection*{Successive restrictions}
Write a matrix as $k$ columns of maps $A_i:V_i\to F^n$.
The last column of $U_\mu$ translates $A_k$ by
$\sum_{i<k}A_iT_i$. Fourier transform in $A_k$ with kernel
$\psi(-\operatorname{tr}(P_k A_k))$. The character equations become
\begin{equation}\label{eq:coframe}
 P_k A_i=0\quad(i<k-1),\qquad P_k A_{k-1}=q_{k-1}.
\end{equation}
Since $q_{k-1}$ is surjective, so is $P_k$ at every solution.
Holding $P_k$ fixed, we can prescribe the variations
$P_k\,\delta A_i$ independently. Thus the defining map is a
submersion along the common level set.

The character quotient is restriction to this level set,
as in Geng's calculation for two equal blocks in equal ranks
\cite[Lemma~7.3]{Geng}. Indeed, every relation vanishes there.
Conversely, differentiating the multipliers puts all multiples
of the real defining coordinates in the closed space of
relations. On compactly supported tests these coordinates
generate the kernel of restriction by Taylor division along the
level set and ordinary division off it. Compact cutoffs approximate
every Schwartz function in the kernel. Restriction is onto by
the extension theorem of Aizenbud and Gourevitch
\cite[Theorem~4.6.1]{AG}. In each affine chart below, the
level is a closed Nash submanifold of that chart. An empty
level gives the zero quotient.

Choose a right inverse of $P_k$ and subtract its composite with
$q_{k-1}$ from $A_{k-1}$. All the free columns now take values
in $\ker P_k$. The remaining upper triangular group acts by the
same additions as before, since only columns with zero fixed part
can be added to another one. Repeating \eqref{eq:coframe} from
right to left gives successive surjections
\[
 P_j:\ker P_{j+1}\longrightarrow V_j
 \quad(j=k,\ldots,2),\qquad \ker P_{k+1}=F^n ,
\]
where each kernel is taken inside the preceding one. Such
a sequence exists precisely when $a\leqslant n$, since the
successive drops in dimension are $d_k,\ldots,d_2$.

All the identifications are in Schwartz spaces. In fact,
nonvanishing minors give finite Nash charts for right inverses
and kernel frames. In these charts each step is a partial
Schwartz Fourier transform followed by restriction, with the
previous surjections as parameters. Changes of frames and
origins are Nash. After Fourier transformation every Nash
derivative of the Jacobians and phase factors is bounded
by a Nash function. Such \emph{tempered multipliers} preserve
Schwartz functions \cite[Definition and Proposition~4.2.1]{AG}.
A partition of unity by these multipliers on the base allows
us to extend each piece by zero
\cite[Propositions~2.2.2 and 2.2.3]{AGKL}.
In particular the sections have Schwartz decay also at the
boundary of the space of surjections.

\subsubsection*{The fibre at the coordinate projections}
Fix
\[
 F^n=R\oplus V_2\oplus\cdots\oplus V_k,\qquad
 R=F^s,\qquad R_j=R\oplus V_2\oplus\cdots\oplus V_j .
\]
Successively splitting the surjections identifies any such
sequence with the projections $R_j\to V_j$. Thus $G_n$ acts
transitively on the space of sequences. In the standard fibre write $z:V_1\to R$ and
$Y_j:V_j\to R_j$ for $j\geqslant2$. Let $A(z,Y)$ have columns
\[
 A_1=(z,q_1,0,\ldots),\qquad
 A_j=(Y_j,q_j,0,\ldots)\quad (2\leqslant j<k),\qquad A_k=Y_k .
\]
The transform in the frame $p\in G_n$ is
\begin{equation}\label{eq:frame}
 \Phi_f(p,z)=\nu_n(p)^{m/2}\int
 f\bigl(pA(z,Y)\bigr)
 \psi\left(-\sum_{j=2}^{k}\operatorname{tr}
                    (\operatorname{pr}_{V_j}Y_j)\right)
 \prod_{j=2}^k dY_j.
\end{equation}
At the identity this is the sequence of Fourier restrictions just
computed with self-dual measures. At $p$ it is the same
transform applied to $\omega_{n,m}(p^{-1},1)f$.

The stabilizer of the coordinate projections consists of upper
block triangular matrices $h$
with diagonal $(\ell,1,\ldots,1)$, $\ell\in L$. Changing
variables in \eqref{eq:frame} gives
\[
 \Phi_f(ph,z)=\nu_s(\ell)^{m/2-a}
 \psi\left(\sum_{j=2}^{k-1}\operatorname{tr}(q_j h_{j,j+1})\right)
 \Phi_f(p,\ell z+h_{R,2}q_1).
\]
Indeed, the absolute Jacobian in $Y_j$ is $\nu_s(\ell)^{d_j}$
and the $V_j$-component gains $h_{j,j+1}q_j$ if $j<k$.
Use $V_1=B_1\oplus V_2$. Translation by $h_{R,2}$ allows us to
set $z|_{V_2}=0$. Conversely we recover the value at any $z$
by right translating $p$ by the unipotent matrix with sole
off-diagonal block $z|_{V_2}$ in position $(R,2)$. This is a
Nash change of bundle coordinates.

Inside this stabilizer, the condition $z|_{V_2}=0$ is preserved
by exactly $H=L\ltimes U_\lambda$, with blocks
$(R\oplus V_2,V_3,\ldots,V_k)$. The quotient is therefore
Schwartz induction from $H$ with fibre
$\mathcal S(\operatorname{Hom}_F(B_1,R))$. In the convention
$F(ph)=\sigma(h^{-1})F(p)$, the fibre action is
\begin{equation}\label{eq:fibre}
 \sigma|_{U_\lambda}=\chi_\lambda^{-1},\qquad
 \sigma(\ell)=D_\lambda(\ell)^{1/2}\omega_{s,b}(\ell,1).
\end{equation}
For the exponent use $D_\lambda(\ell)=\nu_s(\ell)^{a-d_2}$
and $a-m/2=(a-d_2-b)/2$.

\subsubsection*{The centralizer action}
For $c\in M_\mu$ let $c_i$ be its action on $V_i$, let
$d=c|_{B_1}$ and put $\bar c=\operatorname{diag}(1_R,c_2,\ldots,c_k)$.
Write $D_i=\nu_{d_i}(c_i)$, so $D_1=D_2\nu_b(d)$. On the sections
just obtained, $c$ acts by
\[
 F(p,z)\longmapsto A(c)F(p\bar c,zd),\qquad
 A(c)=
 \prod_{i=1}^k D_i^{n/2}\prod_{i=2}^k D_i^{-m/2}
 \prod_{j=2}^k
 \left[\left(\prod_{i=2}^j D_i\right)^{d_j}
        D_j^{-\dim_F R_j}\right].
\]
The bracket is the inverse Jacobian for
$Y_j\mapsto(\bar c|_{R_j})^{-1}Y_jc_j$ in \eqref{eq:frame}.
This substitution leaves the trace in the character unchanged.

To simplify $A(c)$, put $t_j=\sum_{i>j}d_i$. The exponent of
$D_1$ is $n/2$. For $j\geqslant2$ the exponent of $D_j$ is
$2t_j+d_j-(m+n)/2$. In $D_\mu(c)$ the exponent of $D_j$ is
$2t_j+d_j-m$ for all $j$, by taking determinants on the upper
blocks. In $D_\lambda(\bar c)$ the exponents for $j\geqslant2$
are $2t_j+d_j-n+s\mathbf 1_{\{j=2\}}$. Hence
\[
 A(c)=D_\mu(c)^{1/2}D_\lambda(\bar c)^{1/2}\nu_b(d)^{s/2}.
\]
The normalization in \eqref{eq:columns} removes the first factor.
The two that remain give the action of $C$ on $\mathcal W_\lambda$
and the action of $L'$ on $\omega_{s,b}$.

\subsubsection*{Integration over the remaining group}
For a section $F$ on $G_n/U_\lambda$ with values in the residual
oscillator, put
\begin{equation}\label{eq:residual-integral}
 F\longmapsto\left[p\longmapsto
 \int_L D_\lambda(\ell)^{1/2}
             \omega_{s,b}(\ell,1)F(p\ell)\,d\ell\right].
\end{equation}
Left invariance of $d\ell$ gives the $L$-covariance
in \eqref{eq:fibre}. Conjugation by $L$ preserves $\chi_\lambda$,
so we also have the required $U_\lambda$-covariance.
The map commutes with the actions just computed. In a Nash trivialization of
$G_n/U_\lambda\to G_n/H$, multiply the value at $\ell$ by
$D_\lambda(\ell)^{1/2}\omega_{s,b}(\ell,1)$. This is an
automorphism of the local Schwartz space by moderate growth,
also for derivatives. It turns the diagonal $L$-action into
right translation in the fibre. Thus Haar integration computes
degree zero and the higher homology vanishes by Shapiro's lemma
for the trivial subgroup. These calculations glue by a finite
tempered partition of unity on the base. Indeed, one can
decompose any cycle using the pullbacks of the partition,
solve on the charts and extend by zero.
This proves \eqref{eq:oscillator-quotient}.
\end{proof}

\subsection{Descent in every degree}\label{sec:desc-proof}

\begin{proof}[Proof of Theorem~\ref{thm:descent}]
First apply $\mathsf J_\mu$ to the relative complex for $G_n$
with coefficients in $\omega_{n,m}\widehat\otimes E$.
The cycles and boundaries are closed nuclear Fr\'echet subspaces
since the homology is Hausdorff. Corollary~\ref{cor:exact} allows
us to pass $\mathsf J_\mu$ through homology. It commutes with the
source compact projection, the exterior factors and tensoring
with $E$. Indeed, tensoring the quotient sequence with the
nuclear Fr\'echet space $E$ preserves strict exactness
\cite[Lemma~2.3]{GX}. The relations on elementary tensors
span a dense subspace of the full relation space. We obtain
\[
 \mathsf J_\mu(T_i^{n,m}(E))\cong
 H_i^{\mathcal S}(G_n,\mathsf J_\mu(\omega_{n,m})
                                   \widehat\otimes E).
\]
This gives vanishing for $a>n$ by Proposition~\ref{prop:kernel}.

For $a\leqslant n$ compute the joint relative homology of
$G_n\times L$ on
$\mathcal W_\lambda\widehat\otimes E
                       \widehat\otimes\omega_{s,b}$
in the two orders. Taking $L$ first gives the last display by
\eqref{eq:oscillator-quotient}. Taking $G_n$ first gives the
right side of \eqref{eq:descent} by \eqref{eq:whittaker-induction}.
In both orders the inner homology is Hausdorff and concentrated
in degree zero. Tensoring the augmented inner complex with
the remaining nuclear Fr\'echet factor preserves its strict
exactness. Projection onto the remaining complex is
surjective on chains by compact averaging, and its kernel is
acyclic by the finite filtration in the other degree. As in
Corollary~\ref{cor:exact} it is an open surjection on cycles.
This proves the topological assertion with all commuting actions.
\end{proof}
\subsection{Rectangular orbits and Shalika models}\label{sec:rectangle}

Take $\mu=(k^d)$ with $k\geqslant2$, so $m=kd$.
The group $N=U_\mu$ consists of upper block unitriangular
matrices with $k$ blocks of size $d$. Its character $\chi_\mu$
uses the sum of the traces on the first superdiagonal. Its
stabilizer in the block diagonal group is the diagonal copy
of $G_d$, and $D_\mu$ is trivial there.

Suppose $n=(k-1)d+s$ with $s\geqslant0$. In the source, write
\[
         F^n=A_1\oplus\cdots\oplus A_{k-1}\oplus B,
         \qquad A_j=F^d,\quad B=F^s.
\]
Let $U$ be upper block unitriangular with $A_{k-1}\oplus B$
treated as a single last block. Put
$\chi(u)=\psi(\sum_{j=1}^{k-2}\operatorname{tr}u_{A_j,A_{j+1}})$.
The group $G_d\times G_s$ acts by the same $c$ on all the $A_j$
and by $g$ on $B$.

\begin{corollary}\label{cor:rectangle}
In every degree, as representations of $G_d$,
\[
 (T_i^{n,m}(E))_{N,\chi_\mu}\cong
 \nu_d^{-(k-2)s/2}\otimes H_i^{\mathcal S}
         (G_s,E_{U,\chi}\otimes\nu_s^{(k-2)d/2}) .
\]
As the irreducible input varies, the degrees of occurrence are
precisely $0\leqslant i\leqslant\dim_{\mathbb R}(G_s/K_s)$.
\end{corollary}

\begin{proof}
Here $\lambda=((k-1)^d,1^s)$ and $b=0$ in
\eqref{eq:descent}. For $\lambda$ align the rows on the right.
Indeed, replacing $Z$ by $-Z$ in Proposition~\ref{prop:columns}
changes the weight of a centralizing map to
$(1+t)(q-p)-2(v-1)$, still nonpositive by the same condition
on $v$. The final weight in box $i$ of a row of length $p$
is $2(p-i)$. Thus the last column contains $A_{k-1}$ and $B$,
and the group and character are exactly $U,\chi$. On the Lie
algebra of $U$ only the $k-2$ blocks from $B$ to the earlier
$A_j$ contribute to the determinant. It equals
$\nu_d(c)^{(k-2)s}\nu_s(g)^{-(k-2)d}$. This proves the formula.
The degree assertion follows from Theorem~\ref{thm:profile}
since $2n-m-\operatorname{rank}x^2=2s$.
\end{proof}

For $s=d$ and $E=\pi^\vee$, mapping the degree-zero quotient
to a representation $\sigma$ of $G_d$ therefore amounts to
mapping $E_{U,\chi}$ equivariantly to
\[
        (\nu_d^{(k-2)d/2}\otimes\sigma)
                       \boxtimes\nu_d^{-(k-2)d/2}.
\]
All maps are continuous. For irreducible $\pi$ and $\sigma$
these exponents agree with those in Zhang's nonarchimedean
formula \cite[Theorem~1.1 and Remark~1.2]{Zhang} when one
uses his normalization of the matrix action \cite[\S2.1.1]{Zhang}.
When $k=2$ the group $U$ is trivial and Zhang's formula
reduces to Gan's \cite[Theorem~3.1]{Gan}. Over $\mathbb R$ and
$\mathbb C$, for irreducible $\pi$ and a character $\sigma$,
we recover
Geng's relation between Shalika and linear periods
\cite[Theorem~7.5]{Geng}. Geng also computes the twisted
homology of the oscillator in this case \cite[Lemma~7.3]{Geng}.
\subsection{Coefficients on rows of length one}\label{sec:coeff}

For Casselman--Wallach representations $Y$ of $G_m$ and
$\tau'$ of $L'$ put
\[
 \operatorname{Wh}_{\mu,\tau'}(Y):=
 \bigl((\mathsf J_\mu(Y)\widehat\otimes(\tau')^\vee)_{L'}\bigr)'.
\]
The prime again denotes the continuous dual. We use the same
convention for a coefficient on the specified
subgroup $L$ of $M_\lambda$. The common factor $C$ acts on
functionals by the contragredient action.

Zhu \cite[Theorem~3.5.1 and Remark~3.5.3]{Zhu25} anticipated
the following type~II formula for irreducible $\pi$ and $\tau'$.
We allow arbitrary Casselman--Wallach representations in both
variables.

\begin{corollary}\label{cor:coefficients}
For $a\leqslant n$ there is a natural $C$-equivariant isomorphism
\[
 \operatorname{Wh}_{\mu,\tau'}(\Theta_{n,m}(\pi))
 \cong
 \operatorname{Wh}_{\lambda,\Theta_{b,s}(\tau')^\vee}(\pi^\vee).
\]
The lift on the right is the full lift in the reverse direction.
\end{corollary}

\begin{proof}
Use \eqref{eq:descent} in degree zero and interchange the two
Hausdorff coinvariants. Both orders divide by the closed span
of the same relations. Fourier transformation with the trace
pairing identifies $\omega_{s,b}$ with $\omega_{b,s}$ after
exchanging the two groups, since the Jacobian reverses both
density powers. Thus the left side is the continuous dual of
\[
 (\mathsf J_\lambda(\pi^\vee)
       \widehat\otimes\Theta_{b,s}(\tau'))_L .
\]
The reverse lift is Casselman--Wallach by Geng and Xue
\cite[Theorem~1.1]{GX}, so smooth double contragredience applies.
If $sb=0$, the oscillator is trivial and the reverse lift is
finite dimensional.
\end{proof}

Equivalently, $\operatorname{Wh}_{\mu,\tau'}(Y)$ is the space
of continuous equivariant maps
\[
 Y\longrightarrow\tau'\widehat\otimes\rho_\mu
 \quad\text{for }L'\ltimes N^h.
\]
An equivariant map gives an invariant pairing by evaluation
on the two smooth duals. Conversely, we must show that the
pairing takes values in smooth vectors in both factors.

For any smooth Fr\'echet module $X$ of a Lie group $H$, choose
a compact coordinate ball $B$ and a smooth density $\phi$
supported in its interior with integral one. Write $\mathcal D_B$
for the Fr\'echet space of smooth densities supported in $B$.
The action map
\[
 \mathcal D_B\widehat\otimes X\longrightarrow X,\qquad
 \alpha\otimes x\longmapsto \int_H hx\,\alpha(h)
\]
has a continuous right inverse $x\mapsto[h\mapsto\phi(h)h^{-1}x]$.
To see that the right inverse takes values in the indicated
tensor product, expand $\phi(h)h^{-1}x$ in a Fourier series on
a larger coordinate box and multiply the
series by a cutoff in the interior of $B$ equal to one on
$\operatorname{supp}\phi$. The coefficients decrease rapidly
in every seminorm, with bounds continuous in $x$.

Apply this observation first to $H=L'$ and $X=\mathsf J_\mu(Y)$.
The pairing defines a continuous $L'$-map from $X$ to the strong
dual of $(\tau')^\vee$, with the topology of uniform
convergence on bounded sets. Convolution on that dual sends a density
and a distribution vector to a vector in $\tau'$, separately
continuously \cite[Lemma~3.5]{GK}. After restriction to $\mathcal D_B$
and composition with the map from $X$, both domains are
Fr\'echet spaces. The resulting bilinear map is jointly
continuous by the Baire theorem.
Composing its extension to $\mathcal D_B\widehat\otimes X$
with the right inverse gives the original map with values
continuously in $\tau'$.

We now have a continuous map
$Y\widehat\otimes\rho_\mu^\vee\to\tau'$. Apply the same
right inverse to $H=N^h$ and $X=Y$. Invariance transfers
the convolution to the oscillator by transposition. On the
Schr\"odinger space the resulting kernel is Schwartz and depends
continuously on the density. Indeed, push the density to the
Heisenberg quotient, integrate against the central character
and take the Fourier transform in the modulation variable.
A linear change of the two position variables gives the kernel.
For a character the kernel is a scalar. Contracting the
$\rho_\mu^\vee$ factor of the kernel against the given map
gives a continuous map from $\mathcal D_B\widehat\otimes Y$
to $\rho_\mu\widehat\otimes\tau'$. Its composite with the
right inverse has the required pairing with every smooth
dual vector. These pairings also give equivariance and
uniqueness.

\subsection{Genuine representations}\label{sec:covers}

We give the conversion for the metaplectic covers, using fibre
products whenever different covers of the same group occur.
Over the Levi preserving two complementary real Lagrangians a
lift can be written as $(A,z)$ with
\[
 z^2=\operatorname{sgn}(\det_{\mathbb R} A).
\]
Here $z$ is the ratio of the oscillator action to the positive
half-density pullback by $A^{-1}$. On the identity component the
pullback realizes the infinitesimal action. A coordinate reflection
is a half turn in one symplectic plane, so its lift squares to the
nontrivial element over the identity. This gives the displayed
description, and composition makes the ratio a character.

Denote these characters on the source and target by
$\epsilon_n$ and $\epsilon'_m$. Let $\epsilon_\eta$ be the
corresponding character for the action of $M_\eta$ on the
Heisenberg oscillator in the polarization of
Proposition~\ref{prop:columns}. If $F=\mathbb R$ the squares of
the ambient characters are $\operatorname{sgn}(\det g)^m$ and
$\operatorname{sgn}(\det h)^n$. If $F=\mathbb C$ both squares
are one. Every genuine source representation has the form
$\widetilde\pi=\epsilon_n\pi$ with $\pi$ linear. Cancelling the
source characters in the tensor product and taking coinvariants
for the finite central kernel give
\begin{equation}\label{eq:genuine}
 \begin{aligned}
 \widetilde\Theta_i(\widetilde\pi)
   &\cong\epsilon'_m\Theta_i(\pi),\\
 \widetilde{\mathsf J}_\mu(\widetilde\Theta_i(\widetilde\pi))
   &\cong\epsilon'_m\epsilon_\mu^{-1}
            \mathsf J_\mu(\Theta_i(\pi)),\\
 \widetilde{\mathsf J}_\lambda(\widetilde\pi^\vee)
   &\cong\epsilon_n^{-1}\epsilon_\lambda^{-1}
            \mathsf J_\lambda(\pi^\vee).
 \end{aligned}
\end{equation}
The characters are restricted to the indicated centralizers.
In \eqref{eq:descent}, using the genuine source quotient therefore
requires the residual oscillator to have the additional character
\[
 \alpha:=(\epsilon'_m\epsilon_\mu^{-1})
                  (\epsilon_n\epsilon_\lambda).
\]
The elements over the identity in $L$ act trivially on the
combined tensor by \eqref{eq:genuine}. The same conversion applies
to Corollary~\ref{cor:coefficients} before the coefficient pairing.

To check that $\alpha$ gives a lift to the residual metaplectic
Levi, we compute its square. Over $\mathbb R$ the exponent modulo two of
the sign on the length-$i$ block in $\epsilon_\eta^2$ is
\[
 \sum_{j\not\equiv i\bmod 2}\min(i,j)\dim_F B_j .
\]
Indeed, between two rows of opposite parity there are $\min(i,j)$
maps of weight one in each direction, and the polarization selects
one direction. For a common block of length $i\geqslant2$ in
$\mu$, the two Heisenberg exponents add modulo two to
\[
 \sum_{\substack{j\geqslant2\\j\not\equiv i\bmod 2}}\dim_F B_j
    +b\mathbf1_{\{i\ \text{even}\}}+s\mathbf1_{\{i\ \text{odd}\}} .
\]
This cancels the ambient exponent $(i-1)m+in$. On $L$ and $L'$
the exponents left are $b$ and $s$, respectively. Thus the
residual linear pair with phase $\alpha$ has the required square.
Over $\mathbb C$ all real determinants here are positive.
The conversion also works when $s=0$, without choosing a splitting
of a disconnected double cover.

\section{From polynomial Gaussians to Schwartz homology}\label{sec:cmp}

To use \eqref{eq:descent}, we need a bound for theta homology
that also applies when the coefficient on the smaller group
is no longer admissible. We obtain it from a resolution over
the polynomial ring in the entries of the Gram matrix. For
Casselman--Wallach coefficients this construction gives a
finite-dimensional complex for each target compact type.

Take $n,m\geqslant0$. Abbreviate $G_n,K_n,G_m,K_m$ to
$G,K,G',K'$, respectively. Write
$\mathfrak g,\mathfrak g'$ for the complexified Lie algebras and
$E_K$ for the $K$-finite vectors. On the real vector space
$X:=\operatorname{Mat}_{n,m}(F)$ put
\[
         \mathcal P:=\mathbb C[X]\exp(-\operatorname{tr}(xx^*)).
\]
Here and below polynomial functions have complex coefficients
in the real coordinates, and $*$ is transpose or conjugate
transpose. Differentiating \eqref{eq:matrix-action} makes
$\mathcal P$ a module for both $(\mathfrak g,K)$ and
$(\mathfrak g',K')$. The inclusion into $\mathcal S(X)$ gives a
map of relative Lie algebra complexes.

\begin{theorem}\label{thm:cmp}
Inclusion induces natural isomorphisms of
$(\mathfrak g',K')$-modules for all $i$,
\begin{equation}\label{eq:comparison}
  H_i(\mathfrak g,K;\mathcal P\otimes E_K)
             \longrightarrow T_i^{n,m}(E)_{K'\text{-fin}} .
\end{equation}
For every finite-dimensional $K'$-module $D$, the space
$(T_i^{n,m}(E)\otimes D)^{K'}$ is the homology of the finite
complex in \eqref{eq:finite-complex} below.
\end{theorem}

When $n=0$ the statement follows from the trivial action.
For $n>0$ the proof has two steps. First we fix a target
compact type and resolve its multiplicity space by functions
of $xx^*$. Proposition~\ref{prop:gram} shows that the polynomial
relations at each step generate all the corresponding
relations for Schwartz functions on the closed cone.
Then Proposition~\ref{prop:free} computes the homology of each
free term. The vanishing in positive degrees also holds for the
possibly nonadmissible coefficients in \eqref{eq:descent}.

\subsection{Resolving covariants on the Gram cone}\label{sec:cone}

Put
\[
 \mathcal Q_n:=\operatorname{Herm}_n(F),\qquad
 C_n:=\{q\in\mathcal Q_n:q\geqslant0\},\qquad \gamma(x):=xx^* .
\]
Thus $\mathcal Q_n$ is a real vector space of symmetric or Hermitian
matrices. Let $A_n:=\mathbb C[\mathcal Q_n]$, graded with linear
coordinates of degree two. For a finite-dimensional $K'$-module
$D$, consider the polynomial and Schwartz \emph{covariants}
\[
 R_D:=(\mathbb C[X]\otimes D)^{K'},\qquad
 \mathcal S_D:=(\mathcal S(X)\otimes D)^{K'} .
\]
The action on functions is by $f(x)\mapsto f(xk')$ and $A_n$
acts by pullback under $\gamma$.

\subsubsection*{Invariant tensors and finite generation}
Write $V_d:=\mathbb C^d$ for the standard representation
of $\operatorname{GL}_d(\mathbb C)$ and restrict it to $K_d$.
In tensor products of $V_d$ and $V_d^*$ the invariants are spanned
by tensors obtained by pairing factors. For $\operatorname U(d)$
each pair consists of a copy of $V_d$ and a copy of $V_d^*$.
For $\operatorname O(d)$ the symmetric form identifies the two.

Indeed, average an elementary tensor in an orthonormal basis.
This average is a joint moment of the columns of a random
orthonormal frame with invariant probability measure. Dual
factors correspond to conjugate columns. Given the preceding
columns, the last column is uniformly distributed on the unit
sphere in their orthogonal complement.
In the real case its odd moments vanish. The even moments are
sums of pairings with the orthogonal projection to this complement,
by polarizing the corresponding power of the squared norm.
In the complex case invariance under scalar rotations forces
equal numbers of columns and their conjugates in a nonzero
moment. The same polarization argument applies. Expand the
projection as the identity minus the sum of the preceding
rank-one projections and integrate successively. This leaves
exactly the indicated pairings.

To deduce that $R_D$ is finitely generated over $A_n$, first
write $D$ as a summand of a finite sum of tensor products of
copies of $V_m$ and $V_m^*$. Such a realization exists by
Stone--Weierstrass and orthogonality of compact types. Indeed,
the matrix coefficients of these tensor products span an algebra
that separates points and is closed under conjugation. Now pair the factors of a homogeneous
polynomial with each other or with the factors contributing
to $D$. Each pairing between two polynomial factors produces
a Gram coordinate. Once these coordinates are removed, the
remaining degree is bounded by the number of factors used
for $D$. This argument uses both sets of variables over $\mathbb C$,
where the complexified map is $(u,v)\mapsto uv$ for independent
matrices of sizes $n$ by $m$ and $m$ by $n$.

Give $\mathcal S(C_n)$ the quotient topology for restriction of
$\mathcal S(\mathcal Q_n)$. A smooth function vanishing on
$C_n$ is \emph{flat} there, meaning that all of its derivatives
vanish there, since the cone is the closure of its interior.
Even when $m<n$ and the image of $\gamma$ has empty interior,
we keep the whole cone. Since
$\operatorname{tr}\gamma(x)=\lVert x\rVert^2$, pullback followed
by polynomial multiplication is continuous to $\mathcal S(X)$.

\begin{proposition}\label{prop:gram}
Take a finite graded free resolution $A_n\otimes D_j$ of $R_D$,
with finite homogeneous bases. Replace each free term by
$\mathcal S(C_n)\otimes D_j$ and retain the polynomial matrices.
If $p_\alpha$ are the images of the chosen generators in
$A_n\otimes D_0$ under the augmentation, use the map
\[
       (f_\alpha)_\alpha\longmapsto
              \sum_\alpha p_\alpha(x)f_\alpha(xx^*)\in\mathcal S_D .
\]
The resulting augmented complex is strictly exact.
\end{proposition}

For an orthogonal action of a compact Lie group, let $\rho$
be the map defined by homogeneous generators of the invariant
polynomials. Astengo, Di Blasio and Ricci \cite[Theorem~6.1]{ADR}
construct a continuous linear right inverse to pullback by
$\rho$ on invariant Schwartz functions. Here we need to lift
covariants and all the successive relations among them.
The point is to prove exactness at the boundary, where the
rank can drop.

\begin{proof}
We use induction on $n$, starting with the point for $n=0$.
All differentials commute with multiplication by cutoffs on the
base, acting by pullback at the augmentation.

\subsubsection*{Away from the vertex}
Every nonzero point of the cone has a positive diagonal entry.
After a permutation assume $q_{11}>0$ and write
\begin{equation}\label{eq:slice}
 q=\begin{pmatrix}t^2&t b^*\\ t b&z+bb^*\end{pmatrix},
 \qquad
 x_0=\begin{pmatrix}t&0\\ b&x'\end{pmatrix},
 \qquad t>0 .
\end{equation}
Here $b\in F^{n-1}$ and $z\in C_{n-1}$. For $m>0$, a choice of
orthonormal frame puts any $x$ over this chart in the displayed
form, with $z=x'x'^*$. The remaining freedom is $K_{m-1}$ acting
on the right. Thus restriction to $x_0$ identifies smooth
covariants here with the smaller covariants, with parameters
$(t,b)$ and coefficient $D|_{K_{m-1}}$. Local choices of an orthonormal
frame extending the normalized first row give the smooth
inverse. A compact set of Gram matrices has compact inverse
image since $\operatorname{tr}(xx^*)=\lVert x\rVert^2$.

We need the same identification for the polynomial relations.
Localize $A_n$ at $q_{11}$ and adjoin $t$ with $t^2=q_{11}$.
Both operations preserve exact sequences of modules.
Localization is exact, and the second extension is free with
basis $1,t$. The resulting ring is
\[
 A'=B\otimes A_{n-1},\qquad B=\mathbb C[t,t^{-1},b]
\]
in the coordinates of \eqref{eq:slice}, where $b$ denotes all
complexified real coordinates. Restriction induces
\begin{equation}\label{eq:slice-ring}
 A'\otimes_{A_n} R_D\cong
 B\otimes R_{D|_{K_{m-1}}}^{\,n-1,m-1}
\end{equation}
with the superscript indicating the smaller matrix size.

Indeed, the normalized first row over the complexified chart is
a vector of square one in the orthogonal case and a vector and
covector pairing to one in the unitary case. The corresponding
homogeneous spaces are
$\operatorname O_m(\mathbb C)/\operatorname O_{m-1}(\mathbb C)$
and $\operatorname{GL}_m(\mathbb C)/\operatorname{GL}_{m-1}(\mathbb C)$.
Fixing the first row at the standard point leaves exactly the
variables $b,x'$ of the slice, with conjugate variables independent
in the unitary case. Adding a frame gives the product of the
complexified group with the slice. A regular covariant on the
slice extends by the group action to this product and is invariant
under change of frame. It descends to a regular function
by faithfully flat descent. Indeed, the frame projection is
smooth and surjective, and the two pullbacks agree on the
fibre product because two frames differ by the stabilizer.
The compact groups are Zariski dense in their complexifications,
and averaging commutes with localization at an invariant and
with the free extension adjoining $t$. This proves
\eqref{eq:slice-ring}.

Over $A'$ our resolution is now homotopy equivalent to the
extension by $B$ of a graded free resolution for the smaller
covariants. Both are free resolutions of the same module, so
comparison maps lift the identity and their composites are
homotopic to the identity. All matrices in these maps and
homotopies are smooth on the real chart and the augmentations
agree by \eqref{eq:slice-ring}. For $m=0$ the localized module
and the smooth target on this chart vanish. The localized free
complex then admits a contraction.

Take a cycle with support in a compact part of the chart and
transfer it to the smaller complex. Extend by zero in the
parameters and apply induction tensored with their Schwartz
space. This is legitimate since nuclear Fr\'echet tensor products
preserve strict exactness \cite[Lemma~2.3]{GX}. In the free terms
one tensors the defining restriction quotient. Its kernel consists
precisely of functions vanishing on every cone fibre, by the
vector-valued Schwartz description. In the last term use compact
averaging. Multiply the lift by a cutoff equal to one on
the original support and transfer it back. If the composite
of the comparison maps is $1-dH-Hd$, the image of this lift
is $u-dHu$ for the original cycle $u$. Adding $Hu$ gives a
lift of $u$ supported in any prescribed slightly larger
neighborhood. The same argument lifts an arbitrary covariant in
the last term. A finite partition of unity gives such lifts on
compact annuli away from zero.

\subsubsection*{At the vertex}
Take Taylor series in $q$ in the free terms and in $x$ in the
last term. They are well defined on restrictions by flatness.
With the specified basis degrees, weight two on $q$ and weight
one on $x$, the Taylor complex is the product of the homogeneous
parts of the polynomial resolution. Each part is exact. Lift
the Taylor series degree by degree and realize the resulting
series by Borel's lemma with a compact cutoff
\cite[p.~983, before Lemma~2.2.4]{AGKL}. Subtracting its
image leaves a flat cycle. This includes the augmentation, since
every homogeneous Taylor term of a covariant is a covariant.
For $m=0$ the augmentation target is a space of values at a
point, so its flat remainder is zero.

\subsubsection*{Summing the local lifts}
Split the flat cycle by a smooth partition of unity in
$\operatorname{tr}q>0$ given by dilates of a fixed bump by
$4^j$, $j\in\mathbb Z$. Rescale the pieces to one compact
annulus $A_0$ of the cone. On a free generator of degree $a$
the rescaling is $f(q)\mapsto2^{ja}f(4^jq)$ and on the last
term it is $f(x)\mapsto f(2^jx)$. These operations commute with
the differentials. The rescaled cycles $u_j$ satisfy
\begin{equation}\label{eq:rapid-annuli}
        p(u_j)=O_{p,N}(2^{-N\lvert j\rvert})
                 \quad\text{for every seminorm }p\text{ and every }N .
\end{equation}
For $j\to-\infty$ this follows from Taylor's estimate for a
flat function. For $j\to+\infty$ it follows from rapid decay.
To estimate a quotient seminorm, rescale an ambient
representative and multiply by a fixed compact cutoff equal to
one on $A_0$ and supported away from zero. The trace controls
the norm on the cone.

Choose a compact annulus $A_1$ containing $A_0$ in its relative
interior. In the preceding term take the closed subspace of
elements supported over $A_1$ whose images are supported over
$A_0$. It maps onto the closed space of cycles supported over
$A_0$, by the local assertion. The open mapping theorem and
\eqref{eq:rapid-annuli} allow the following choice of lifts.
For increasing defining seminorms $p_k$ choose strictly increasing
thresholds $J_k$ so that for $\lvert j\rvert\geqslant J_k$
a lift with $p_k\leqslant2^{-k\lvert j\rvert}$ is possible.
For each $j$ use the largest applicable $k$, choosing lifts
arbitrarily for the finitely many initial indices. The lifts
then satisfy \eqref{eq:rapid-annuli} for every fixed seminorm.

For each fixed Schwartz seminorm, inverse dilation increases
the bound by at most an exponential in $\lvert j\rvert$.
The same holds on the quotient by taking the infimum over
representatives. Hence the inverse dilates sum to a lift in
the Fr\'echet space.
Their image agrees with the given cycle off zero and hence
everywhere by continuity. Injectivity at the left end also
follows by restriction off zero. Images are now closed as
kernels of continuous maps, so exactness is strict.
\end{proof}
\subsection{Acyclicity on the closed positive cone}\label{sec:free}

Abbreviate $\mathcal Q_n,C_n,A_n$ to $\mathcal Q,C,A$ and assume
$n>0$. The action of $G$ on $C$ is $g\cdot q=gqg^*$, with
$(gf)(q)=f(g^{-1}\cdot q)$ on functions. Write $I$ for the
identity matrix and put
\[
 \Omega:=C^\circ,\qquad \Delta(q):=\det q,\qquad
 \rho:=\dim_{\mathbb R}(\mathcal Q)/n,\qquad
 \chi(g):=\lvert\det g\rvert^2 ,
\]
where $\chi$ uses the ordinary modulus over both fields.
Thus $\chi=\nu_n^2$ over $\mathbb R$ and $\chi=\nu_n$
over $\mathbb C$.
Congruence by $g$ multiplies $\Delta$ by $\chi(g)$ and Lebesgue
measure by $\chi(g)^\rho$, as one sees on positive diagonal
matrices. Use the trace inner product
$\langle z,q\rangle=\operatorname{Re}\operatorname{tr}(zq)$
on $\mathcal Q$ and extend it complex bilinearly. Write
$e_z(q):=\exp(-\langle z,q\rangle)$.
A map of complexes is a \emph{quasi-isomorphism} if it
induces an isomorphism on homology in every degree.

\begin{proposition}\label{prop:free}
For every smooth nuclear Fr\'echet representation $Y$ of $G$ of
moderate growth, the relative complex for
$\mathcal S(C)\widehat\otimes Y$ has closed boundaries and no
positive homology. If $E$ is Casselman--Wallach, inclusion
\begin{equation}\label{eq:free}
 C_\bullet(\mathfrak g,K;Ae_I\otimes E_K)
 \longrightarrow C_\bullet(\mathfrak g,K;\mathcal S(C)\widehat\otimes E)
\end{equation}
is a quasi-isomorphism. Degree zero on both sides is naturally
isomorphic to $(E_K)_K$.
\end{proposition}

The interior $\Omega$ is the contractible space $G/K$.
Contracting it to $I$ alone would miss distributions supported
on the boundary of $C$. We first pull back a cocycle in the
continuous dual complex by an integral operator. This gives
a density that vanishes to high order at the boundary.
The determinant character in the operator makes the same
estimate available for a primitive on $\Omega$. Extending
that primitive by zero then solves the equation on $C$.

\subsubsection*{Integration on the cone}
For an integer $k>\rho$ define
\begin{equation}\label{eq:cone-integral}
 I_k f(q)=c_k\int_C f(q+y)\Delta(y)^{k-\rho}\,dy,
 \qquad
 c_k^{-1}=\int_C e_I(y)\Delta(y)^{k-\rho}\,dy .
\end{equation}
This gives an isomorphism of Fr\'echet $G$-modules
\[
       I_k:\mathcal S(C)\otimes\chi^{-k}\longrightarrow\mathcal S(C),
       \qquad I_k^{-1}=\Delta(-\partial)^k ,
\]
with the gradient taken in the trace inner product.
Indeed, use an ambient Schwartz representative and multiply the
integral by a smooth cutoff in
$\operatorname{tr}q-\tfrac12\sqrt{1+\lVert q\rVert^2}$ equal
to one above $-1$ and zero below $-2$. Here $\lVert\cdot\rVert$
is the Frobenius norm. The cutoff is one near $C$. On its support,
for $y\in C$ we have
\[
 \operatorname{tr}(q+y)\geqslant
                   \tfrac12\lVert q\rVert+\lVert y\rVert-2 .
\]
Thus differentiation under the integral gives a continuous map
to ambient Schwartz functions. Restriction depends only on
$f|_C$, as do all constant coefficient derivatives.

For $z\in\Omega$, substitution by congruence with $z^{-1/2}$
gives $I_k e_z=\Delta(z)^{-k}e_z$. These exponentials span a dense subspace.
Indeed, the Laplace transform $z\mapsto T(e_z)$ of a continuous
functional $T$ on $\mathcal S(C)$ is holomorphic on
$\Omega+i\mathcal Q$. On $I+i\mathcal Q$ it is the Fourier
transform of $e_IT$. Vanishing on $\Omega$ forces it to vanish
identically, and multiplication by $e_I$ is injective on
distributions. The same argument with Taylor series at $I$
shows that $Ae_I$ is dense. Lemma~\ref{lem:tube} gives the
details. For the upper triangular subgroup with positive real diagonal,
Taylor expansion
also gives the comparison in Lemma~\ref{lem:frame}. Since $\Delta(-\partial)e_z=\Delta(z)e_z$,
the inverse formula follows. Changing variables in
\eqref{eq:cone-integral} gives the indicated twist.

\begin{proof}[Proof of Proposition~\ref{prop:free}]
Write $\mathfrak p:=\mathcal Q\otimes_{\mathbb R}\mathbb C$
for the complexified self-adjoint matrices, so that
$\mathfrak g=\mathfrak k\oplus\mathfrak p$. Dualize the smooth
relative chains continuously. Up to degree signs this gives
relative cochains with values in the continuous dual, by compact
averaging and $[\mathfrak p,\mathfrak p]\subseteq\mathfrak k$.
Let $T$ be a cocycle of degree $j>0$. We will solve the cochain
equation after pullback by $I_k\otimes 1$ for a sufficiently
large $k$.

\subsubsection*{A uniform estimate}
In a basis of $\bigwedge^j\mathfrak p$ each component of $T$
is a distribution supported in $C$ with
\[
 \lvert T(f\otimes v)\rvert\leqslant p(v)
 \max_{|\alpha|\leqslant L}\sup_x
       (1+\lVert x\rVert)^L\lvert\partial^\alpha f(x)\rvert
\]
for ambient tests $f$, a continuous seminorm $p$ on $Y$ and a
fixed $L$. Choose $k-\rho>L+2$. Pullback gives a density
$F_k(q)\,dq$ whose components are
\[
 F_k(q)[v]=c_k\,T_x\bigl(\mathbf1_C(q-x)
                  \Delta(q-x)^{k-\rho}\otimes v\bigr).
\]
The kernel, extended by zero, is $C^{L+1}$, since
each differentiation inside $C$ lowers the determinant exponent
by at most one and the remaining power vanishes on the boundary.
For $q$ in a compact set, the trace bounds all the sets
$C\cap(q-C)$ uniformly. Insert a single compact cutoff equal
to one near their union. The order estimate extends $T$ to
compactly supported $C^L$ tests, and the support condition makes
the result independent of the cutoff. The formula follows on
compact tests by integration in the $C^L$ norm. For each
$v$ it gives a $C^1$ density supported in $C$. Taking cutoffs
of radius $O(1+\lVert q\rVert)$ gives polynomial growth
for fixed $k$, with the same seminorm $p(v)$ for all $q$.
The formula therefore represents the pullback on all
Schwartz tests.

For $q\in\Omega$ put $w(q)=1+\lVert q\rVert+\lVert q^{-1}\rVert$.
We claim that
\begin{equation}\label{eq:cone-growth}
 |F_k(q)[v]|\leqslant C_k p(v)w(q)^N\Delta(q)^{k-\rho}
\end{equation}
with $N$ independent of $k$. Set $\epsilon$ equal to the smaller
of one and the least eigenvalue of $q$. Insert also a cutoff
equal to one near $C$ and supported within distance $\epsilon$
of it, with derivatives of order $a$ bounded by
$O(\epsilon^{-a})$. One obtains it by smoothing the indicator
of the $\epsilon/2$-neighborhood at scale $\epsilon/4$.
On the intersection of the supports of the cutoff and the
kernel we have
\[
        0\leqslant q-x\leqslant q+\epsilon I\leqslant2q .
\]
Hence $\Delta(q-x)\leqslant 2^n\Delta(q)$ and
$\lVert x\rVert=O(1+\lVert q\rVert)$. The losses from differentiating
the kernel at most $L$ times are bounded, after removing
$\Delta(q)^{k-\rho}$, by a fixed polynomial in $w(q)$ times a
constant depending on $k$. Here we use
$\Delta(q)^{-1}\leqslant\lVert q^{-1}\rVert^n$.
This proves \eqref{eq:cone-growth}.

\subsubsection*{A primitive with the same determinant factor}
Let $Y'(g)$ denote the contragredient action on the continuous
dual. In density coordinates the action after pullback is
\[
 F(q)\longmapsto\beta(g)F(g^{-1}\cdot q),\qquad
             \beta(g)=\chi(g)^{k-\rho}Y'(g).
\]
The exponent includes the inverse Jacobian. On $\Omega$ identify
a relative cochain $F$ with a $Y'$-valued form by
\begin{equation}\label{eq:form-cone}
 \alpha_{g\cdot I}(2gX_1g^*,\ldots,2gX_jg^*)
       =\beta(g)F(g^{-1}\cdot I)(X_1,\ldots,X_j),
       \qquad X_i\in\mathcal Q .
\end{equation}
Replacing $g$ by $gk$ replaces $X_i$ by
$\operatorname{Ad}(k^{-1})X_i$ for the same tangent vectors.
The $K$-equivariance of the cochain cancels the resulting
factor $\beta(k)$. Thus the form is well defined. It is
$K$-equivariant for left translation with values transforming
by $\beta|_K$. Conversely,
this equivariance makes the formula invertible, since all
solutions of $g^{-1}\cdot I=q$ differ by left multiplication
by $K$. Pull back to $G$ and differentiate on left invariant
fields. The derivative in direction $X$ differentiates both
$\beta(g\exp(tX))$ and $F(\exp(-tX)\cdot q)$, exactly the two
terms of the coefficient action. Brackets of two such fields
are vertical. Thus the differential becomes exterior
differentiation, tested against any $v\in Y$.

Apply the radial Poincar\'e homotopy to the closed form of $F_k$,
along $x_t=(1-t)I+tx$ for $0\leqslant t\leqslant1$.
For tangent vectors $W_1,\ldots,W_{j-1}$ at $x$, evaluate the
form at $x_t$ on $x-I,tW_1,\ldots,tW_{j-1}$ and integrate in $t$
from zero to one. This operation commutes with $K$.
After evaluation on any $v\in Y$, the local bounds for
the coefficients and their first derivatives and the smooth
orbit map of $v$ justify differentiation under the integral. To estimate the resulting
cochain $P_k$ at $q$, use
\[
 g=q^{-1/2},\quad x=q^{-1},\quad g_t=x_t^{1/2},\quad
 r_t=g^{-1}g_t=((1-t)q+tI)^{1/2},\quad q_t=x_t^{-1}.
\]
Passing to the form at $x_t$ by \eqref{eq:form-cone} and
back to the cochain at $q$ contributes the factor
$\beta(g)^{-1}\beta(g_t)=\beta(r_t)$. Since $r_t\cdot q_t=q$,
\[
   \chi(r_t)^{k-\rho}\Delta(q_t)^{k-\rho}
                   =\Delta(q)^{k-\rho}.
\]
Every other factor is bounded by a fixed power of $w(q)$
up to a constant independent of $k$. Indeed, the norms of $g,g_t,r_t$ and their inverses, and $w(q_t)$,
are bounded by such powers uniformly in $t$, by diagonalizing $q$.
The tangent vectors are $x-I$ and $2t gX_i g^*$, transported
back by congruence with $g_t^{-1}$ and division by two.
Moderate growth bounds $p(Y(r_t^{-1})v)$ by a fixed power of
$w(q)$ times a new seminorm $p_1(v)$. Thus
\[
      |P_k(q)[v]|\leqslant C'_k p_1(v)w(q)^M\Delta(q)^{k-\rho}
\]
for an $M$ independent of $k$.

We can now choose $k$ with $k-\rho>\max(L,M)+2$, since neither
exponent depends on $k$. As
$\Delta(q)\leqslant\epsilon(1+\lVert q\rVert)^n$,
the primitive extends by zero as a tempered density and is
$O(\epsilon^2)$ locally at the boundary. Its cochain
differential equals $F_k$ on all of $\mathcal Q$. To see this
on compact tests, cut off the region at distance at most $u$
from the complement of $\Omega$, with a transition of width $u$
and derivative $O(u^{-1})$. The distance inside the cone is
the least eigenvalue. All terms differentiating the cutoff
tend to zero by the quadratic estimate. This proves the
distributional identity. As a density supported in $C$, the
primitive depends only on the restriction of a test function
to $C$.
Undoing $I_k$ proves exactness of the dual in positive degrees.

In each positive degree the image of the transpose is the
kernel of the next transpose, hence weak-star closed.
The closed range theorem for Fr\'echet spaces gives closed
images for the chain differentials. Any continuous functional
vanishing on the boundaries in positive degree is now a
coboundary, so it vanishes on cycles as well. Separation gives
the required vanishing.

\subsubsection*{Degree zero and the polynomial subspace}
The map
\[
 U(\mathfrak g)\otimes_{U(\mathfrak k)}\mathbf1
             \longrightarrow Ae_I,\qquad 1\otimes1\longmapsto e_I
\]
is an isomorphism. Filter the left side by the number of
Lie algebra factors and the right side by polynomial degree.
By the Poincar\'e--Birkhoff--Witt theorem the associated
graded space on the left is the symmetric algebra of
$\mathfrak p$. An element $X\in\mathcal Q$ acts to leading
order by multiplication by
$2\langle X,q\rangle$. These linear forms identify the associated
graded map with the polynomial algebra isomorphism.

To compute the algebraic side of \eqref{eq:free}, filter
the complex by polynomial degree plus exterior degree. The leading complex
is the coordinate Koszul complex tensored with $E_K$ and projected
to compact coinvariants. Only constants in degree zero
remain, so $v\mapsto[e_I\otimes v]$ identifies $(E_K)_K$
with the degree-zero homology.

Since $Ae_I$ and $E_K$ are dense, the map on degree zero has
dense image. Its source is finite dimensional by admissibility
and its target is Hausdorff, so it is onto. To see injectivity,
take $\ell\in(E')^K$. In the dual of the twisted space the density
\[
       \mathbf1_\Omega(q)\Delta(q)^{k-\rho}
                     \ell(E(q^{-1/2})v)\,dq
\]
is invariant by \eqref{eq:form-cone} in degree zero, with constant
value $\ell$ in the form coordinates. It is tempered for large
$k$ by moderate growth, and invariant on the entire cone by
change of variables. Choose one $k$ for a basis of $(E')^K$.
These densities are independent by their values at $I$ and
remain so after undoing $I_k$. Since $\dim (E')^K=\dim(E_K)_K$,
the surjection is an isomorphism.
\end{proof}
\subsection{Comparison on each compact type}

\begin{proof}[Proof of Theorem~\ref{thm:cmp}]
Fix a finite-dimensional $K'$-module $D$. Tensor with $D$ and
take $K'$-invariants. Compact averaging commutes with homology
because the smooth boundaries are closed \cite[Theorem~1.1]{GX}.
Choose a \emph{minimal graded free resolution} in
Proposition~\ref{prop:gram}. At each step we lift a homogeneous
basis modulo the positive-degree ideal of $A$. In particular,
the matrices between free terms vanish at the origin. The
complexified row group is reductive, so we can choose the lifts
equivariantly in each finite degree. Hilbert's syzygy theorem
ensures that this process terminates. For the moment we omit
the factor $\nu_n^{-m/2}$ in the action of $G$.

On the polynomial side multiply each free term by $e_I$ and
the covariants by $e_I\circ\gamma$. On the smooth side take
the resolution of Proposition~\ref{prop:gram}. The inclusions
commute with all differentials and augmentations. The maps are
$(\mathfrak g,K)$-equivariant since congruence on the argument
of the Gaussian gives the same extra derivative on every term.
Restore the omitted scalar by twisting $E$.

Tensor with the coefficient and take relative chains.
Compact averaging preserves exactness, as does the completed
tensor product with the nuclear space $E$ on the smooth side.
Taking homology along the two resolutions thus computes the
two sides of \eqref{eq:comparison} on the chosen multiplicity
space. In the other order, apply Proposition~\ref{prop:free}
to $\nu_n^{-m/2}\otimes D_j\otimes E$ on each free term.
Only degree zero survives. Both double complexes are bounded,
and both reduce to
\begin{equation}\label{eq:finite-complex}
             \cdots\longrightarrow (D_1\otimes E_K)_K
                      \longrightarrow (D_0\otimes E_K)_K ,
\end{equation}
with terms finite dimensional by admissibility. To obtain its
differentials, express polynomial multiples of $e_I$ as enveloping
algebra derivatives of $e_I$ and transfer the derivatives to the
twisted coefficient by the \emph{antipode}, which reverses
products and sends each Lie algebra element $X$ to $-X$.
The twist is trivial on $K$ but enters this transfer.
On each free term the comparison sends $[e_I\otimes v]$
to the same class. It therefore induces the identity on
\eqref{eq:finite-complex}.

This proves the isomorphism for every compact type. Although the
resolutions were chosen separately, the original inclusion commutes
with $\mathfrak g'$ as well as $K'$, and is natural in $E$.
\end{proof}

\section{Homological dimension at each nilpotent orbit}\label{sec:degree}

At the zero orbit we bound the length of a projective resolution
and exhibit a character attaining the bound. For a general orbit
we apply this calculation after descent. We realize the required
character as the action on a nonzero Whittaker quotient and then
attain every lower degree with inputs of finite length.

Work in the category of all $(\mathfrak g,K)$-modules with
locally finite $K$-action, using the usual compatibility of the
two actions \cite[Definition~2.2.1]{AGS}. We do not impose
admissibility in this category. Put $\delta:=\max(2n-m,0)$.

\begin{theorem}\label{thm:bound}
For $n,m\geqslant0$ the projective dimension of $\mathcal P$
as a $(\mathfrak g,K)$-module is $B_F(\delta)$.
For every Casselman--Wallach coefficient $E$ one has
$T_i^{n,m}(E)=0$ for $i>B_F(\delta)$. At each pair of ranks
there is a character $\pi$ such that
$\Theta_{B_F(\delta)}(\pi)\ne0$.

More generally, if $Y$ is smooth nuclear Fr\'echet of moderate
growth and $H_i^{\mathcal S}(G,\omega_{n,m}\widehat\otimes Y)$
is Hausdorff, this group vanishes for $i>B_F(\delta)$.
\end{theorem}

\subsection{The dimension of the zero fibre}

\begin{proof}[Proof of the upper bounds]
We may assume $n>0$. Take the minimal homogeneous resolution
of $R_D$ used for \eqref{eq:finite-complex}. Its $j$-th space of
generators $D_j$ is $\operatorname{Tor}^{A_n}_j(\mathbb C,R_D)$,
since the differentials vanish at the origin. Resolve the residue
field by the coordinate Koszul complex. It follows that $D_j$ is
the $K'$-invariant part of the $j$-th Koszul homology of the
$d=\dim_{\mathbb R}\mathcal Q_n$ Gram coordinates on $\mathbb C[X]$
tensored with $D$. Compact projection is exact on these locally
finite modules.

Let $c$ be the codimension of the common zero locus over
$\mathbb C$. The Koszul homology vanishes above $d-c$.
Indeed, choose $c$ linear combinations of the Gram coordinates
forming a \emph{regular sequence}, so that each is a nonzero
divisor modulo its predecessors. To see that this is possible,
suppose $j<c$ have been chosen. The quotient of a polynomial
ring by a regular sequence of length $j$ has all its associated
primes of height $j$. None can therefore contain the ideal of
all the Gram coordinates, which has height $c$. Over the
infinite field $\mathbb C$ one can choose the next linear
combination outside their finite union. The resulting $c$
combinations are linearly independent. Complete them to an
invertible change of generators. The first $c$ Koszul factors
then resolve their quotient, leaving only $d-c$ factors.

For $F=\mathbb C$ the equations are $uv=0$. The locus
$\operatorname{rank}v=j$ has codimension $(n-j)(m-j)$ in the
space of $v$ and imposes $nj$ independent linear conditions on
$u$. Thus
\[
 c=\min_{0\leqslant j\leqslant\min(n,m)}
             \{(n-j)(m-j)+nj\}
   =\min_{0\leqslant j\leqslant\min(n,m)}\{nm-mj+j^2\}.
\]
The minimum occurs at $n$ for $m\geqslant2n$ and otherwise at
an integer nearest $m/2$. This gives $d-c=B_{\mathbb C}(\delta)$.

For $F=\mathbb R$ the equation is $xx^t=0$ over $\mathbb C$.
A rank-$j$ solution spans a totally isotropic row space, with
$0\leqslant j\leqslant j_0=\min(n,\lfloor m/2\rfloor)$. The
space of such planes has dimension $j(m-j)-j(j+1)/2$.
Indeed the symmetric Gram equations have surjective differential
on independent frames, and changing the frame subtracts $j^2$
parameters. Choosing the $n$ rows spanning the plane contributes
$nj$. Therefore
\[
 c=\min_{0\leqslant j\leqslant j_0}
              \{(n-j)(m-j)+j(j+1)/2\}.
\]
Successive differences are $3j+2-n-m<0$ for $j<j_0$.
At $j_0$ one obtains $d-c=h(h+1)/2$ with
$h=\lfloor\delta/2\rfloor$. This is the complexified
zero fibre. The real fibre used for Taylor expansion in
Proposition~\ref{prop:gram} consists just of the origin.

Thus $D_j=0$ for $j>B_F(\delta)$. The algebraic free terms
multiplied by $e_I$ are projective for $(\mathfrak g,K)$.
Indeed $Ae_I$ is induced from $K$, and tensoring with the
finite-dimensional module $D_j\otimes\nu_n^{-m/2}$ gives another
such induced module. Maps out of it are compact intertwiners
on the inducing space, an exact functor by compact semisimplicity.
Taking the direct sum of these resolutions over the target
compact types, with their type spaces restored, resolves all
of $\mathcal P$ in the asserted length.

For $Y$ as in the theorem take relative chains on the smooth
resolution of Proposition~\ref{prop:gram}, twisted as above.
As in the proof of Theorem~\ref{thm:cmp}, taking homology in
the resolution direction computes the complex projected to the
chosen target type. In the other order Proposition~\ref{prop:free}
leaves only degree zero on each free term. This argument with
bounded complexes needs no separation of the resulting homology.
It proves vanishing on each compact projection in degrees above
the length. When the homology in question is Hausdorff, the
compact projections detect it by density. For Casselman--Wallach
coefficients Geng and Xue \cite[Theorem~1.1]{GX} give the
required Hausdorff property.
\end{proof}

\subsection{Characters attaining the bound}\label{sec:lower}

When the bound is positive, we choose a square-zero orbit so
that the residual matrix space is a point for even $\delta$
and a single column for odd $\delta$.

\begin{proof}[Proof of sharpness in Theorem~\ref{thm:bound}]
It suffices to exhibit the characters. Indeed, any shorter
projective resolution of $\mathcal P$ would force the left side
of \eqref{eq:comparison} to vanish in the asserted top degree.
Tensoring with $E_K$ preserves projectives by the tensor identity
for modules induced from $K$ and passage to direct summands.

If $\delta\leqslant1$, take $\pi=\nu_n^{-m/2}$. Evaluation at
the zero matrix gives a nonzero lift in degree zero. For
$\delta\geqslant2$ the orbits chosen below have
$d_n(\mu)=(1^n)$, so the coefficient in \eqref{eq:descent}
is the restriction of the character $\pi^\vee$.

If $\delta=2h$, take
\[
 \mu=(2^{n-h}),\qquad
 \pi=
 \begin{cases}
    \operatorname{sgn}(\det)^{h+1} & F=\mathbb R,\\
    \mathbf1_n & F=\mathbb C .
 \end{cases}
\]
Here $(s,b)=(h,0)$. The top exterior line for $G_h/K_h$ survives
in the relative complex with coefficient $\pi^\vee|_{G_h}$.
Indeed, the action of $K_h$ on the top exterior line is the
\emph{orientation character}. Over $\mathbb R$ this is
$\operatorname{sgn}(\det)^{h+1}$, as a reflection negates
$h-1$ independent entries of a symmetric matrix. Over
$\mathbb C$ it is trivial by connectedness. The coefficient
cancels this action and its differential is zero. Brackets
of two self-adjoint matrices lie in the compact Lie algebra. The degree is $h(h+1)/2$ over $\mathbb R$ and $h^2$
over $\mathbb C$.

If $\delta=2h+1$, take
\begin{equation}\label{eq:odd}
 \mu=(2^{n-h-1},1),\qquad
 \pi=
 \begin{cases}
   \nu_n^{1/2}\operatorname{sgn}(\det)^{h+1} & F=\mathbb R,\\
   \det/\lvert\det\rvert & F=\mathbb C .
 \end{cases}
\end{equation}
The modulus in the angular character is Euclidean. Now
$(s,b)=(h+1,1)$. In the residual vector model the multiplier
of $f(g^{-1}x)$, including $\pi^\vee$, is
$\nu_{h+1}^{-1}\operatorname{sgn}(\det)^{h+1}$ over $\mathbb R$
and $\det^{-1}$ over $\mathbb C$.

On the homogeneous Taylor term of degree $j$ at zero the
infinitesimal positive scalar acts by $-(h+1)-j$ in both
cases. The \emph{full jet} at zero consists of all these
terms, with no convergence condition. Borel's lemma makes
the Taylor map onto this product, and the open mapping
theorem gives the product topology on the quotient.
The scalar action has a continuous inverse, computed
componentwise. If $L$ denotes exterior multiplication by the
central direction, $dL+Ld$ is the scalar action. Composing
$L$ with the inverse scalar action contracts the complex of jets. The kernel of the Taylor
map consists of functions flat at zero, so extension by zero
from the open orbit of nonzero vectors induces an isomorphism
on homology.

The stabilizer of the first basis vector has elements
$\left(\begin{smallmatrix}1&u\\0&A\end{smallmatrix}\right)$
with $A\in G_h$. Its \emph{unipotent radical} consists of
the elements with $A=1$. Conjugation by $G_h$ acts on the row by
$u\mapsto uA^{-1}$. Thus its modulus is $\nu_h(A)^{-1}$.
Shapiro's lemma in Section~\ref{sec:columns}
multiplies the fibre by the inverse modulus, leaving
$\operatorname{sgn}(\det A)^{h+1}$ over $\mathbb R$ and
$\overline{\det A}$ over $\mathbb C$.

Write $\mathfrak u$ for the complexified Lie algebra of the
unipotent radical. The radical is abelian and acts trivially
on the fibre. The only brackets involving $\mathfrak u$ that
contribute to the differential come from infinitesimal
conjugation by $G_h$. In particular, the differential
preserves the number of $\mathfrak u$-factors. The complex splits as a
direct sum of relative complexes for $G_h$, with the fibre
tensored by $\bigwedge^j\mathfrak u$ and degrees shifted by $j$.

Over $\mathbb R$ only $j=0$ has weight zero under positive
scalar matrices. Over $\mathbb C$ the summand of holomorphic
and antiholomorphic degrees $(p,q)$ has central weights
$(-p,h-q)$. Invariance under scalar rotations requires the
weights to agree, and a nonzero sum of weights contracts the
complex by the same scalar argument as above. Thus only
$(p,q)=(0,h)$ survives, with the conjugate determinant
canceled. The top class for $G_h/K_h$ constructed above thus
gives a nonzero class in degree $h(h+1)/2$ over $\mathbb R$
and in degree $h^2+h$ over $\mathbb C$.
\end{proof}

\begin{example}\label{ex:nine}
For $F=\mathbb C$ and $m=2n-9\geqslant n$ the two minimizing
ranks in the zero fibre are $n-5$ and $n-4$. Its codimension is
$n^2-20$. Thus the entire degree-$21$ group vanishes, in particular
the model at $(2^{n-6},1^3)$ with residual pair $(6,3)$. In
degree $20$ the character in \eqref{eq:odd} has a nonzero model
at $(2^{n-5},1)$, with residual pair $(5,1)$.
\end{example}

\subsection{Effacing positive degrees}\label{sec:efface}

To pass from the highest degree to lower ones, we need a
surjection in the Casselman--Wallach category that induces zero
on positive homology. The projective modules used above generally
have infinite length. We can also preserve a \emph{generalized
infinitesimal character} $\chi$, meaning that some power of the
maximal ideal $\ker\chi$ in the enveloping center annihilates
the module.

\begin{proposition}\label{prop:efface}
For every Casselman--Wallach $E$ there is a surjection
$\widetilde E\to E$ in the same category such that
\[
          T_i(\widetilde E)\longrightarrow T_i(E)
                  \quad\text{is zero for every }i>0 .
\]
If $E$ has a generalized infinitesimal character, one can take
$\widetilde E$ with the same generalized infinitesimal character.
\end{proposition}

\begin{proof}
The $T_i(E)$ have finite length and only finitely many are
nonzero. Choose a finite-dimensional $K'$-module $D$ such that
$(V\otimes D)^{K'}\ne0$ for every simple constituent $V$ of any
$T_i(E)$ with $i>0$. It suffices to make the induced maps zero
after tensoring with $D$ and taking $K'$-invariants. Otherwise
a simple constituent of a nonzero image would be detected by
this exact functor.

Write $Z$ for the center of $U(\mathfrak g)$. Take a finite
$K$-stable generating space $L$ of $E_K$, and set
\[
 Q=U(\mathfrak g)\otimes_{U(\mathfrak k)}L,\qquad
 I=\operatorname{Ann}_Z E_K .
\]
The ideal $I$ has finite codimension. The natural map $Q\to E_K$
factors through $Q/I^tQ$ for all $t\geqslant1$. These
finitely generated quotients are annihilated by an ideal of
finite codimension in $Z$, hence have finite length. Their
Casselman--Wallach \emph{globalizations} are the representations
with these modules of $K$-finite vectors
\cite[Theorems~2.2.2 and 2.2.4]{AGS}. We will use one of them
for $\widetilde E$.

Apply the algebraic construction of \eqref{eq:finite-complex}
to $Q$. It gives a complex
\[
               C_j=(D_j\otimes Q)_K,\qquad
               d_j:C_j\longrightarrow C_{j-1},
\]
exact in positive degrees. Indeed it computes the projected
relative homology with coefficient $Q$, and
$\mathcal P\otimes Q$ is induced from $K$. The differentials
are $Z$-linear for the action on $Q$ by naturality. The complex
for $Q/I^tQ$ is $C_\bullet/I^tC_\bullet$ by compact projection.

Each $C_j$ is finitely generated over $Z$. In the enveloping algebra
filtration its associated graded space is
$(S(\mathfrak p)\otimes L\otimes D_j)^K$. We record also a
degree bound for later use. Suppose that a $K$-module $B$
embeds in a finite direct sum of tensor products, each with
at most $d(B)$ factors from $V_n,V_n^*$. For $n>0$ identify
$\mathfrak p^*$ with symmetric matrices in the orthogonal case
and all matrices in the unitary case. Over the ring generated
by the functions $X\mapsto\operatorname{tr}(X^r)$,
$1\leqslant r\leqslant n$, we have
\begin{equation}\label{eq:operatorbound}
 (S(\mathfrak p)\otimes B)^K
 \quad\text{is generated in degrees at most }
          (n-1)\lfloor d(B)/2\rfloor .
\end{equation}
Finite generation at rank zero is immediate. To prove the bound,
polarize the matrix variable and use the pairings of
Section~\ref{sec:cone}. Draw a vertex for each matrix, with
one edge for each of its two indices paired by a contraction.
The result consists of cycles and paths with endpoints among
the tensor factors for $B$. In the unitary case the standard and
dual factors orient the paths. Setting all matrix variables
equal turns the cycles into traces of powers and the paths
into entries of matrix powers, including the zeroth power. Projections
to $B$ and to symmetric matrices split equivariantly.
Cayley--Hamilton and Newton's identities reduce the traces to the
first $n$ and each path to length at most $n-1$. At most
$\lfloor d(B)/2\rfloor$ paths occur. This proves
\eqref{eq:operatorbound}. Symmetrizing an invariant polynomial
on $\mathfrak g^*$ gives a central element with that polynomial
as its \emph{principal symbol}, its highest component in the
associated graded algebra. The traces of matrix powers are
restrictions of such symbols, using one factor over $\mathbb C$.
Lifting generators and inducting on the degree proves finite
generation over $Z$.

By Artin--Rees over the noetherian ring $Z$, for all sufficiently
large $t$ and all $j>0$,
\[
       \operatorname{im} d_j\cap I^tC_{j-1}
                              \subseteq I\operatorname{im}d_j .
\]
Lift a cycle modulo $I^t$ to $c\in C_j$. By the inclusion,
$d_j c=d_j c'$ for some $c'\in IC_j$. Now $c-c'$ is a boundary
in $C_j$, and $c'$ maps to zero in the complex for $E_K$.
Thus the induced map on the chosen multiplicity space vanishes.
Theorem~\ref{thm:cmp} and the choice of $D$ give the assertion.
If $I$ contains a power of one maximal ideal, so does $I^t$.
\end{proof}

To identify these homology groups with left derived functors,
first consider a short exact sequence of coefficients.
Nuclearity and compact averaging give a short exact sequence
of complexes. The connecting
maps are continuous by lifting on the closed space of preimages
of cycles and applying the open mapping theorem. By Geng and Xue
\cite[Theorem~1.1]{GX}, the terms of the resulting long exact
sequence are Casselman--Wallach representations.
All maps therefore have closed image
\cite[Corollary~2.2.5\textup{(ii)}]{AGS}, so
Corollary~\ref{cor:exact} lets us apply $\mathsf J_\mu$
to the long exact sequence. Both $T_\bullet$ and
$\mathsf J_\mu T_\bullet$ are thus homological
$\delta$-functors, with the second taking values in vector
spaces. Proposition~\ref{prop:efface} shows that both are
\emph{effaceable} in positive degrees. For each coefficient
one surjection onto it induces zero in every such degree.
For clarity, let $F_\bullet$ denote either functor. Given any
homological $\delta$-functor $S_\bullet$ with the same source
and target, a natural map $S_0\to F_0$ extends uniquely to a map
$S_\bullet\to F_\bullet$. Indeed, choose such a surjection
$B\to E$ with kernel $A$. For $i>0$ the connecting map
identifies $F_i(E)$ with the kernel of
$F_{i-1}(A)\to F_{i-1}(B)$. The composite
$S_i(E)\to S_{i-1}(A)\to F_{i-1}(A)$ lands in this kernel
and thus determines the extension inductively. Two choices
give the same map by passage to their fibre product over $E$.
The same construction with the pullback of a surjection along
a morphism gives naturality. Refining any short exact sequence
in this way gives compatibility with its connecting maps.
\subsection{Induction and rows of length one}\label{sec:products}

We use parabolic induction both to realize a prescribed source
orbit and to obtain a nonzero lift in degree zero.
For a block triangular subgroup $P$, \emph{normalized parabolic
induction} of a representation $\tau$ of its diagonal blocks
uses left translation on smooth functions satisfying
$f(gp)=\delta_P(p)^{-1/2}\tau(p)^{-1}f(g)$. Here $\tau$ is
trivial on the unipotent radical. Inverting the argument gives
the convention of Aizenbud, Gourevitch and Sahi
\cite[Notation~2.4.1]{AGS}.
Write $\times_-$ for the lower block parabolic in the given
order of the factors. An empty block contributes the trivial
group and representation.

Normalized induction of irreducible unitary representations
of the general linear groups is irreducible and independent
of their order. Indeed, the unitary classification
\cite[\S2.4, p.~3591]{GOSS} describes the irreducible
unitary representations as products of members of a specified
family. Every finite list from this family gives an irreducible
unitary representation. Transitivity of induction lets us
concatenate the lists for the inducing factors. The product is independent
of order in the Grothendieck group \cite[\S2.4.1]{AGS}, hence
also up to isomorphism in this case. This applies to either
parabolic, since a block permutation changes the lower one
into the upper one with reversed block order. In particular
we may induce arbitrary unitary determinant characters on the
blocks. A common real twist preserves irreducibility.

\subsubsection*{Restriction to square matrices}
Suppose $m=n+r$ with $r\geqslant0$ and $E$ is irreducible.
We use the nonzero map
\begin{equation}\label{eq:square}
             T_0^{n,m}(E)\longrightarrow E\times_-\mathbf1_r
\end{equation}
of Chen, Li, Long, Tang and Zou
\cite[Lemma~4.6 and the following display]{CLLTZ}.

To see the normalization, restrict a Schwartz function to matrices
$(X,0)$ with $X$ square. This is a surjection, and the resulting
source action is the square oscillator twisted by $\nu_n^{-r/2}$.
After taking coinvariants with $E$ we can pass to the
equal-rank quotient $\nu_n^{-r/2}E$ of Fang, Sun and Xue
\cite[Theorem~1.2]{FSX}.
The lower target radical acts trivially at $(X,0)$, and the last
block acts by $\nu_r^{n/2}$. These two powers of the determinant
give the square root of the lower parabolic modulus. Frobenius
reciprocity gives \eqref{eq:square}.

In particular, $T_0^{n,m}(E)$ is nonzero for $m\geqslant n$.
For unitary $E$ the target is irreducible, so the map realizes
the unique irreducible quotient of $T_0^{n,m}(E)$.

\subsubsection*{A prescribed maximal orbit}
For a Casselman--Wallach representation $X$, its \emph{annihilator
variety} is the zero set in the complexified Lie algebra dual of
the principal symbols of all enveloping algebra elements acting
by zero on $X$ \cite[\S2.3]{AGS}.
For general linear groups, Gomez, Gourevitch and Sahi
\cite[Theorem~E and \S3.3.1]{GGS} identify the partitions
in $\operatorname{WO}(X)$ with the Jordan types in the real
locus of this variety. Indeed, their Theorem~E characterizes
occurrence by inclusion in the wave front set, which equals
that real locus for our groups. In particular
$\operatorname{WO}(X)$ is downward closed in dominance
order. For irreducible $X$ the annihilator variety is a single
orbit closure, with the same partition in
both complexified factors if $F=\mathbb C$
\cite[\S\S2.3--2.3.1]{AGS}. Thus $X$ has a largest partition.

Over $\mathbb R$ the compact group is disconnected, so the
compact-finite module need not be simple as a Lie algebra
module. Take a simple Lie algebra quotient, which exists by
finite generation. Its kernel is stable under the identity
component of the compact group. Intersecting with its translate
by a reflection gives a submodule stable under the whole compact
group, hence zero. Thus the compact-finite module embeds in the
sum of the two quotients. They have the same annihilator
variety, since conjugation by the reflection is inner over
$\mathbb C$. Their common orbit closure is therefore the
annihilator variety of $X$.

Now let $X$ be any Casselman--Wallach representation and
$\alpha$ a maximal element of $\operatorname{WO}(X)$.
By Corollary~\ref{cor:exact}, $\alpha$ is the largest partition
of each composition factor that contributes to $\mathsf J_\alpha(X)$.
For each such factor the space of functionals is finite
dimensional by the finiteness theorem of Gomez, Gourevitch
and Sahi \cite[Corollary~G\textup{(i)}]{GGS}. The Whittaker
quotient is then finite dimensional as well, since continuous
functionals separate points. Exactness gives the same conclusion
for $\mathsf J_\alpha(X)$.

The next lemma lets us prescribe the largest partition and
control the action of $\operatorname{GL}(B_1)$ on the rows
of length one.
When the first inducing factor is a character, it determines
this action. The other factors are free to adjust the
infinitesimal character.

\begin{lemma}\label{lem:test}
Let $\alpha\vdash n$ have column lengths $d_1,\ldots,d_k$.
Let $I$ be normalized induction from the lower block parabolic
of these sizes, with inducing representation
$\tau=\boxtimes_{j=1}^k\tau_j$ and each $\tau_j$ irreducible
and finite dimensional. Its largest partition is $\alpha$, and
$\mathsf J_\alpha(I)$ is a nonzero quotient of $\tau|_{M_\alpha}$.
In particular, if $\tau_1$ is a character, $\operatorname{GL}(B_1)$
acts on this quotient by the restriction of $\tau_1$.

For each $\alpha$ there is an irreducible $E_\alpha$ with
largest partition $\alpha$ and $\dim\mathsf J_\alpha(E_\alpha)=1$.
On any given block $G_s$ of $\operatorname{GL}(B_1)$, the character
on this line can be prescribed arbitrarily.
\end{lemma}

\begin{proof}
The induction formula for annihilator varieties
\cite[Theorem~2.4.2]{AGS} gives largest partition $\alpha$.
Indeed the $j$-th power of a strictly lower block triangular
matrix has rank at most the sum of the column lengths past $j$.
The successive diagram projections attain all the bounds at
once. This applies in each complexified factor.

Return to the column spaces $V_j$ of Section~\ref{sec:whit}
for $\alpha$. Write $U=U_\alpha$, $\chi=\chi_\alpha$, and
let $P$ be the inducing parabolic. We claim that a $(U,\chi)$-functional on
$I$ is determined by its restriction to the open cell $UP/P$.
First observe that at a flag $y$ outside the cell the character
is nontrivial on its stabilizer in $U$. Otherwise, writing $\mathfrak u$ and
$\mathfrak p_y$ for the Lie algebras over $F$ of $U$ and of
the flag stabilizer, we would have $\operatorname{tr}(eY)=0$
on $\mathfrak u\cap\mathfrak p_y$. Over $\mathbb C$ apply
the real character differential to both $Y$ and $iY$. The
functional on $\mathfrak u$ then extends by zero on
$\mathfrak p_y$ and hence is given by pairing with a matrix
$A$ annihilating $\mathfrak p_y$.

Such an $A$ sends each step of the flag into the next smaller
step. Its strictly lower blocks are those of $e$, the
surjections $V_j\to V_{j+1}$ on the first subdiagonal and
zeros below it. Consequently the image of $A^r$ projects onto
$\bigoplus_{j>r}V_j$. Indeed the blocks from $V_j$ to $V_{j+r}$
are surjective and all blocks farther below the diagonal vanish.
That image lies in the flag step of exactly this dimension.
These projections identify every step with the corresponding
coordinate subspace, which characterizes the open cell.

To rule out distributions on the boundary, stratify it by the
finitely many orbits of the upper block parabolic. Stabilizers
in $U$ vary smoothly with constant dimension along each
stratum, since this
parabolic normalizes $U$. If an equivariant distribution is
supported on the boundary, work near a stratum open in the
union of strata meeting its support, and take its highest
normal symbol. This is the coefficient of the highest normal
derivatives of a test section, a distribution along the stratum
with values in a finite-dimensional bundle. Taylor expansion in
normal coordinates up to the local order of the distribution
gives this description.

Now regard all Lie algebras as real and complexify them.
Choose a local smooth section of the stabilizer algebras on
which the character differential is one. Express it in a
fixed basis of the complexified Lie algebra of $U$. Form the
corresponding linear combination of the infinitesimal equations
on the symbol, multiplying by the smooth coefficients only
after differentiation. The tangential
vector fields cancel. In the density term we get the trace
of the linearized action of a fixed stabilizer element at
each point, since no derivative falls on the coefficients.
This trace vanishes by unipotence. On the fibre and the normal
tensors the stabilizer element acts nilpotently. Subtracting
the character differential therefore gives a pointwise
invertible bundle map. Applying its smooth inverse shows that
the symbol vanishes. Descending through the normal orders
proves the claim.

On compactly supported sections of the open cell, the quotient
is integration against $\chi^{-1}$ with values in $\tau$, by
uniqueness of Haar measure after twisting. For $c\in M_\alpha$
the action on this integral is
$D_\alpha(c)^{1/2}\tau(c)$. In fact the inducing half-modulus
is $D_\alpha(c)^{-1/2}$ and the change of variables contributes
$D_\alpha(c)$. The normalization in \eqref{eq:columns} cancels
the remaining factor. Every functional on $\mathsf J_\alpha(I)$ kills the
compactly supported sections on the cell with zero integral.
Thus the map to this quotient factors on those sections through
$\tau$. Its image is dense by the restriction claim and
separation. Since $\tau$ is finite dimensional, this image is
the whole quotient. The factor $\operatorname{GL}(B_1)$ acts
only on the first column.

Finally take all $\tau_j$ to be characters. The quotient is
then a line. By
Corollary~\ref{cor:exact} exactly one composition factor, counted
with multiplicity, contributes it. Its largest partition must
be $\alpha$. Since every character of $G_s$ factors through the
determinant, choosing the first character gives the prescribed
action.
\end{proof}
\subsection{The degree interval for a fixed orbit}\label{sec:degrees}

\begin{proof}[Proof of Theorem~\ref{thm:profile}]
Let $x$ have partition $\mu$ and put
\[
       a=\operatorname{rank}x,\qquad e=\operatorname{rank}x^2.
\]
We first prove vanishing for every coefficient. If $a>n$ this
is Theorem~\ref{thm:descent}. Otherwise use the notation of that
theorem. Each Jordan block of length at least two contributes
two boxes to the first two columns. Hence
\[
 b=m-2a+e,\qquad s=n-a,\qquad 2s-b=2n-m-e .
\]
In \eqref{eq:descent} the coefficient restricted to $G_s$ is
smooth nuclear Fr\'echet of moderate growth. The homology is
Hausdorff by the same formula. The last part of
Theorem~\ref{thm:bound} therefore gives the required upper bound.

\subsubsection*{A common infinitesimal character}
Record the infinitesimal character by its \emph{Harish--Chandra
parameter}, a multiset in each complexified factor. We use
the shift $\rho_j:=((j+1-2k)/2)_{k=1}^j$, so a highest weight
$\gamma$ gives the multiset of entries of $\gamma+\rho_j$.
Write $\Lambda(E)$ for this parameter of $E=\pi^\vee$.
For an integer $p\geqslant0$ put $c_p=0$ if $p$ is even.
If $p$ is odd, put $c_p=-1/2$ over $\mathbb R$
and $c_p=(-1/2,1/2)$ in the holomorphic and antiholomorphic
factors over $\mathbb C$. Adding a scalar translates
every entry of a multiset. For every $\mu$ with $a\leqslant n$
we will attain the endpoint with an irreducible coefficient
$E$ satisfying
\[
                        \Lambda(E)=\rho_n+c_m .
\]

For the residual pair $(s,b)$ choose a character of $G_s$
with parameter $\rho_s+c_b$ for which $T_i^{s,b}$ is nonzero
at the endpoint. If the
endpoint is positive, take the contragredient of the character
in the proof of Theorem~\ref{thm:bound} for that pair, retaining
the prescribed sign over $\mathbb R$. If the endpoint is zero
and $s>0$, then $s\leqslant b$ and any character with the given
parameter works by \eqref{eq:square}. For $s=0$ the trivial
coefficient gives a line in degree zero.

The first column of $\lambda=d_n(\mu)$ has length $t=n-e$,
since the boxes to its right are just the $e$ boxes past the
second column of $\mu$.
Use the induction of Lemma~\ref{lem:test}, with first factor
the character of $G_t$ given by the same determinant character
as on $G_s$, choosing the parameter $\rho_t+c_b$ also when
$s=0$. In each factor one has
\[
                   \rho_t+c_b\ \subseteq\ \rho_n+c_m .
\]
Indeed $b\equiv m+e\bmod 2$. For $e$ even remove $e/2$
entries from each end. For $e$ odd remove $(e-1)/2$ at one
end and $(e+1)/2$ at the other, as prescribed by the shift
of half a unit.

Distribute the remaining entries among the other columns
according to their lengths. Each set of $j$ entries specifies
a finite-dimensional inducing factor on $G_j$. Order them
decreasingly and subtract $\rho_j$. The result is a highest
weight with nonnegative integral consecutive differences.
Over $\mathbb C$ do this in both factors. The two weights
differ entrywise by integers, as required for a representation
of the real group. Normalized induction takes the union of
the parameters, giving precisely $\rho_n+c_m$.

Take a simple constituent $E$ contributing to the nonzero
Whittaker quotient at $\lambda$ in Lemma~\ref{lem:test}.
By Corollary~\ref{cor:exact}, $\mathsf J_\lambda(E)$ is a
nonzero subquotient of the corresponding quotient of the
induction. In particular it is finite dimensional and $G_s$
acts by the prescribed character.
Thus \eqref{eq:descent} gives nonvanishing at the endpoint.
The corresponding functional space is nonzero because
the quotient is Hausdorff and locally convex.

\subsubsection*{Filling the interval}
Suppose $\mathsf J_\mu T_j(E)\ne0$ for an irreducible
$E$ and $j>0$. Write $E_1$ for the kernel of the surjection
in Proposition~\ref{prop:efface}. The connecting map gives
an injection
\[
        \mathsf J_\mu T_j(E)
               \hookrightarrow
                       \mathsf J_\mu T_{j-1}(E_1).
\]
By a composition series and exactness at the middle term, some
irreducible constituent of $E_1$ has a nonzero model in degree
$j-1$. A power of the original maximal ideal of the center
annihilates $E_1$. On each simple constituent the center acts
by scalars, hence by the original character. Iteration gives
all the required inputs $\pi=E^\vee$.

\subsubsection*{The target character}
It remains to check that the target infinitesimal character
is independent of the orbit and the degree. Whenever the
center acts on $E$ by scalars, the same holds for each
nonzero $T_i(E)$, with parameter determined by
\begin{equation}\label{eq:centers}
 \Lambda(T_i(E))\sqcup\rho_{(n-m)_+}
               =\Lambda(E)\sqcup\rho_{(m-n)_+}.
\end{equation}
The multiset equation means equality of all positive power
sums. To verify the corresponding central operator identities
on the oscillator, first act on polynomials without the Gaussian.
For a partition $\beta$ let $\mathbb S_\beta$ denote the
\emph{Schur functor}, giving the polynomial representation of
highest weight $\beta$ on a space of dimension at least
$\ell(\beta)$ and zero otherwise. Here $V_d=\mathbb C^d$ as in
Section~\ref{sec:cone}. The Cauchy decomposition pairs
$\mathbb S_\beta(V_n^*)$ with $\mathbb S_\beta(V_m)$ for
$\ell(\beta)\leqslant\min(n,m)$. Over $\mathbb C$ the same calculation
applies separately to the conjugate variables. Including the
two twists in \eqref{eq:matrix-action}, the dual of the source
factor and the target factor have parameters
\[
                \beta+\rho_n+m/2,\qquad
                \beta+\rho_m+n/2 ,
\]
respectively. Their first $\min(n,m)$ entries agree and the
remaining string is $\rho_{|n-m|}$. Thus each target power sum
equals the antipode of its source counterpart up to the scalar
difference in \eqref{eq:centers}. A differential operator
annihilating all polynomials is zero, since polynomials realize
arbitrary finite jets at any point. The central operator
identities therefore hold on polynomial Gaussians as well.

On \eqref{eq:finite-complex} the source central action on the
oscillator lifts by the same central action on the resolution.
Taking diagonal coinvariants transfers it by the antipode to
$E_K$. The two antipodes cancel. Since the power sums generate
the symmetric polynomials, this proves \eqref{eq:centers} on
compact-finite vectors and hence by continuity on $T_i(E)$.
In particular, the common source parameter fixes the target
parameter.
\end{proof}

\subsection{Exactness and the largest orbit in each degree}

\begin{corollary}\label{cor:exactness}
The functor $E\mapsto\mathsf J_\mu T_0^{n,m}(E)$ on
Casselman--Wallach representations is exact precisely when
\[
       \operatorname{rank}x>n
       \qquad\text{or}\qquad 2n-m-\operatorname{rank}x^2\leqslant1 .
\]
In the first case it is zero. In particular $T_0^{n,m}$ is
exact if and only if $\mathcal P$ is projective, equivalently
$m\geqslant2n-1$.
\end{corollary}

\begin{proof}
If degree one vanishes, the long exact sequence gives exactness.
If it occurs, the injection in the preceding proof for $j=1$
exhibits a nonzero kernel after applying the degree-zero functor
to $E_1\hookrightarrow\widetilde E$. Use Theorem~\ref{thm:profile}
and $B_F(d)=0$ precisely for $d=0,1$. The zero orbit gives
$T_0$ itself, and Theorem~\ref{thm:bound} gives the projectivity
criterion.
\end{proof}

One can also fix the degree and let the orbit vary. Denote by
$\downarrow\eta$ the set of partitions dominated by $\eta$.

\begin{corollary}\label{cor:maximum}
Fix $n,m\geqslant1$ and $0\leqslant i\leqslant B_F((2n-m)_+)$.
There is an irreducible $\pi_i$ such that
\[
 \operatorname{WO}(\Theta_i(\pi_i))
   =\bigcup_{\pi\ {\rm irreducible}}\operatorname{WO}(\Theta_i(\pi))
   =\downarrow\eta_i .
\]
For $i=0$ one has $\eta_0=(p,1^{m-p})$, $p=\min(m,n+1)$.
For $i>0$ put
\[
 c=\min\{d\geqslant0:B_F(d)\geqslant i\},\qquad u=2n-m-c .
\]
If $u\geqslant m-2$, then $\eta_i=(m)$. Otherwise write
$m-u=2v+\epsilon$, $\epsilon\in\{0,1\}$. Then
\[
                      \eta_i=(u+2,2^{v-1},1^\epsilon).
\]
\end{corollary}

\begin{proof}
In degree zero the rank condition bounds the sum of the first
$j$ rows by $\min(m,n+j)$, attained for all $j$ by the hook.
In positive degree $u\geqslant0$, and the second inequality
of \eqref{eq:profile} gives
\[
                 \sum_{k=1}^j\mu_k\leqslant\min(m,2j+u).
\]
The displayed $\eta_i$ attains every one of these bounds.
It satisfies the rank condition as well. Indeed, for $n<m$
one has $m-u=2(m-n)+c$ with $c\geqslant2$, so it has at least
$m-n+1$ rows. Theorem~\ref{thm:profile} gives an irreducible
witness for $\eta_i$, and downward closure gives the assertion.
\end{proof}

At the top positive degree over $\mathbb C$, all occurring
orbits are square-zero. The same holds over $\mathbb R$ if
$2n-m$ is even. For odd $2n-m$ over $\mathbb R$ the top degree
allows $\operatorname{rank}x^2=1$ as well. Thus one block of
length three can occur, and does occur for $m\geqslant3$.
For instance, at $n=m=3$ the largest orbit in degree one is
regular over both fields. Over $\mathbb C$ there is also a
second degree, whose largest orbit is $(2,1)$.

\section{Passage to the small lift and uniform transfer}\label{sec:range}

For irreducible $\pi$ with nonzero lift, Geng and Wu
\cite[Theorem~4.3]{GW} proved that the small lift occurs with
multiplicity one in the full lift. Wu \cite[Theorem~1.2]{Wu}
proved the same for type~II pairs over nonarchimedean local
fields of characteristic zero.
Which models survive passage to the small lift? For unitary
inputs the answer comes from degree one. To compare the full
lift with the source, we ask when the residual pair in
\eqref{eq:descent} recovers the source quotient for every
coefficient.

\subsection{Passage to the small lift}\label{sec:kernel}

\begin{proof}[Proof of Theorem~\ref{thm:kernel}]
Put $r=m-n$. For unitary $\pi$ the normalized induction
$\pi^\vee\times_-\mathbf1_r$ is irreducible
\cite[\S4.3, before Theorem~4.7]{CLLTZ}. Thus the nonzero map
\eqref{eq:square} identifies it with the
small lift. The Euler identity of Geng and Xue
\cite[Theorem~1.2, $t=n$, and \S4]{GX} gives
\begin{equation}\label{eq:kernel}
                [N_\pi]=\sum_{i>0}(-1)^{i-1}[\Theta_i(\pi)] .
\end{equation}
Here the class of the induction is independent of the choice
of opposite parabolics \cite[\S2.4.1]{AGS}.

The spaces of functionals may be infinite dimensional, so
we compare multiplicities of simple constituents in
\eqref{eq:kernel}. If a model occurs on $N_\pi$, it occurs
on a simple constituent by Corollary~\ref{cor:exact}.
This constituent must occur in some positive degree. By Theorem~\ref{thm:profile} we must
have $2n-m-\operatorname{rank}x^2\geqslant2$.
Consequently, if $2n-m-\operatorname{rank}x^2<2$, then
$\mathsf J_\mu(N_\pi)=0$. Strict exactness and continuous
duality show that the quotient preserves the model.

Suppose $\delta=2n-m\geqslant2$. The largest orbit allowed in
degree one is
$\eta_1=(\delta,2^r)$ by Corollary~\ref{cor:maximum}.
Its endpoint is exactly one, since the square has rank
$\delta-2$. Take $\pi^\vee$ to be normalized induction of the trivial
characters on the columns of
$\lambda=(\delta-1,1^{r+1})$. It is irreducible and unitary
by Section~\ref{sec:products}. By Lemma~\ref{lem:test},
$\mathsf J_\lambda(\pi^\vee)$ is a line on which the group
acting on rows of length one acts trivially.
In \eqref{eq:descent} the remaining pair for $\eta_1$ is
$(1,0)$. The first homology of $G_1$ with trivial coefficient
is a line over either field, since $G_1/K_1$ is one-dimensional
and the relative differential is zero. Thus $\eta_1$ occurs
in $\Theta_1(\pi)$.

No constituent of $\Theta_1(\pi)$ carrying this model can
occur in degree two or higher. Hence it occurs in $N_\pi$ by
\eqref{eq:kernel}. Downward closure now gives every orbit
dominated by $\eta_1$. These are exactly the excluded orbits,
since $\operatorname{rank}x^2\leqslant\delta-2$ implies
$2\operatorname{rank}x\leqslant m+\delta-2=2n-2$.
At each of these orbits the strict exact sequence of quotients
has nonzero first term $\mathsf J_\mu(N_\pi)$. A nonzero
continuous functional on this term extends by Hahn--Banach,
so the inclusion in the theorem is proper.
\end{proof}
\subsection{The residual pair of rank one}

When $s=0$, \eqref{eq:descent} already recovers the entire
source quotient. The other case of Theorem~\ref{thm:pair}
depends on the oscillator of $G_1\times G_1$ with the actions
of both factors.

\begin{lemma}\label{lem:mellin}
There is a topological $G_1\times G_1$-isomorphism from
$\omega_{1,1}$ to $\mathcal S(F^\times)$ with action
$f(x)\mapsto f(g^{-1}xh)$. Fixing one such isomorphism gives,
for every smooth nuclear Fr\'echet representation $Y$ of moderate
growth of $G_1$, natural topological isomorphisms
\begin{equation}\label{eq:rank-one}
 H_i^{\mathcal S}(G_1,Y\widehat\otimes\omega_{1,1})
 \cong
 \begin{cases}
 Y & i=0,\\
 0 & i>0.
 \end{cases}
\end{equation}
The second $G_1$ acts on $Y$ by its given action. Any commuting
actions on the coefficient are preserved.
\end{lemma}

\begin{proof}
First omit the density factors in \eqref{eq:matrix-action}.
In polar coordinates $x=ru$, take $r$ to be the Euclidean radius
and $du$ to be probability Haar measure on the signs or the unit
circle. For $k\in\{0,1\}$ over $\mathbb R$ and $k\in\mathbb Z$
over $\mathbb C$, consider
\[
 M_k f(z)=\int_0^\infty\int f(ru)u^{-k}\,du\,r^z\frac{dr}{r}.
\]
Dilations and rotations act by scalar multipliers on these
transforms. Only the behavior at $r=0$ distinguishes the Mellin transforms
of the two spaces. We describe the resulting poles and
construct a multiplier that cancels them.

For $\mathcal S(F^\times)$ the image consists of the entire
families that decrease rapidly in
$\lvert\operatorname{Im}z\rvert+\lvert k\rvert$, uniformly in
every bounded strip of real parts. Here the Schwartz functions
on the punctured space extend by zero to functions flat at zero.
The description follows by Fourier inversion in $\log r$ and $u$.
One can move the line of inversion arbitrarily far in either
direction, also after any number of angular and radial
differentiations.

For $\mathcal S(F)$ the same description holds with possible
simple poles at
\[
 z=-\lvert k\rvert-2j,\qquad j=0,1,2,\ldots,
\]
and with the estimates imposed outside disks of radius $1/4$
about these points. Indeed, subtract a Taylor polynomial at zero
times a smooth radial cutoff. As the homogeneous polynomial of degree $d$ varies,
the angular modes are precisely those with
$\lvert k\rvert\leqslant d$ and $d-\lvert k\rvert$ even.
Their coefficients are independent,
as one sees over $\mathbb C$ from the monomials $x^p\bar x^q$.
Integration by parts in $r$ transfers the derivative to the cutoff,
giving the stated poles. Further integrations by parts give rapid
decay. For any fixed strip the remainder satisfies the same
estimates once the Taylor polynomial has sufficiently high degree.

Conversely, invert on a positive line and move it to
$\operatorname{Re} z=-D-1/2$ for any integer $D\geqslant0$.
The finitely many residues give a polynomial of degree at most
$D$. Rapid decay bounds the remainder after $l$ Cartesian
derivatives by $O(r^{D+1/2-l})$ near zero, since each derivative
costs at most one power of $r^{-1}$ and a polynomial in $z,k$.
This proves smooth extension. Moving the line to the right gives
rapid decay at infinity. All these estimates use finitely many
strip seminorms for each Schwartz seminorm, with residues controlled
on the surrounding circles.

It remains to cancel the poles without changing the vertical
decay. For $\operatorname{Re}w>0$ set
\[
 p(w)=\exp\left(-\int_1^\infty e^{-tw}\,\frac{dt}{t}\right).
\]
Since $p'(w)/p(w)=e^{-w}/w$, the function extends to
\[
 p(w)=p(1)w\exp\left(\int_1^w\frac{e^{-v}-1}{v}\,dv\right).
\]
In particular it is entire with a single simple zero at zero.
For $\operatorname{Re} w\geqslant 1$ the first formula gives
$p(w)=1+O(e^{-\operatorname{Re}w})$. On every bounded strip of
real parts both $p$ and $1/p$ are bounded outside any fixed
disk about zero. For large imaginary parts this follows by integrating
$p'/p$ horizontally from the line $\operatorname{Re}w=1$.
It follows that
\[
 P(w)=\prod_{j=0}^{\infty}p(w+2j)
\]
converges locally uniformly and has simple zeros precisely at
$0,-2,-4,\ldots$. On each fixed strip, outside the disks
about the possible poles, $P(z+\lvert k\rvert)$ and its reciprocal are bounded
uniformly in $k$. Indeed only a bounded number of factors can
have real part of the argument less than one, and the estimates
for the remaining factors are summable.

Multiplication by $P(z+\lvert k\rvert)$ on the $k$-th mode
identifies the meromorphic families with the entire ones. The
maximum principle on the disks supplies the estimates after
cancellation. Division gives the continuous inverse. Since this
is a simultaneous multiplier for both actions, we have the
untwisted isomorphism. Multiplication on the punctured space by
$\lvert x\rvert_F^{1/2}$ now absorbs the density factors.

Finally, write the tensor with $Y$ as a space of $Y$-valued
Schwartz functions. The change $f(x)\mapsto Y(x^{-1})f(x)$
reduces the diagonal action to left translation. Moderate growth
applied also to the differentiated action makes this change
and its inverse continuous in the Schwartz topology. Shapiro's
lemma for the trivial subgroup \cite[Theorem~7.5]{CS} gives \eqref{eq:rank-one}.
In degree zero the integral
$\int_{F^\times}Y(x^{-1})f(x)\,d^\times x$
intertwines right translation by $h$ with $Y(h)$.
\end{proof}
\subsection{Classification of the orbit pairs}\label{sec:pairs}

\begin{proof}[Proof of Theorem~\ref{thm:pair}]
Suppose \textup{(\ref{item:dimensions})} holds. Choose
$E=\pi^\vee=E_\lambda$ as in Lemma~\ref{lem:test},
so that the source model is a line. The target model is
nonzero, so \eqref{eq:descent} gives $a\leqslant n$ and
$\alpha=d_n(\mu)\preceq\lambda$.
If the inequality is strict, use $E_\alpha$ instead, with
character $\nu_s^{b/2}$ on $G_s$ when $s>0$. Evaluation at the
zero residual matrix then gives a nonzero target functional,
whereas the source model at $\lambda$ is zero. This proves
$\alpha=\lambda$.

If $s>0$, Lemma~\ref{lem:test} lets us vary the residual
character while keeping the source dimension equal to one.
We exclude all pairs except $(s,b)=(1,1)$.

If $b=0$, a nontrivial character has zero coinvariants. If
$b\geqslant2$, choose $\nu_s^{b/2-1}$. The total scalar on
$f(g^{-1}x)$ is $\nu_s(g)^{-1}$. Integration on the matrices
with rows in a fixed line of $(F^b)^*$ is invariant. Distinct
lines yield independent functionals, since a matrix of rank one
on any chosen line avoids the other supporting subspaces in
a finite list.

Finally let $b=1$ and $s\geqslant2$. For the character
$\nu_s^{-3/2}$ a nonzero target model would give a nonzero
distribution on $F^s$ with
\begin{equation}\label{eq:wrong-density}
 T(f(g^{-1}\,\cdot))=\nu_s(g)^2T(f).
\end{equation}
On $F^s\setminus\{0\}$ the special linear group acts transitively.
Its invariant distributions are multiples of Lebesgue measure,
as follows by lifting to the group and using uniqueness of Haar
measure. That measure transforms by $\nu_s$, so $T$ is supported
at zero. Such a distribution depends on a finite jet at zero.
On Taylor coefficients, $g=zI_s$ with $z>0$ acts by
nonpositive powers of $z$, whereas the right side of
\eqref{eq:wrong-density} has exponent $2s[F:\mathbb R]>0$.

The only possibilities are therefore
\begin{equation}\label{eq:pair-ranks}
 a\leqslant n,\qquad d_n(\mu)=\lambda,\qquad
 s=0\ \text{or}\ (s,b)=(1,1).
\end{equation}
There are $\ell(\lambda)-s$ target rows of length at least two, and
$r=\ell(\lambda)+b-2s$. When $s=0$, every source row acquires a
box and $b$ rows of length one are added. When $s=b=1$, the last
source row has length one and all other rows acquire a box.
Reading the construction backwards gives the converse. Thus
\eqref{eq:pair-ranks} is equivalent to
\textup{(\ref{item:diagrams})}.

In the first case \eqref{eq:descent} gives the source quotient,
with the extra $G_b$ acting trivially. In the second case
\eqref{eq:rank-one} gives the source quotient restricted to
$C\times G_1$, where $G_1$ acts on the last row. Both are
natural topological isomorphisms on the quotients, and in both
cases $\mathsf J_\mu(\Theta_i(\pi))=0$ for $i>0$. Dualizing
proves \textup{(\ref{item:transfer})}, which immediately implies
\textup{(\ref{item:dimensions})}.
\end{proof}

The first case of \eqref{eq:pair-ranks} has a geometric
interpretation. Suppose $X:F^n\to F^m$ is injective,
$Y:F^m\to F^n$ is surjective and $YX$ is nilpotent of type
$\lambda$. Then $\operatorname{im}(XY)=X(F^n)$ and the
restriction of $XY$ to its image is conjugate to $YX$. Passing
to the image deletes the first column. Conversely, if
$\ell(\lambda)\leqslant r$, take a nilpotent $A$ of type
$\lambda+(1^r)$. Identify $F^n$ with $\operatorname{im}A$,
let $X$ be inclusion and let $Y$ be $A$ with codomain its
image. Both maps have full rank. The case $s=b=1$ falls outside
this construction.
\subsection{Counterexamples below the threshold}

Write $m=2u+\epsilon$ with $\epsilon\in\{0,1\}$. Suppose
$1\leqslant n\leqslant m$ and $2n-m\geqslant2$. Put
\[
 l:=u+\epsilon<n,\qquad p:=n-u,\qquad
 \mu_a:=(2^a,1^{m-2a})\quad (0\leqslant a\leqslant u).
\]
To rule out even a choice of target depending on the input,
we compute every target dimension for a family of irreducible
inputs. Let $W$ be the Schur functor of a nonempty partition $\beta$
of length at most $l$. We apply $W$ to complex vector spaces,
complexifying real matrices and using complex matrices as they
stand. In particular $W(\mathbb C^n)$ is irreducible for $G_n$
by Zariski density.

\begin{proposition}\label{prop:family}
For $\pi=\nu_n^{\epsilon/2}W(\mathbb C^n)$ one has
\[
 \dim\operatorname{Wh}_{\mu}(\Theta_{n,m}(\pi))=
 \begin{cases}
 0 & \mu_1\geqslant3,\\
 \infty & \mu=\mu_a,\quad a<u,\\
 \dim W(\mathbb C^l) & \mu=\mu_u .
 \end{cases}
\]
The last space is $W(\mathbb C^l)$ with $G_u\times G_\epsilon$
acting by
\begin{equation}\label{eq:family-action}
 (c,d)\longmapsto
 \nu_u(c)^{\epsilon/2}\nu_\epsilon(d)^{p/2}\,W(c\oplus d).
\end{equation}
Thus $\operatorname{WS}(\Theta_{n,m}(\pi))=\{\mu_u\}$, and
no target dimension equals the dimension of the source model
at $(1^n)$.
\end{proposition}

\begin{proof}
A nonzero functional on a finite-dimensional representation
of $G_n$ cannot transform by a nontrivial column character.
On some elementary unipotent subgroup the character would
be nontrivial. Conjugating it by diagonal matrices would give
infinitely many distinct characters of that subgroup, hence
infinitely many linearly independent functionals.
If $\mu_1\geqslant3$, then either $a>n$ in
Theorem~\ref{thm:descent} or $d_n(\mu)$ has a row of length at
least two. This proves the vanishing.

For $\mu_a$ we have $d_n(\mu_a)=(1^n)$, $s=n-a$ and $b=m-2a$.
Set $j=u-a+\epsilon$, so $s\geqslant j$ and $a+j=l$.
Fix a $j$-plane $S\subset(F^b)^*$. A matrix in $F^s\otimes S$
can be viewed as a map $X:S^*\to F^s$. Let
$\iota_X=1_{F^a}\oplus X$ and, using any basis of $S^*$,
take $v\in W(\mathbb C^l)$. For $e\in\pi^\vee$ define
\begin{equation}\label{eq:moments}
 \mathcal L_{S,v}(f\otimes e)
   =\int_{F^s\otimes S} f(X)\,
                \langle e,W(\iota_X)v\rangle\,dX .
\end{equation}
The weight is polynomial, so the integral is continuous.
In the diagonal action of $g\in G_s$ the two scalar twists
multiply to $\nu_s(g)^{-(b+\epsilon)/2}=\nu_s(g)^{-j}$.
The substitution $X=gY$ cancels this factor and
$W(\iota_{gY})=W(1\oplus g)W(\iota_Y)$ cancels the remaining
action on $e$. Thus \eqref{eq:moments} gives functionals on
the quotient in \eqref{eq:descent}. Their dependence on $v$ is
injective, since injective $X$ exist and $W$ preserves split
injections.

For $a<u$ one has $0<j<b$. The spaces in \eqref{eq:moments}
for distinct $S$ form a direct sum. In any finite list, a matrix
of rank $j$ with row space $S$ avoids every other supporting
subspace. Testing near such matrices gives independence.

It remains to show that the integral exhausts the functionals
for $a=u$. For even $m$ we have $b=0$, so $G_p$ acts trivially
on $\omega_{p,0}$. The functional space is $W(\mathbb C^n)^{G_p}=W(\mathbb C^u)$.
Indeed dilation of the complementary block forces tensor degree
zero there.

For odd $m$ we have $b=1$, so the matrix variable is a
vector in $F^p$, with $p\geqslant2$.
The total scalar twist is $\nu_p^{-1}$. An invariant distribution
is determined by its restriction to the nonzero orbit. In fact
a distribution supported at zero has finite order, and on a
Taylor term of degree $k$ the action of $zI_p$, $z>0$, has
exponents
\[
 -[F:\mathbb R]p-k-h,\qquad h\geqslant0,
\]
where $h$ is the tensor degree in the last block. None is zero.
On the nonzero orbit Lebesgue measure $dx$ absorbs the scalar
twist. Relative to this measure an equivariant distribution
is smooth.
Indeed, pulling it back to $G_p$ and multiplying by the inverse
representation gives a left invariant distribution, hence a
constant relative to Haar measure. The possible values at $e_1$
are the vectors in $W(\mathbb C^n)$ fixed by its stabilizer. These are exactly
$W(\mathbb C^u\oplus\mathbb C e_1)$, by scaling the complement.
All of them extend by \eqref{eq:moments} with the whole row space.

The contragredient action on the integral replaces $e$ by the
action of $c^{-1}$ and $f(X)$ by
$\nu_\epsilon(d)^{-p/2}f(Xd^{-1})$. Substituting $X=Yd$ gives
\eqref{eq:family-action}. Finally the inclusion
$W(\mathbb C^l)\subset W(\mathbb C^n)$ is proper. The first
space is nonzero and fixed by dilations of the complementary
coordinates. These dilations cannot fix the entire second
space, since a permutation of a highest weight vector puts a
positive weight on a complementary coordinate. Thus
$\dim W(\mathbb C^l)$ is strictly less than the dimension of
the source model at zero.
\end{proof}

\begin{corollary}\label{thm:range}
For $1\leqslant n\leqslant m$ every source partition admits
a target satisfying \eqref{eq:transfer} for all irreducible
inputs if and only if $m\geqslant2n-1$. In this range the rule
is uniquely $\lambda\mapsto\lambda+(1^{m-n})$. Below it,
\eqref{eq:transfer} can fail at the maximal source orbit for
every target of a single irreducible input.
\end{corollary}

\begin{proof}
Apply Theorem~\ref{thm:pair} to all partitions, including
$(1^n)$. For the last assertion take $W(V)=V$ in
Proposition~\ref{prop:family}. The only finite
positive dimension on the target is $\lceil m/2\rceil<n$.
\end{proof}

Even for fixed ranks below the threshold, taking symmetric
powers makes the gap between the two finite positive dimensions
arbitrarily large.

\subsection{Transfer of maximal orbits}

We turn from the dimension of a model to the set of orbits
on which it is nonzero.

\begin{corollary}\label{cor:WS}
Let $\pi$ be any Casselman--Wallach representation and put
$r=m-n\geqslant0$. Suppose each
$\kappa\in\operatorname{WS}(\pi^\vee)$ has at most $r$ rows
or has $r+1$ rows with last row of length one. Then
\[
 \operatorname{WS}(\Theta(\pi))
       =\{\kappa+(1^r):\kappa\in\operatorname{WS}(\pi^\vee)\}.
\]
The occurrence set is the downward closure of this set.
In particular the formula holds for every $\pi$ if
$m\geqslant2n-1$.
If $m<2n-1$, there exist two irreducible inputs with identical
source occurrence sets and different Whittaker supports on
their full lifts.
\end{corollary}

\begin{proof}
Each proposed maximum occurs by Theorem~\ref{thm:pair}, and
adding the same column preserves and reflects dominance. The
proposed maxima are therefore pairwise incomparable. For any
occurring $\mu$, \eqref{eq:descent} gives a
$\kappa\in\operatorname{WS}(\pi^\vee)$ with
$d_n(\mu)\preceq\kappa$. Deleting the first column and adding
rows of length one gives
\[
 \sum_{i=1}^j\mu_i
 \leqslant j+\sum_{i=1}^j d_n(\mu)_i
 \leqslant j+\sum_{i=1}^j\kappa_i .
\]
For $j\leqslant r$ this is the required bound. For $j>r$
the first $j$ rows of $\kappa+(1^r)$ already contain $m$ boxes.
Downward closure gives the result.

For the second assertion use the notation of
Proposition~\ref{prop:family} and take
$\pi_0=\nu_n^{\epsilon/2}$ and $\pi_1=\nu_n^{1+\epsilon/2}$.
Both source occurrence sets consist of $(1^n)$ alone. Both
lifts are nonzero. Indeed, integrating on matrices with rows
in a fixed $(u+\epsilon+i)$-plane gives a functional for $\pi_i$,
since the measure contributes $\nu_n^{u+\epsilon+i}$ and
$u+\epsilon+i\leqslant m$. Only the diagrams $\mu_a$ can occur.

The top diagram $\mu_u$ occurs for $\pi_0$, by
\eqref{eq:moments} with the constant functor. For $\pi_1$,
if $m$ is even, the remaining $G_p$-action is by a nontrivial
character, so its coinvariants vanish. When $m$ is odd the
required distribution on $F^p$ would satisfy
\eqref{eq:wrong-density}, which is impossible since $p\geqslant2$.
Thus the two supports differ.
\end{proof}

\section{Sharp bounds for the support of the full lift}\label{sec:envelope}

For a fixed largest source partition $\kappa$, how much can the
full lift vary? Two operations on diagrams give the exact
intersection and union of the occurrence sets. We first describe
the operations and then prove that both bounds are attained.

Assume $1\leqslant n\leqslant m$, put $r=m-n$ and
$l=\ell(\kappa)$, and write $\downarrow\eta$ for the set of
partitions dominated by $\eta$. Let
$\bar\kappa_i:=\max(\kappa_i-1,0)$, and set
\begin{equation}\label{eq:bounds}
 \kappa^+:=\kappa+(1^r),\qquad
 \kappa^\#:=\bar\kappa+
 \begin{cases}
 (2^l,1^{r-l}) & r\geqslant l,\\
 (2^u,1^\epsilon) & r<l,\quad l+r=2u+\epsilon,\quad
                            \epsilon\in\{0,1\}.
 \end{cases}
\end{equation}

\begin{theorem}\label{thm:interval}
Let $E=\pi^\vee$ be irreducible with largest partition $\kappa$.
Then
\begin{equation}\label{eq:envelope}
 \downarrow\kappa^+
 \ \subseteq\ \operatorname{WO}(T_0^{n,m}(E))
 \ \subseteq\ \downarrow\kappa^\# .
\end{equation}
Every $\mu\in\operatorname{WS}(T_0^{n,m}(E))$ satisfies
$\lvert\mu_i-\kappa_i\rvert\leqslant1$ for all $i$. This last
assertion holds also for $n>m$ if the lift is nonzero.

For every $\kappa$ each inclusion in \eqref{eq:envelope} can be
an equality, possibly for different irreducible inputs.
Consequently $\kappa$ determines the support of the full lift for all
such inputs if and only if $r\geqslant\ell(\kappa)-1$.
\end{theorem}

For instance, at $n=m=6$ and $\kappa=(2,2,2)$ the two bounds are
$(2,2,2)$ and $(3,2,1)$. The target $(3,3)$ descends to
$(2,2,1,1)\preceq\kappa$, yet it lies outside the upper bound.
Thus descent alone, followed by a test of source occurrence,
would give too large a set.

\subsection{Orbit matching and the moment maps}\label{sec:matching}

Say that $\kappa$ and $\mu$ \emph{match} if they are the Jordan
types of $YX$ and $XY$ for some pair of maps
$X:F^n\to F^m$, $Y:F^m\to F^n$. Karshon's criterion
\cite[Proposition~9.7, Remark~9.8 and Appendix~A]{GSay} is
\begin{equation}\label{eq:matching}
       \lvert\mu_i-\kappa_i\rvert\leqslant1
       \quad\text{for all }i
\end{equation}
after padding both diagrams by zeros. To recall the reason,
let $D$ act by $X$ and $Y$ on the two summands of
$F^n\oplus F^m$. Its square is nilpotent and preserves the
summands. One can take homogeneous Jordan chains for $D$ by
choosing graded representatives in
$\ker D^j/(\ker D^{j-1}+D\ker D^{j+1})$. Each alternating
chain contributes two row lengths differing by at most one.
Sorting preserves this property, since the number of rows of
length at least $k$ on either side is at most the number of
length at least $k-1$ on the other for $k\geqslant2$.
Conversely \eqref{eq:matching} gives a chain for each pair of
rows. The lengths and starting summands of the chains determine
the pair up to change of bases. In particular there are only
finitely many orbits of such pairs.

If $X$ is injective, every chain ends on the target side.
Each source row keeps its length or gains one box, counting
a new row as a row of length zero before the addition. Every
such diagram is realized by chains ending on the target side.
The maximum is therefore $\kappa^+$. In the unrestricted case start with $\bar\kappa$
and add $l+r$ boxes from the top, filling each row up to
$\kappa_i+1$ before proceeding to the next. This gives
$\kappa^\#$, with partial sums
\[
 \sum_{i\leqslant j}\kappa^\#_i=
 \min\left\{\sum_{i\leqslant j}\kappa_i+j,\,
                   m-\sum_{i>j}\bar\kappa_i\right\}.
\]
Indeed, the first $j$ rows can gain at most $j$ boxes, and
each later row must keep at least $\bar\kappa_i$ boxes. Filling
from the top attains the smaller of the two bounds for every
$j$. Thus every matching diagram is dominated by $\kappa^\#$.

Gourevitch and Sayag \cite[formula~(30)]{GSay} give
$\kappa^+$ as the maximum for unrestricted matching.
For injective $X$ the formula holds as above. To see the
obstruction for arbitrary $X$, take $n=m=2$ and
$X=\operatorname{diag}(1,0)$ and $Y=E_{12}$. Then $YX=0$
and $XY=E_{12}$, so $(1,1)$ matches $(2)$ although
$(1,1)^+=(1,1)$. The row criterion \eqref{eq:matching}
holds for both diagrams.

\subsection{The lower bound from the highest derivative}\label{sec:lower-support}

For $1\leqslant p\leqslant d$ the normalized \emph{pre-derivative}
$\partial_p$ on $G_d$ is the quotient
$\mathsf J_{(p,1^{d-p})}$ restricted to the group $G_{d-p}$
acting on the last $d-p$ rows of the diagram.
For $p=1$ this means restriction to the first $d-1$ coordinates.
For $p>1$ the column group has blocks $(d-p+1,1,\ldots,1)$
with consecutive last-coordinate characters. Its determinant
$D$ on $G_{d-p}$ is $\nu_{d-p}^{p-1}$. This agrees with the
normalization of $E^p$ in Aizenbud, Gourevitch and Sahi
\cite[Definition~3.0.2]{AGS}, including the twist
$\nu_{d-p}^{-(p-1)/2}$. For Casselman--Wallach coefficients
their Lie algebra quotient is Hausdorff
\cite[Theorem~3.0.8]{AGS}. Hence it agrees with the character
quotient, since the unipotent group is connected. A diagonal
element centralizing $G_{d-p}$ conjugates their additive
character to ours.

\subsubsection*{Removing the first row}
Gomez, Gourevitch and Sahi \cite[Theorem~F, (5)]{GGS}
express the functionals as the continuous dual of an
iteration of unnormalized pre-derivatives. For a partition
$(p,\tau)$ with first row $p$, the corresponding identity
of underlying quotient spaces is
\[
           \mathsf J_{(p,\tau)}(X)
                     \cong\mathsf J_\tau(\partial_p X).
\]
Here is a direct way to see the rule with our normalizations.
Let $L_j$ be the line in position $j$ of the first row and
$W_i$ the $i$-th column space of $\tau$, taken to be zero for
an empty column. Start with the column grading and subtract
$t$ from the weights of the first row, for $0\leqslant t\leqslant2p$.
Work in the Lie algebra preserving $L_1$, so no map from $L_1$
to another box is allowed.

At $t=2k+1$ for $0\leqslant k<p$ integral, the weight-one space
is the sum of
\[
  \bigoplus_{2\leqslant j\leqslant p-k}
                  \operatorname{Hom}(L_j,W_{j+k})
  \quad\text{and}\quad
  \bigoplus_{2\leqslant j\leqslant p-k}
                  \operatorname{Hom}(W_{j+k},L_{j-1}).
\]
The two spaces pair perfectly by the trace of $e$ times the
bracket. Indeed the block with matching index $j$ is the
evaluation pairing, up to sign. The only other possible
pairing joins $j$ on the left to $j+1$ on the right, so the
matrix is triangular. Each space is isotropic. No other
weight passes through one, since the other rows have length
at most $p$.

As $t$ increases through $2k+1$, the first summand replaces
the second in the algebra of weights greater than one.
Fourier transformation between these complementary Lagrangians,
as in the proof of Proposition~\ref{prop:columns}, identifies
the underlying quotient spaces. At the end all maps from
$L_j$, $j>1$, to the remaining rows are present, and none
in the reverse direction. The group is the semidirect product
of $U_{(p,1^{d-p})}$ with $U_\tau$. Taking the quotient for
the first group gives the rule, since its determinant twist
is trivial on $U_\tau$.

\subsubsection*{The highest pre-derivative}
Let $X$ be irreducible on $G_d$ with largest partition
$\kappa=(p,\tau)$. We claim that $Y=\partial_p X$ is nonzero
with largest partition $\tau$, and that every irreducible
quotient of $Y$ has the same largest partition.

The \emph{depth} of $X$ is the smallest exponent killing all
matrices in its annihilator variety, hence the first row
length $p$ \cite[Definition~2.3.1]{AGS}. If $p=d$, the claim
follows from nonvanishing of the regular Whittaker quotient.
Otherwise let $\mathfrak v$ be the complexified Lie algebra of
the remaining vector group $\operatorname{Hom}(L_1,F^{d-p})$.
The \emph{generalized coinvariants} of $Y$ are
$\varprojlim_jY/\mathfrak v^jY$ \cite[\S2.1, p.~9]{AGS}.
At depth $p$, a power of $\mathfrak v$ kills $Y$. Thus this
limit is $Y$ itself, and $Y=E^p X=D^p X$ is Casselman--Wallach
\cite[Corollary~3.0.9(2) and its proof]{AGS}. The ordinary
coinvariants $B=Y/\mathfrak vY$, denoted there by $B^p X$,
are also Casselman--Wallach \cite[Definition~3.0.2 and
Corollary~3.0.11]{AGS}.

For $\beta\vdash d-p$, consider the character of the upper
unitriangular group with successive blocks
$\beta_1,\ldots,\beta_{\ell(\beta)},p$. It is $\psi$ on the
simple root groups within each block and trivial at the breaks.
A functional on $X$ for this character is exactly a functional
on $B$ for the corresponding character with blocks $\beta$.
Indeed, taking the two successive quotients kills all maps
from the last block to the others and imposes the regular
character on that block. The determinant twist is trivial
on the remaining unipotent group.

For both fields, Gourevitch and Sahi \cite[Theorem~B, (6)]{GS15}
identify the existence of such a continuous functional with
membership of the character differential in the annihilator
variety. Its Jordan blocks have the indicated sizes. Hence,
by the occurrence criterion in Section~\ref{sec:products},
\[
 \beta\in\operatorname{WO}(B)
 \quad\Longleftrightarrow\quad
 \operatorname{sort}(\beta,p)\in\operatorname{WO}(X),
\]
where we adjoin $p$ and sort in decreasing order. Taking
$\beta=\tau$ proves nonvanishing. Conversely, dominance by
$(p,\tau)$ forces $\beta_1\leqslant p$ and then
$\beta\preceq\tau$ by deleting the first row. Thus $\tau$ is
largest for $B$, and also for $Y$, since they have the same
annihilator variety \cite[Lemma~3.0.12 and the following
sentence]{AGS}.

Since $Y$ is nonzero and of finite length, it has an
irreducible quotient. Take any such quotient and let $\alpha$
be its largest partition. Write $\kappa_i^t$ and $\alpha_i^t$
for the column lengths.
The bound of Gourevitch and Sayag \cite[Proposition~7.6]{GSay}
for quotients of $E^p X$ gives
$\lvert\kappa_i^t-\alpha_i^t\rvert\leqslant1$. The
signed differences sum to $p$ and can be positive only in
the first $p$ columns. They equal one in each of these
columns and vanish elsewhere. Thus $\alpha=\tau$.

\subsubsection*{Lifting the remaining rows}
Apply Theorem~\ref{thm:descent} to the hook
$(p+1,1^{m-p-1})$. For $p\leqslant n$ and $p+1\leqslant m$ we get
\begin{equation}\label{eq:hook}
 \partial_{p+1}(T_i^{n,m}(E))\cong
 H_i^{\mathcal S}\bigl(G_{n-p},
              \partial_p(E)\widehat\otimes\omega_{n-p,m-p-1}\bigr).
\end{equation}
No admissibility of an intermediate pre-derivative is required.

Take $p=\kappa_1$. By the preceding argument $\partial_p(E)$
has an irreducible quotient $\sigma$ with largest partition
$\kappa^-=(\kappa_2,\ldots,\kappa_l)$.

We prove the lower inclusion in \eqref{eq:envelope} by induction
on $r$. At $r=0$ the full lift has quotient $E$ by the
equal-rank theorem \cite[Theorem~1.2]{FSX}. For $r>0$, taking
coinvariants preserves surjections, so \eqref{eq:hook} in degree
zero gives a surjection
\[
 \partial_{p+1}(T_0^{n,m}(E))\longrightarrow
                          T_0^{n-p,m-p-1}(\sigma).
\]
The right side has the orbit $\kappa^-+(1^{r-1})$ by induction
if $n>p$. If $n=p$, it is the trivial representation of
$G_{r-1}$, with orbit $(1^{r-1})$.
Since Whittaker quotients preserve surjections, the iteration
rule now gives occurrence of $\kappa^+$ by prepending the row
of length $p+1$.
Downward closure gives the lower bound.
\subsection{Individual components of the annihilator variety}\label{sec:components}

Gourevitch and Sayag proved the matching condition for an
irreducible quotient in the theta correspondence
\cite[Theorem~9.5]{GSay}. We need it for every maximal orbit
of a full lift, including those contributed by other composition
factors. A dimension estimate on the whole annihilator variety
could miss a maximal orbit of smaller dimension. The following
lemma allows us to apply the estimate one component at a time.

Let $A$ be a connected complex reductive algebraic group with
Lie algebra $\mathfrak a$, and write $U=U(\mathfrak a)$. For a
finitely generated $U$-module $Q$ denote its annihilator variety
by $\mathcal V(Q)$. Give $U$ its filtration $U_j$ by degree.
A compatible exhaustive filtration of $Q$, bounded below, is
\emph{good} if $\operatorname{gr}Q$ is finite over
$S(\mathfrak a)$. For instance, take $U_jP$ for a
finite-dimensional generating space $P$.
The \emph{associated variety} $\mathcal A(Q)$ is the support
of $\operatorname{gr}Q$, the zero set of its annihilator
\cite[Definitions~2.1 and 2.3]{GSay}. Thus
$\mathcal A(Q)\subseteq\mathcal V(Q)$, since symbols of
operators killing $Q$ kill $\operatorname{gr}Q$.

We use the Zariski topology on these complex varieties.
We recall why the support is independent of the good filtration.
Lifting finite homogeneous generators shows that any two such
filtrations contain one another up to a bounded shift. If a
homogeneous symbol of degree $a$ kills the first graded module,
a lift of it raises filtration degree by at most $a-1$. A
sufficiently high power of the lift therefore raises degree in
the second filtration by less than its expected degree.
Interchanging the filtrations shows that the two graded
annihilators have the same zero set.
Filtrations induced on submodules and quotients are good by noetherianity,
so their associated varieties are contained in $\mathcal A(Q)$.

\begin{lemma}\label{lem:components}
Suppose $Q$ is finitely generated and the center of $U$
has finite-dimensional image on $Q$. Let $Z\subseteq\mathfrak a^*$ be a closed cone containing
$\mathcal A(Q)$. Assume that, for each orbit $\mathcal O$
in $\mathcal V(Q)$ meeting $Z$,
\begin{equation}\label{eq:half-dimension}
        2\dim(\mathcal O\cap Z)\leqslant\dim\mathcal O .
\end{equation}
Then every orbit maximal for closure in $\mathcal V(Q)$ meets $Z$.
\end{lemma}

\begin{proof}
We first separate the components by a filtration of
$B=U/\operatorname{Ann}_U Q$ as a bimodule. This bimodule has finite length.
Indeed, let $\mathfrak a\oplus\mathfrak a$ act by left multiplication
and negative right multiplication on Lie algebra elements. The
diagonal action is locally finite and algebraic. The identity
class generates $B$, and both centers act finitely, the right
one through the antipode. Hence the finite length criterion
\cite[Theorem~2.2.2]{AGS} applies to $A$ viewed as a real group,
with complexified compact subgroup the diagonal copy of $A$.

For a simple bimodule factor $D$ of $B$, its left annihilator
variety is the closure of one orbit. To see this,
take a finite-dimensional diagonal-stable generating space $P$
in $D$. It generates both on the left and on the right, since
right multiplication by a Lie algebra element is its left
multiplication minus the diagonal action. For the same reason
$U_jP$ is a good filtration both on the left and for
$\mathfrak a\oplus\mathfrak a$. On the associated graded module
the diagonal has zero symbol. The associated variety for the pair
therefore lies in the anti-diagonal and projects in the first
factor onto the left associated variety.

Put $J=\operatorname{Ann}_{U,\mathrm{left}}D$. The map of
left modules
\[
 U/J\longrightarrow\operatorname{Hom}_{\mathbb C}(P,D),\qquad
 u\longmapsto(v\mapsto uv)
\]
is injective, since $P$ generates on the right. The left action
on the Hom space is on its values. Thus
$\mathcal V_{\mathrm{left}}(D)=\mathcal A(U/J)$ is contained in
$\mathcal A_{\mathrm{left}}(D)$. The opposite inclusion always
holds. Writing $\operatorname{pr}_1$ for the first projection,
we obtain
\[
 \mathcal A_{\mathrm{left}}(D)
 \subseteq\operatorname{pr}_1\mathcal V_{\mathrm{pair}}(D)
 \subseteq\mathcal V_{\mathrm{left}}(D)
 =\mathcal A_{\mathrm{left}}(D).
\]
The middle inclusion follows from the left annihilator relations
in the pair algebra. Any subspace stable under the pair algebra
is stable under the locally finite action of the connected
diagonal group. Hence $D$ is simple as an
$\mathfrak a\oplus\mathfrak a$-module. By the theorem of
Borho, Brylinski and Joseph \cite[Theorem~1.1]{GSay}, its
annihilator variety is the closure of a single product orbit.
Projecting onto the first factor proves the claim.

Take a composition series $B_j$ of $B$ and filter $Q$ by $B_jQ$.
Each quotient $Q_j$ is an image of
$(B_j/B_{j-1})\otimes_U Q$. Its annihilator variety is therefore
contained in a single orbit closure inside $\mathcal V(Q)$.
Moreover
\[
                 \mathcal V(Q)=\bigcup_j\mathcal V(Q_j).
\]
Indeed, each quotient is killed by the original annihilator,
and the product of the quotient annihilators in filtration order
kills $Q$. Taking leading symbols gives both inclusions.

For any maximal orbit $\mathcal O$ there is consequently a
$Q_j$ with $\mathcal V(Q_j)=\overline{\mathcal O}$. Using
induced filtrations gives $\mathcal A(Q_j)\subseteq Z$. The
Gabber--Joseph inequality \cite[Theorem~2.4]{GSay} yields
\[
 \dim\mathcal O\leqslant2\dim\mathcal A(Q_j)
                 \leqslant2\dim(\overline{\mathcal O}\cap Z).
\]
On $Q$ each central element of positive filtration degree
satisfies a monic polynomial. Thus a power of its principal
symbol vanishes on $\mathcal V(Q)$.
These symbols cut out the nilpotent cone
\cite[after Notation~2.2]{GSay}. Hence the boundary consists
of finitely many nilpotent orbits, each of smaller dimension. By \eqref{eq:half-dimension} their
intersections with $Z$ cannot account for this dimension.
Thus $\mathcal O$ meets $Z$.
\end{proof}

For a \emph{Harish--Chandra module} $Q$, the compact-finite
module of a Casselman--Wallach representation, we can now
apply Vogan's dimension argument in the form used by
Gourevitch and Sayag \cite[p.~8, proof of Theorem~A]{GSay}.
If $\mathfrak k$ is the complexified maximal compact Lie algebra,
a filtration generated by a compact-stable space gives
$\mathcal A(Q)\subseteq\mathfrak k^\perp$. On a nilpotent orbit
meeting $\mathfrak k^\perp$ the negative of the Cartan involution
reverses the orbit symplectic form, by the formula
$(X,Y)\mapsto \xi([X,Y])$ for infinitesimal directions at
$\xi$. The fixed locus is the intersection with
$\mathfrak k^\perp$. Its tangent spaces are Lagrangian, since
both eigenspaces of a linear involution reversing the form are
isotropic. Thus \eqref{eq:half-dimension} holds for
$Z=\mathcal A(Q)$. By Lemma~\ref{lem:components},
\begin{equation}\label{eq:saturation}
             \mathcal V(Q)=\overline{A\cdot\mathcal A(Q)} .
\end{equation}

\subsection{The upper bound from the graph of the dual pair}\label{sec:graph}

We prove the upper bound in Theorem~\ref{thm:interval}, as
well as the matching assertion for either order of the ranks.
If $m=0$, only the trivial input has nonzero lift and
$(1^n)$ matches the empty partition. Assume $m>0$. Write
$G=G_n$, $G'=G_m$, $K=K_n$ and $K'=K_m$ as in
Section~\ref{sec:cmp}.
Let $N=[F:\mathbb R]nm$ and $\mathfrak s=\mathfrak{sp}_{2N}(\mathbb C)$.
The action of $G\times G'$ on matrices induces a symplectic
action on their cotangent space. Let $\mathfrak r$ be the
graph of the resulting homomorphism
$\mathfrak g\oplus\mathfrak g'\to\mathfrak s$ inside
$\mathfrak a=\mathfrak s\oplus\mathfrak g\oplus\mathfrak g'$.

Use the polynomial Gaussians $\mathcal P$ of
Section~\ref{sec:cmp}. Put
$M=T_0^{n,m}(E)_{K'\text{-fin}}$, assumed nonzero. We use the
restricted contragredient $M^\vee$. Evaluation gives a functional
annihilated by $\mathfrak r$ on
\begin{equation}\label{eq:evaluation}
 V=\mathcal P^\pm\otimes E_K\otimes M^\vee,\qquad
 \xi(P\otimes e\otimes\ell)=\ell([P\otimes e]).
\end{equation}
Here $\mathcal P^\pm$ is the space of even or odd polynomial
Gaussians, with sign given by the eigenvalue of $-I_n$ on $E$.
The other parity maps to zero in the coinvariants. The map
$\mathcal P^\pm\otimes E_K\to M$ is onto by
Theorem~\ref{thm:cmp} in degree zero.

Both parity spaces are simple $\mathfrak s$-modules. Indeed,
in orthonormal real coordinates use the operators
$a_j=x_j+\tfrac12\partial_j$ and
$b_j=x_j-\tfrac12\partial_j$. The $a_j$ kill the Gaussian
and $[a_i,b_j]=\delta_{ij}$. Applying monomials in the $b_j$
to the Gaussian gives a basis by comparison of leading terms.
In this basis $b_j$ acts by multiplication and $a_j$ by
differentiation. The symmetrized quadratic operators give
$\mathfrak s$. The mixed products act by $\mathfrak{gl}_N$
up to scalars, with each homogeneous degree irreducible and
different degrees distinguished by the scalar matrices.
Quadratic multiplications and second derivatives connect all
degrees of one parity.

The two spaces have the same annihilator variety in
$\mathfrak s^*$, namely the cone
$\overline{\mathcal O_{\min}}$ of matrices of rank at most one.
Here $\mathcal O_{\min}$ is the orbit of rank-one elements.
In the Weyl algebra of polynomial differential operators, give
coordinates and derivatives degree one. The leading symbols of
the symmetrized quadratics form a symmetric matrix of products
$w_iw_j$, where $w$ lists all $2N$ linear symbols. Each $2$ by $2$ minor,
lifted to enveloping algebra degree two, therefore has Weyl
degree at most two, since the degree-four terms cancel and
only even degrees occur. Subtracting a Lie element and a scalar
gives an annihilator with that minor as symbol. This confines
the variety to the rank-one cone. It cannot be the origin, since then the graded quotient by
the annihilator would be finite dimensional and so would
each simple module. The conclusion follows since the symplectic
group is transitive on the nonzero points of the cone.

Let $Q=U(\mathfrak a)\xi$ in the algebraic dual of $V$.
We claim that the pairing $V\times Q\to\mathbb C$ is
nondegenerate. Only the kernel in $V$ is in question. It is
an $\mathfrak a$-submodule and is stable under the simultaneous
action of $K$ on $\mathcal P^\pm$ and $E_K$ by
\eqref{eq:evaluation}. It is also stable under $K$ on
$\mathcal P^\pm$ alone. Indeed, the mixed products above give
stability under the natural $\mathfrak{gl}_N$-action on the
polynomials in the $b_j$, hence under the connected group
$\operatorname{GL}_N(\mathbb C)$ by local finiteness. The
orthogonal action of $K$ on the real coordinates fixes the
Gaussian and acts on the $b_j$ by the same orthogonal change
of variables. Compose the simultaneous action of $k\in K$ with
the action of $k^{-1}$ on $\mathcal P^\pm$. Thus the kernel is
stable under $K$ on $E_K$ alone, including both components
over $\mathbb R$.

The module $\mathcal P^\pm\otimes E_K$ is simple under
$\mathfrak s$ and $(\mathfrak g,K)$ together. Indeed both
factors are simple and every equivariant endomorphism
is scalar. For the first factor this follows from the degree decomposition, and for the
second an endomorphism has an eigenvalue on a nonzero
finite-dimensional $K$-isotypic subspace. In either simple module a tuple of $k$
linearly independent vectors generates the direct sum of $k$
copies. Otherwise a nonzero map from this sum to the simple
module killing the tuple would give a scalar linear dependence.
Applying this observation successively to the two factors
shows that any nonzero kernel in $V$ contains
$\mathcal P^\pm\otimes E_K\otimes\ell$ for some $\ell\ne0$.
This contradicts surjectivity onto $M$ in \eqref{eq:evaluation}.

Nondegeneracy identifies the annihilator of $Q$ with the
image of the annihilator of $V$ under the antipode. On symbols
this replaces a covector by its negative, preserving each cone.
Since external tensor products of faithful actions over a field
are faithful on the tensor product algebra, we obtain
\begin{equation}\label{eq:graph-variety}
 \mathcal V(Q)=\overline{\mathcal O_{\min}}\times
                   \mathcal V(E_K)\times\mathcal V(M^\vee).
\end{equation}
The same nondegenerate pairing argument gives
$\mathcal V(M^\vee)=\mathcal V(M)$. The module $Q$ is cyclic and
finite under the center. Since $\mathfrak r\xi=0$, its cyclic
filtration gives $\mathcal A(Q)\subseteq\mathfrak r^\perp$.

We verify \eqref{eq:half-dimension} for both fields by the
geometric argument of Karshon
\cite[Proposition~9.6 and Appendix~A]{GSay}.
Let $W$ be the complexified symplectic space of dimension $2N$
and $H$ the complexified product of the two general linear
groups. The map
\[
 W\setminus\{0\}\longrightarrow\mathcal O_{\min},\qquad
 w\longmapsto\bigl[v\mapsto\langle v,w\rangle w\bigr]
\]
has fibres $\{w,-w\}$. Up to a nonzero scalar its composition
with restriction to $\operatorname{Lie}(H)^*$ is the quadratic
\emph{moment map}. In cotangent coordinates $(Y,X)$ its value
on $(A,B)$ is $\operatorname{tr}(X(AY-YB))$, giving
$(YX,-XY)$ under the trace pairing. The graph condition fixes
the other components as the negatives of these, up to the same
scalar. Scalar multiplication by a nonzero number preserves
nilpotent Jordan type. For $F=\mathbb C$ complexification over
$\mathbb R$ gives two independent copies, one for each embedding.
The trace pairing couples positions and momenta within each copy.

Over a prescribed nilpotent orbit $\mathcal D$ of $H$ there
are only finitely many $H$-orbits in $W$ by the alternating
chains of Section~\ref{sec:matching}. Let $c=\dim Hw$ for one
of them. By equivariance the differential of the moment map
on $T_w(Hw)$ has rank $\dim\mathcal D$. Its kernel on all of
$W$ is $T_w(Hw)^\perp$ by the symplectic moment identity. Hence
\[
 c-\dim\mathcal D\leqslant 2N-c .
\]
Taking the finite union and using the finite fibres gives
\eqref{eq:half-dimension} for $\mathcal O_{\min}\times\mathcal D$
and $Z=\mathfrak r^\perp$, since $\dim\mathcal O_{\min}=2N$.
With zero symplectic component only the zero triple can meet $Z$.

Lemma~\ref{lem:components} now applies to \eqref{eq:graph-variety}.
The source orbit has partition $\kappa$. The maximal target
orbits have precisely the partitions in
$\operatorname{WS}(T_0^{n,m}(E))$, by the occurrence criterion
in Section~\ref{sec:products}. Each such pair of partitions must
match by \eqref{eq:matching}, proving the upper bound. The graph
argument used no ordering of $n$ and $m$.
\subsection{Parabolic induction away from the exceptional parameters}\label{sec:induction}

To attain the two bounds we use the part of the matrix space
where a prescribed set of rows is independent. Write
$n=t+l$ with $1\leqslant t\leqslant n\leqslant m$.
We use the normalized lower parabolic induction $\times_-$
as in Section~\ref{sec:products}.

\begin{lemma}\label{lem:sep}
Let $\sigma$ and $\eta$ be Casselman--Wallach representations of
$G_t$ and $G_l$, and put $\sigma_z=\sigma\otimes\nu_t^z$.
Outside finitely many horizontal lines in the complex $z$-plane,
for every $i$ one has
\begin{equation}\label{eq:induction}
 T_i^{n,m}(\sigma_z\times_-\eta)
       \cong\sigma_z\times_- T_i^{l,m-t}(\eta).
\end{equation}
For $l=0$ the last factor is the trivial representation of
$G_{m-t}$ in degree zero and zero in positive degrees.
\end{lemma}

Geng and Xue \cite[Theorem~1.2]{GX} prove the Euler
characteristic identity for every $z$. Opposite parabolics give
the same class by commutativity of induction in the Grothendieck
group \cite[\S2.4.1]{AGS}. Geng and Xue use a rank filtration
after partial Fourier transformation
\cite[\S4 and proof of Theorem~8.1]{GX}. For the lower parabolic
we filter by the rank of the first $t$ rows directly. Away
from the exceptional lines every deficient rank contributes
zero in each degree. This gives an isomorphism of representations
for the specified parabolics.

\begin{proof}
Let $P$ have Levi subgroup $G_t\times G_l$ and unipotent
radical $N_P$. On a diagonal block $(A,D)$ the modulus is
$\delta_P(A,D)=\nu_t(A)^{-l}\nu_l(D)^t$.
The tensor identity and Shapiro's lemma
in Section~\ref{sec:columns} reduce the
left side of \eqref{eq:induction} to $P$-homology of the
oscillator tensored with
$\delta_P^{-1/2}(\sigma_z\boxtimes\eta)$.
Write the rows as $(X,Y)$ of sizes $t,l$.

\subsubsection*{Deficient ranks}
In the open set $\operatorname{rank}X\geqslant j$ with $j<t$,
the stratum of rank $j$ is closed and smooth. The quotient by
Schwartz functions on the next open set records the Taylor
coefficients of all orders normal to the stratum
\cite[Lemma~2.2.4]{AGKL}. In order $d$ the successive quotient
consists of Schwartz sections with values in the $d$-th
symmetric power of the complexified conormal bundle.
We first prove that each such quotient has zero homology in
every degree for the stated parameters.

Filter the relative chains by allowing at most $q$ exterior
factors from the Lie algebra of $N_P$. The terms involving
its action on the coefficient lower $q$. On the associated
graded complex the differential is therefore that of the Levi
with the $q$-th exterior power of the radical Lie algebra as
an additional coefficient. The mixed brackets give precisely
the Levi action on this exterior power. Decompose this finite-dimensional
Levi module into external tensor products, absorbing the
$G_t$-factor into $\sigma$. Among the matrix variables $G_t$
acts only on $X$.

Over a fixed row $j$-plane the matrices $X$ form a homogeneous
space of $G_t$ with stabilizer
\[
 H_j=\left\{\begin{pmatrix}I_j&U\\0&v\end{pmatrix}
                  \ \middle|\ v\in G_{t-j}\right\}.
\]
The normal space is
$\operatorname{Hom}_F(\ker X,\operatorname{coker}X)$, as can
be seen by eliminating an invertible $j$ by $j$ minor. The
radical of $H_j$ acts trivially on it, and $v=cI_{t-j}$, $c>0$,
acts on the degree-$d$ conormal tensors by $c^{-d}$.
Shapiro's lemma on the frame variable contributes
$\delta_{H_j}^{-1}=\nu_{t-j}(v)^j$.

For $j>0$ the radical of $H_j$ is the radical of the upper
parabolic of sizes $j,t-j$ in $G_t$. The coefficient obtained
from $\sigma$ by the finite-dimensional tensor product is
still Casselman--Wallach. By Wu and Yu
\cite[Conjecture~1.1 and Theorem~1.5]{WY}, its radical homology
is the Casselman--Wallach globalization of algebraic parabolic
homology for the Levi. For $j=0$ use the enlarged coefficient
itself. The generator of $v=e^uI_{t-j}$ on this homology
satisfies a polynomial, by finiteness under the Levi center.
After restoring the characters and conormal tensors its possible
eigenvalues are
\[
 \lambda+[F:\mathbb R](t-j)
                      \bigl(z+j+(l-m)/2\bigr)-d ,
\]
where $\lambda$ runs through a finite set independent of $z,d$.
The jet order $d$ changes only the real part of this expression.
We may therefore exclude the same finitely many horizontal
lines for all orders, those on which one of the displayed
numbers is real. Elsewhere the generator is invertible, with
inverse a polynomial in the generator. On the relative complex
for $G_{t-j}$, exterior multiplication by this central element
followed by that inverse contracts the complex. To pass back
to $H_j$, filter its chains by the number of Levi factors.
The first differential computes radical homology and the next
computes Levi homology with these coefficients. Since the
filtration is finite, the vanishing just proved suffices.

This calculation applies on the Grassmannian of row planes.
In each of a finite set of frame charts, $G_t$ acts trivially
on the row plane and the $Y$-variable. Nuclear tensor exactness
and a partition of unity therefore give global vanishing.
Taking the remaining $G_l$-homology and returning to the
finite filtration by $q$ prove acyclicity in each order.

For the $X$-variable alone the Schwartz quotient is the inverse
limit of its finite jets. This description passes to relative
chains. Indeed, tensoring with the remaining nuclear Fr\'echet
spaces preserves strict exact sequences and commutes with
countable products, hence with the closed kernel defining the
limit. Compact averaging preserves surjections. Thus the transition
maps on chains are surjective. Given a cycle in the limit,
choose a primitive at order zero and lift it to the next order. The difference
between the desired cycle and the differential of the lift is a
cycle in the homogeneous kernel. Correct the lift there and
continue. The compatible primitives give a primitive in the
limit. Induction on $j$ now leaves only the
open set of full rank. The homology comparison is topological.
Indeed, if $Z_i$ denotes cycles in the full complex, the map
from cycles on the open set plus all chains of degree $i+1$
to $Z_i$, given by inclusion plus differential, is a continuous
surjection of Fr\'echet spaces and hence open.

\subsubsection*{Full rank}
The radical translates $Y$ freely by $BX$. On each row chart
this is the translation action on Schwartz functions of
$B\in\operatorname{Mat}_{l,t}(F)$. By Shapiro's lemma for the
trivial subgroup, integration computes the coinvariants and all
higher homology vanishes. At the coordinate
row plane write
\[
 X=(X_0,0),\qquad Y=(BX_0,Z),\qquad X_0\in G_t.
\]
After including $\delta_P^{-1/2}$, the substitution
$B'=D^{-1}BA$ gives $dB=\nu_l(D)^t\nu_t(A)^{-l}\,dB'$.
This leaves the source scalar
\[
       \nu_t(A)^{-(m+l)/2}\nu_l(D)^{-(m-t)/2}.
\]
In the $X_0$-variable the tensor identity leaves the left
translation action of $G_t$ on $\mathcal S(G_t)$. Its
degree-zero quotient is given in the original variables by
integration against
\[
    \nu_t(X_0)^{(m+l)/2}\sigma_z(X_0^{-1})\,d^\times X_0
\]
and its higher homology again vanishes.

For a target stabilizer element
$\left(\begin{smallmatrix}a&0\\c&d\end{smallmatrix}\right)$
the shift due to $c$ disappears in the $B$-integral. Replacing
$X_0$ by $X_0a$ contributes
$\nu_t(a)^{-(m+l)/2}\sigma_z(a)$. Together with the target
factor of \eqref{eq:matrix-action}, the action is
$\sigma_z(a)$ and the residual oscillator on $Z$, multiplied
by $\nu_t(a)^{-(m-t)/2}\nu_{m-t}(d)^{t/2}$. This is exactly
the square root of the lower target modulus. The sections on
the compact Grassmannian therefore give normalized induction.
To commute this induction with the remaining Hausdorff
homology of $G_l$, apply the induction lemma of Geng and Xue
\cite[Lemma~3.11]{GX} with trivial action of $G_m$ on $G_l$
and $G_l$ itself as the inducing subgroup on that side.
The relative modulus in their formula is then one. Their
Casselman--Wallach theorem \cite[Theorem~1.1]{GX} gives the
required Hausdorff property for $(l,m-t)$. For $l=0$ this
property follows directly from the triviality of $G_l$. At the two preceding
integrations the projections onto degree zero are open on
cycles by the augmented complex argument in
Theorem~\ref{thm:descent}. This gives \eqref{eq:induction}.
\end{proof}

\subsection{Realizing both bounds for a fixed source orbit}

If two factors have largest partitions $\alpha,\beta$, the
largest partition of their normalized induction is the row
sum $\alpha+\beta$.
Indeed, by the induction formula \cite[Theorem~2.4.2]{AGS}
it suffices to consider block extensions of nilpotent operators.
The sum of the first $k$ rows is the maximum dimension generated
by $k$ vectors under the operator. A submodule generated by $k$
vectors has both image in the quotient and intersection with the
first block generated by at most $k$ vectors over the polynomial
ring in the operator, by the elementary divisor theorem. This
bounds the first $k$ rows by those of $\alpha+\beta$.
Joining corresponding chains gives equality for every $k$ at
once. For finite length, take the union over composition factors.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:interval}]
For the lower endpoint, take $E_\kappa$ from Lemma~\ref{lem:test}
and twist it by $\nu_n^z$. Lemma~\ref{lem:sep} with $t=n$ gives
the induction of this twist and $\mathbf1_r$ for the full lift,
outside the exceptional lines. The row sum rule gives largest
partition $\kappa^+$.

For the upper endpoint it remains to consider $r<l$. On $G_l$
take $\eta=\nu_l^{-\epsilon/2}$ with $l+r=2u+\epsilon$ as in
\eqref{eq:bounds}. The largest partition of $T_0^{l,l+r}(\eta)$
is $(2^u,1^\epsilon)$. Indeed, descent excludes larger parts,
and the integral \eqref{eq:moments} for the constant functor
gives the top model. This integral is still nonzero when $l-r=1$.
If $l=n$ we are done.

Otherwise put $t=n-l$. Let $\sigma$ be normalized induction on
the column sizes of $\bar\kappa$, with character
$\nu^{-\epsilon/2}$ on each block. By Section~\ref{sec:products}
the representation $E=\sigma_{iy}\times_-\eta$ is irreducible
for every real $y$, since up to a common twist we are inducing
unitary characters. Choose $y$ outside the finite exceptional
set of Lemma~\ref{lem:sep}. By row addition $E$ has partition
$\bar\kappa+(1^l)=\kappa$, and \eqref{eq:induction} gives
$\kappa^\#$ for the full lift.

The two diagrams in \eqref{eq:bounds} agree for $r\geqslant l-1$.
If $r\leqslant l-2$, their first $r$ rows agree and the next
row is longer in $\kappa^\#$. This proves all assertions.
\end{proof}

\subsection{Uniform transfer of nonvanishing}

\begin{corollary}\label{cor:occur}
Let $\lambda\vdash n$, $\mu\vdash m$ and $0\leqslant r=m-n$.
The equivalence
\[
 \mu\in\operatorname{WO}(T_0^{n,m}(E))
       \quad\Longleftrightarrow\quad\lambda\in\operatorname{WO}(E)
\]
holds for all irreducible $E$ if and only if
$a\leqslant n$, $d_n(\mu)=\lambda$ and
$s\leqslant b$. Such a target exists exactly when $r$ is at
least the length of the second column of $\lambda$.
\end{corollary}

\begin{proof}
The two tests at the start of the proof of
Theorem~\ref{thm:pair} force $a\leqslant n$ and
$d_n(\mu)=\lambda$. Assume these conditions. The diagram $\mu$
lengthens the first $k=\ell(\lambda)-s$ rows of $\lambda$ and
has only rows of length one after them. Since $r=k+b-s$,
\[
 s\leqslant b\quad\Longleftrightarrow\quad k\leqslant r
 \quad\Longleftrightarrow\quad\mu\preceq\lambda^+ .
\]
Indeed, if $k>r$, the first $k$ rows of $\mu$ already exceed
the corresponding sum for $\lambda^+$. If $k\leqslant r$,
the first $k$ rows agree and all remaining parts of $\mu$
are one. If the condition
fails, the input attaining the lower endpoint at $\lambda$
excludes $\mu$. If it holds and $\lambda\preceq\kappa$, then
$\mu\preceq\lambda^+\preceq\kappa^+$, which gives occurrence by
Theorem~\ref{thm:interval}. The converse follows from
\eqref{eq:descent}. Finally $k$ must be at least the number of
rows of $\lambda$ of length at least two. When this number
is at most $r$, we can take $\mu=\lambda^+$.
\end{proof}

For $\kappa=(2,2)$ in ranks $(4,5)$ the full lift always has
largest partition $(3,2)$, although no single target gives the
entire $(2,2)$-model uniformly. The two endpoints in
\eqref{eq:envelope} describe the intersection and union of the
occurrence sets. They leave open which intermediate sets can occur.

\section{Parameters of the small lift and finite-dimensional inputs}\label{sec:small}

For $n\leqslant m$ and irreducible $\pi$, consider the
normalized induction of $\pi^\vee\boxtimes\mathbf1_{m-n}$. Its \emph{lowest compact
type} minimizes Vogan's norm, the norm of a dominant highest
weight on the identity component shifted by twice the compact
half-sum of positive roots \cite[\S4.2]{Hum}. The small lift
is the unique constituent containing this type.

For $F=\mathbb R$ and $n<m$ this is the proposition of
M{\oe}glin \cite[\S III.9, pp.~59--60]{Moe}. Her argument
assumes that every irreducible input has nonzero lift for
$n\leqslant m$ and that the correspondence at equal rank
takes the contragredient. For $F=\mathbb C$,
Adams and Barbasch \cite[Theorem~2.6]{AB} give this
characterization and also describe the Langlands parameters
in both directions \cite[Theorem~2.9]{AB}. For $m=n+1$ see
also Chen and Cheng \cite[Theorem~3.1]{CC}.

Chen and Cheng give an integral formula in these adjacent
ranks. Write $\times$ for normalized upper parabolic induction.
Suppose $\sigma$ is irreducible and \emph{generic}, meaning
that its regular Whittaker functionals form a line. Choose a
nonzero functional $\ell$ in this line and let $v$ vary.
The functions $g\mapsto\ell(\sigma(g)v)$ are the Whittaker
functions of $\sigma$. If $\sigma\times\mathbf1_1$ is
irreducible, Chen and Cheng's integral \cite[\S2.4, (3.11) and
Theorem~3.2]{CC} gives every Whittaker function of this induction
in terms of Whittaker functions of $\sigma$ and Schwartz functions
on matrices.

We give a common proof of the parameter rule over both
fields in the normalization \eqref{eq:matrix-action}. We need
both directions even when $n\leqslant m$, since the residual
pair in \eqref{eq:descent} may have $s>b$. Deleting the
trivial parameter then tests whether the residual lift vanishes.

\subsection{The maximal orbit of the small lift}

Suppose $m=n+r$ with $r\geqslant0$ and $E=\pi^\vee$ irreducible
of largest partition $\kappa$. Write $\zeta$ for the largest
partition of $\theta_{n,m}(\pi)$. Then
\[
           \lvert\zeta_i-\kappa_i\rvert\leqslant1
           \quad\text{for all }i,\qquad
           \zeta\preceq\kappa^+ .
\]
The first bound is the matching theorem of Gourevitch and Sayag
\cite[Theorem~9.5 and Remark~9.8]{GSay}. It also follows from
Section~\ref{sec:graph}. There one may replace $M$ by the
compact-finite vectors of any nonzero quotient. The map from the first two factors in \eqref{eq:evaluation}
still surjects onto those vectors, so the same argument gives
\eqref{eq:matching} for the maximal orbits of the quotient.

For the second bound, a simple quotient of the image in
\eqref{eq:square} must be the small lift. Thus $\theta_{n,m}(\pi)$
is a constituent of the induction and $\zeta\preceq\kappa^+$
by row addition. For a unitary input the induction is irreducible,
so $\zeta=\kappa^+$ as in the proof of Theorem~\ref{thm:kernel}.
Such inputs exist at every $\kappa$.
For instance, induce trivial representations on the column
sizes of $\kappa$, using Lemma~\ref{lem:test} and
Section~\ref{sec:products}.

\begin{example}\label{ex:gap}
The two lifts can have different supports for every $m>n\geqslant1$.
Let $W$ be any Schur functor with $W(\mathbb C^n)\ne0$, including
the constant functor. For $\pi=\nu_n^{m/2}W(\mathbb C^n)$ one has
\[
 \begin{aligned}
 \theta_{n,m}(\pi)&\cong \nu_m^{-n/2}W(\mathbb C^m)^\vee,\\
 \Theta_{n,m}(\pi)&\cong \pi^\vee\times_-\mathbf1_r,\qquad
                         \Theta_i(\pi)=0\quad (i>0).
 \end{aligned}
\]
The small lift has only the zero orbit, whereas the largest
partition of the full lift is $(1^n)+(1^r)$.
\end{example}

\begin{proof}
The map
\[
 f\longmapsto \int_{\operatorname{Mat}_{n,m}(F)} f(X)W(X)\,dX
     \ \in\operatorname{Hom}_{\mathbb C}
                    (W(\mathbb C^m),W(\mathbb C^n))
\]
is nonzero since $W(X)$ is nonzero for surjective $X$.
Substitution in \eqref{eq:matrix-action} gives precisely the
two irreducible factors in the assertion about the small lift.

For the full lift use the proof of Lemma~\ref{lem:sep} with
$t=n$. The homology of each deficient rank stratum vanishes
at the given parameter itself. At rank $j<n$ the split scalar on $G_{n-j}$
acts on the stabilizer chains with exponents
\[
           [F:\mathbb R](n-j)(j-m)-d-q-h .
\]
Indeed, the oscillator and the coefficient each contribute
$\nu_{n-j}^{-m/2}$, and Shapiro's lemma contributes $\nu_{n-j}^j$.
The jet order $d$ contributes $-d$. In degree $q$ the exterior
power of the Lie algebra of the unipotent radical of $H_j$
contributes $-q$. The dual polynomial coefficient
has weights $-h\leqslant0$. Thus every exponent is negative and
the same contraction and passage to the inverse limit of jets
apply. The calculation at full rank gives the asserted
induction and vanishing.
\end{proof}
\subsection{Addition and deletion of the trivial parameter}\label{sec:params}

Write $\mathcal L(E)$ for the Langlands parameter of an
irreducible $E$. Its blocks are the inducing factors of the
standard module. Each becomes square-integrable modulo the
center upon removal of a real power of the absolute determinant.
We use normalized induction from the upper parabolic, in order
of nonincreasing real exponents \cite[\S\S2.2.2 and 2.2.4]{Hum}.
The blocks are characters over $\mathbb C$. Over $\mathbb R$
one also has twists of discrete series of $G_2$. Over $\mathbb C$
the angular exponent $a$ specifies the restriction of a
character to the circle, $u\mapsto u^a$.
For a discrete series block the lowest rotation weight is the
least positive weight on $\operatorname{SO}(2)$. Real character
blocks are even or odd according to their value at $-1$.
We write
$L(\mathcal D)$ for the quotient attached to a multiset
$\mathcal D$. In particular
\[
 R_j:=\mathcal L(\mathbf1_j)
     =\bigl\{\nu_1^{(j+1-2i)/2}:1\leqslant i\leqslant j\bigr\},
          \qquad R_0=\varnothing .
\]
All the characters in $R_j$ have trivial compact part. Over
$\mathbb C$ their exponents on positive real scalars are
$j-1,j-3,\ldots,1-j$, since
$\lvert z\rvert_{\mathbb C}=\lvert z\rvert^2$. This is the
string used by Adams and Barbasch \cite[Theorem~2.9]{AB}. Inclusion of
multisets below counts whole blocks with multiplicity.

\begin{theorem}\label{thm:smallparameter}
Let $\pi$ be irreducible. If $m\geqslant n$, the lift is nonzero and
\[
    \mathcal L(\theta_{n,m}(\pi))
               =\mathcal L(\pi^\vee)\sqcup R_{m-n}.
\]
If $n>m$, the full lift is nonzero exactly when
$R_{n-m}\subseteq\mathcal L(\pi^\vee)$. In that case
\[
    \mathcal L(\theta_{n,m}(\pi))
               =\mathcal L(\pi^\vee)\setminus R_{n-m}.
\]
\end{theorem}

We distinguish the small lift among the constituents of the
induced representation in \eqref{eq:square} by a compact type.
Two minima enter the proof. Minimal norm ensures that the type
survives in the Langlands quotient. The \emph{degree of a compact
type} is the least polynomial degree in which it occurs in the
oscillator, or infinity if it never occurs
\cite[Definitions~2.1--2.2]{GW}. A type of
least degree among those in $\pi$ determines a type in the
small lift.

Recall the description of invariant tensors in
Section~\ref{sec:cone}, with $V_d=\mathbb C^d$.
For $\operatorname O(d)$, \emph{traceless tensors} are killed
by contraction in any two positions. Inside a fixed copy of a
Schur module they form an irreducible representation if nonzero.
Indeed, extend an equivariant endomorphism of this space to the
full tensor power by orthogonal projection. An invariant pairing
contracting two input positions vanishes on traceless tensors.
The remaining pairings are permutations. By Schur--Weyl duality,
projecting a permutation back to the chosen copy acts by a scalar.

\begin{lemma}\label{lem:type}
For a standard module $I$ of $G_d$ there is a compact type $\tau_d$
of multiplicity one in $I$ and in its irreducible quotient. It
occurs in a tensor product of $V_d$ and $V_d^*$ of the smallest
length possible for any type in $I$.
\begin{enumerate}[label=(\arabic*),ref=\arabic*]
\item\label{item:unitary}
Over $\mathbb C$ its highest weight is the decreasing rearrangement
of the angular exponents $a_i$ of the blocks.
\item\label{item:orthogonal}
Over $\mathbb R$ let $k_1\geqslant\cdots\geqslant k_p\geqslant2$
be the lowest rotation weights of the discrete series blocks.
Let $s$ and $z$ count the odd and even character blocks.
Then $\tau_d$ is the space of traceless Schur tensors of shape
$\beta=(k_1,\ldots,k_p,1^s)$.
\end{enumerate}
\end{lemma}

\begin{proof}
The types listed in the lemma minimize Vogan's norm
\cite[\S4.2 and Remarks~6.8 and 6.22]{Hum}. They survive in
the Langlands quotient by Adams and Vogan
\cite[Theorem~10.11(5)]{AV}. To see why the result applies
also for a singular infinitesimal character, use their
decomposition of the standard module into a direct sum of
modules to which the theorem applies \cite[Definition~10.2 and
properties (6)--(8) on p.~1246]{AV}. Each summand has an
irreducible quotient. Here the \emph{head}, the quotient by
the intersection of all maximal submodules, is simple, so
there is only one summand.
We check tensor length and multiplicity for the full compact
groups.

In part~(\ref{item:unitary}) compact Frobenius reciprocity counts
the weight $(a_i)_i$. Each tensor factor contributes
a single $1$ or $-1$ in one coordinate, so at least
$\sum_i\lvert a_i\rvert$ factors are necessary. To attain the
bound take exterior powers with degrees the column lengths of
the positive and absolute negative parts, using the dual for
the latter. The tensor of highest weight vectors generates
the desired representation. The required weight is a permutation
of its highest weight and has multiplicity one.

For $\operatorname O(d)$, restriction to the block diagonal
compact subgroup requires positive rotation weights
$k_i+2j_i$, $j_i\geqslant0$, and the prescribed parities
on the lines \cite[Lemma~6.9]{Hum}. Reflections interchange
the two signs of a nonzero plane weight, so counting its positive
sign counts the whole $\operatorname O(2)$ type once. At least
$h=\sum_i k_i+s$ tensor factors are needed. Equality requires
$k_i$ copies of a vector of weight $+1$ in the complexification
of each plane and one vector on each odd line. Vectors from
distinct summands are orthogonal, and each repeated vector is
isotropic. Thus all contractions vanish. Extend the distinct
vectors, in this order, to a basis. The required weight is then
$\beta$ itself, of multiplicity one in the Schur module of
that shape. This proves nonvanishing and the
claimed multiplicity by compact Frobenius reciprocity.

Here the first two column lengths are $p+s$ and $p$ and sum to
at most $d=2p+s+z$. Restriction to the identity component records
only the shorter first column, of length $p+\min(s,z)$, up to
conjugate highest weights. Indeed Hodge duality replaces the first
column by its complement and twists by the determinant. The full
diagram in part~(\ref{item:orthogonal}) retains the
parities even when $s>z$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:smallparameter}]
If either rank is zero, the result follows from the trivial
action on $\mathbb C$. Suppose $m\geqslant n>0$ and let $E=\pi^\vee$. Use the types of
Lemma~\ref{lem:type} for the two standard modules with block sets
$\mathcal L(E)$ and $\mathcal L(E)\sqcup R_{m-n}$. We claim that
$\tau_n^\vee$ and $\tau_m$ occur together in the
\emph{joint harmonics}. These are the polynomials killed by all
homogeneous second-order differential operators with constant
coefficients invariant under $K_n$ or under $K_m$ \cite[Definition~2.3]{GW}.

Use the polynomial coordinates of Section~\ref{sec:graph},
with the scalar characters removed as in \eqref{eq:genuine}.
The space of linear polynomials is
$V_n^*\otimes V_m$ over $\mathbb R$. Over $\mathbb C$ there
is also the summand $V_n\otimes V_m^*$. In the real case the
diagram $\beta$ stays unchanged, since only even lines are added.
The Cauchy summand of this shape contains the two traceless
types together. In the complex case insert $m-n$ zeros and sort
the weight. Taking the Cauchy summands for its positive and
absolute negative parts in the two sets of variables gives the
desired pair by taking the tensor of highest weight vectors
on each side.

In each case the polynomial degree equals the minimum tensor
length on both sides. An invariant operator of the indicated
kind for either compact group would have to carry its type to
degree two less.
It therefore kills the copy just constructed.
Since $\tau_n$ occurs in $E$, its dual occurs in $\pi$. The same
length bound for all source types, unchanged by duality, shows
that $\tau_n^\vee$ has lowest degree in $\pi$. Howe's correspondence of these types
\cite[Lemma~2.4 and proof of Theorem~4.3]{GW} gives $\tau_m$
in $\theta_{n,m}(\pi)$. To pass between the algebraic and smooth
settings, observe that the polynomial Gaussians have dense
image in the smooth irreducible quotient. Projecting to a joint
compact type gives a dense subspace of a finite-dimensional
space, hence the entire space. The algebraic correspondent is
therefore the compact-finite module of the small lift.

By \eqref{eq:square}, exactness and transitivity of induction,
and commutativity in the Grothendieck group
\cite[\S2.4.1]{AGS}, the small lift is a constituent of the
standard module with the enlarged block set. It is the only
constituent containing $\tau_m$, hence is the Langlands quotient
by Lemma~\ref{lem:type}.

For decreasing ranks, Fourier transformation with the trace
pairing interchanges the two models. Thus a pair of irreducible
quotients occurs in either order. Apply the increasing formula
in the opposite direction and use that duality takes the dual
of each block and preserves $R_j$ as a multiset. This gives
both necessity and sufficiency, including the deletion formula.
\end{proof}

\begin{corollary}\label{cor:finitebranch}
Suppose $a\leqslant n$ and $d_n(\mu)=\kappa$ is the largest
partition of an irreducible $E$. Then $\mu$ occurs in
$T_0^{n,m}(E)$ exactly when $s\leqslant b$ or some irreducible
constituent $D$ of $\mathsf J_\kappa(E)|_{G_s}$ satisfies
$R_{s-b}\subseteq\mathcal L(D)$.
\end{corollary}

\begin{proof}
The source quotient is nonzero and finite dimensional by
Section~\ref{sec:products}. If $s\leqslant b$, any irreducible
quotient of its restriction to $G_s$ has nonzero lift in degree
zero, which suffices by right exactness. Suppose $s>b$.
Each simple constituent of the restriction occurs as a quotient. Indeed, the subgroup $\ker\nu_s$
acts semisimply. On the multiplicity space of each of its
types, every generalized eigencharacter of the commuting
positive scalars occurs on a one-dimensional quotient. A surviving
quotient therefore suffices by right exactness of coinvariants.
A composition series gives vanishing if every constituent has
zero lift. Apply \eqref{eq:descent} and
Theorem~\ref{thm:smallparameter} to the input $D^\vee$.
\end{proof}
\subsection{Full lifts of finite-dimensional representations}\label{sec:finite}

Let $E=\pi^\vee$ be irreducible and finite dimensional. We
determine which orbits occur in $\Theta(\pi)$ and compute the
entire model at the largest orbit. We allow either order of
the ranks and set $r=m-n$. Only the square-zero diagrams
\[
             \mu_a=(2^a,1^{m-2a}),\qquad
                    0\leqslant a\leqslant\lfloor m/2\rfloor ,
\]
can occur, by \eqref{eq:descent}. They form a chain indexed by
the rank $a$. It suffices to find the last rank that occurs,
or to decide that the lift vanishes.

Write $V_n=\mathbb C^n$ as before. By highest weight theory,
for a smooth character $\chi$ of $F^\times$ we can write
\[
 E=\chi(\det)\otimes
 \begin{cases}
   \mathbb S_\beta(V_n) & F=\mathbb R,\\
   \mathbb S_\beta(V_n)\otimes\overline{\mathbb S_\gamma(V_n)}
        & F=\mathbb C .
 \end{cases}
\]
We use the Schur functors of Section~\ref{sec:degrees} and
pad the diagrams to $n$ rows. Absorb powers of the determinant
in $\chi$. Over $\mathbb R$ and for $n>0$ the two extensions
from the identity component differ by the sign of the
determinant, also included in $\chi$.

\subsubsection*{The rank test}

For each integer $j$ in the range
\[
       \max(0,r+1)\leqslant j\leqslant\min(m,n-1)
\]
look for an integer $A$ with
$\beta_{j+1}\leqslant A\leqslant\beta_{j-r}$, and over
$\mathbb C$ an integer $B$ with
$\gamma_{j+1}\leqslant B\leqslant\gamma_{j-r}$. Retain $j$
if these integers can be chosen so that
\begin{equation}\label{eq:char-test}
 \nu_1(x)^{j-m/2} =
 \begin{cases}
    \chi(x)x^A & F=\mathbb R,\\
    \chi(x)x^A\bar x^{\,B} & F=\mathbb C
 \end{cases}
 \qquad (x\in F^\times).
\end{equation}
This equality tests the sign or angular weight as well as the
exponent on positive scalars. Let $\mathcal J_E$ be the set
of retained indices, and put
\[
 a_0:=
 \begin{cases}
 \min(n,r) & r\geqslant0,\\
 -1 & r<0,
 \end{cases}
 \qquad
 a_*:=\max\bigl(\{a_0\}\cup
          \{\min(j,m-j):j\in\mathcal J_E\}\bigr).
\]

\begin{theorem}\label{thm:finite}
The full lift satisfies
\[
    \operatorname{WO}(T_0^{n,m}(E))
                  =\{\mu_a:0\leqslant a\leqslant a_*\}.
\]
In particular it vanishes if $a_*=-1$. Otherwise set $a=a_*$,
$s=n-a$, $b=m-2a$, and decompose the restriction to
$G_a\times G_s$ as
\[
               E|_{G_a\times G_s}=\bigoplus_D B_D\boxtimes D
\]
with $D$ simple and $G_a$ acting on its multiplicity space $B_D$.
If $s>0$ then $s\geqslant b$ and
\begin{equation}\label{eq:top-finite}
 \mathsf J_{\mu_a}(T_0^{n,m}(E))
       \cong
       \bigoplus_{\substack{D\\R_{s-b}\subseteq\mathcal L(D)}}
          B_D\boxtimes L\bigl(\mathcal L(D)\setminus R_{s-b}\bigr)
\end{equation}
as finite-dimensional $G_a\times G_b$-modules. For $s=0$ the
answer is $E\boxtimes\mathbf1_b$.
\end{theorem}

\begin{proof}
At any rank $a\leqslant n$ with $2a\leqslant m$ the descended
partition is $(1^n)$. The restriction displayed in the theorem
is semisimple by the Schur description. Thus \eqref{eq:descent}
gives
\begin{equation}\label{eq:finite-sum}
 \mathsf J_{\mu_a}(T_0^{n,m}(E))
        \cong\bigoplus_D B_D\boxtimes T_0^{s,b}(D),
          \qquad s=n-a,\quad b=m-2a .
\end{equation}
Ranks $a>n$ cannot occur. For $a\leqslant r$ each summand
survives since $s\leqslant b$. For $a>r$ we must find
a constituent $D$ with $R_t\subseteq\mathcal L(D)$, where
$t=s-b=a-r$, by Theorem~\ref{thm:smallparameter}.

\subsubsection*{When the required characters occur}
The possible diagrams $\alpha$ of the first Schur factor on
$G_s$ are precisely those with
\[
             \beta_i\geqslant\alpha_i\geqslant\beta_{i+a}
                        \qquad(1\leqslant i\leqslant s).
\]
This follows by iterating the ordinary interlacing rule. For
sufficiency when $a>0$, take the intermediate diagram of length
at most $n-1$ with entries $\max(\beta_{i+1},\alpha_i)$,
padding $\alpha$ by zeros, and continue by induction.
Over $\mathbb C$ the second diagram $\eta$ is independently
subject to the same inequalities with $\gamma$.

The $i$-th inducing character of $D$ is
\[
       \chi(x)\nu_1(x)^{(s+1-2i)/2}
       \begin{cases}
         x^{\alpha_i} & F=\mathbb R,\\
         x^{\alpha_i}\bar x^{\,\eta_i} & F=\mathbb C .
       \end{cases}
\]
Indeed, the quotient of $D^\vee$ by the upper unipotent radical
is dual to the highest weight line of $D$. By Frobenius
reciprocity, $D^\vee$ embeds in the normalized induction of
this line's dual times the inverse square root of the upper
modulus. Dualizing gives the indicated half-modulus. The real exponents decrease by at least
one at each step, so these characters are already in Langlands
order.

Successive exponents in $R_t$ differ by exactly one. Hence
the string must occupy consecutive positions $p+1,\ldots,p+t$
with $0\leqslant p\leqslant b$. Equality in the gap bound at
each step requires $\alpha$ to be constant there, say $A$,
and over $\mathbb C$ also $\eta$ to be constant, say $B$.
The first constant segment is possible precisely when
\[
               \beta_{p+1+a}\leqslant A\leqslant\beta_{p+t}.
\]
Indeed, take each entry at its upper bound before the segment
and at its lower bound after it. The same argument applies to the
second factor. Substitution of $j=p+a$ now gives the intervals
in the test and \eqref{eq:char-test}, since
\[
           p+t=j-r,\qquad p-b/2=j-m/2 .
\]
The bounds on $p$ become $a\leqslant j\leqslant m-a$.
For $a>r$ this is equivalent to a retained index with
$a\leqslant\min(j,m-j)$. Together with the automatic ranks
$a\leqslant a_0$ this proves the occurrence formula.

\subsubsection*{The model at the largest orbit}
At $a=a_*$, the inequalities $s>0$ and $s<b$ would imply
$a<n$ and $a<r$, contrary to $a\geqslant a_0$. For $s=0$ we have
$\omega_{0,b}=\mathbf1_b$, giving $E\boxtimes\mathbf1_b$.
Otherwise each surviving
$T_0^{s,b}(D)$ in \eqref{eq:finite-sum} is finite dimensional,
since the whole left side is finite dimensional at the maximum
by Section~\ref{sec:products}.

The center acts by scalars on each of these lifts. For $b>0$
this follows from the scalar action on $D$ and
$\omega_{s,b}(xI_s,xI_b)=1$. For $b=0$ the group is trivial.
The derived Lie algebra acts semisimply in finite dimension
and the component group is finite, so these lifts are semisimple.
By Howe duality each nonzero one has simple head and is
therefore irreducible. Applying the deletion
rule to $D^\vee$ proves \eqref{eq:top-finite}.
\end{proof}

The Littlewood--Richardson rule computes the spaces $B_D$ with
their $G_a$-actions. Dualizing \eqref{eq:top-finite} then gives
the space of functionals with all multiplicities.

\begin{example}\label{ex:characters}
Let $m\geqslant n$ and $E=\nu_n^w$. The maximum can exceed
$\min(n,r)$ only if $j=w+m/2$ is an integer between $r+1$
and $n-1$. In that case it is $\min(j,m-j)$. For $E=\mathbf1_n$
and $m<2n$, it is therefore $m/2$ for even $m$ and $m-n$ for
odd $m$. A nontrivial angular or sign character precludes any
increase. In fact characters attain every maximum from
$\min(n,r)$ through $\min(n,\lfloor m/2\rfloor)$. For the
first endpoint take $w$ purely imaginary and nonzero. For
any higher rank $a$ take $w=a-m/2$.
\end{example}

\subsection{Intermediate maxima for a general source partition}

Suppose $r\geqslant0$, choose $h$ with
$\kappa_h>\kappa_{h+1}$, and put $\alpha=\kappa-(1^h)$.
For each integer
\[
      \min(h,r)\leqslant a\leqslant
                        \min(h,\lfloor(h+r)/2\rfloor)
\]
some irreducible coefficient of largest partition $\kappa$ has
a full lift with unique largest partition
\[
                  \alpha+(2^a,1^{h+r-2a}).
\]
Indeed take a character on $G_h$ realizing $a$ in
Example~\ref{ex:characters}. Induce it with determinant characters
on the column sizes of $\alpha$, all with the same real exponent
as the character on $G_h$. A common imaginary shift on the
columns of $\alpha$ preserves irreducibility by
Section~\ref{sec:products} and can be chosen to avoid the
exceptions in Lemma~\ref{lem:sep}. Row addition before
and after \eqref{eq:induction} gives the assertion. When $\alpha$
is empty the character alone suffices. For instance, in equal
ranks with $\kappa=(5,3,1)$, taking $h=2$ and $a=1$ gives
$(6,2,1)$ between the endpoints $(5,3,1)$ and $(6,3)$.

\section{Irreducible inputs attaining the highest degree}\label{sec:last}

Theorem~\ref{thm:profile} gives the highest possible degree
as the input varies. Which irreducible representations attain
this degree at the zero orbit? Write
$m=2u+\epsilon$ with
$\epsilon\in\{0,1\}$, and suppose
\[
       n,m\geqslant1,\qquad \delta=2n-m\geqslant2,\qquad
       l=B_F(\delta).
\]
We first determine the support of $T_l(E)$ when $E$ is
irreducible and $T_l(E)\ne0$. The largest orbit will then
give a test for nonvanishing.

\begin{theorem}\label{thm:last}
Suppose $E$ is irreducible and $T_l(E)\ne0$.
If $E$ is finite dimensional, the largest partition of
$T_l(E)$ is $(2^u,1^\epsilon)$. If $E$ is infinite dimensional,
then $F=\mathbb R$, $m$ is odd and the largest partition of $E$
is $(2,1^{n-2})$. In that case the largest partition of $T_l(E)$
is $(3,2^{u-1})$ for $m\geqslant3$, and $(1)$ for $m=1$.
In both cases every nonzero subrepresentation of $T_l(E)$
has the same largest partition as $T_l(E)$.
\end{theorem}

The dimensions of the fibres of the Gram map constrain the
source orbit. From a cycle representing a nonzero class in the highest
degree we obtain a component of maximal dimension in one such
fibre. Its image under the second Gram map determines the
largest target orbit.

\subsection{The symbol of a top cycle}\label{sec:fibre}

Work over the complexified matrix space, and write
$\gamma(x)=xx^*$ and $\gamma'(x):=x^*x$ for the two Gram maps.
For $F=\mathbb C$ this notation means $UV$ and $VU$ in the
independent variables $U,V$. Identify $\mathfrak p^*$ with
$\mathcal Q_n\otimes_{\mathbb R}\mathbb C$ by the trace inner
product, and similarly on the other side. We extend a functional
on the noncompact summand by zero on the compact summand.

Fix a finite-dimensional $K'$-module $D$. The resolution in
Section~\ref{sec:cmp} of $(\mathcal P\otimes D)^{K'}$ has terms
$Q(D_j)$, where for any finite-dimensional $K$-module $B$ we put
\[
         Q(B):=U(\mathfrak g)\otimes_{U(\mathfrak k)}B .
\]
The determinant twist in Section~\ref{sec:cmp} is trivial on
$K$ and hence does not change the inducing $K$-space. Give a
Lie algebra generator weight two and each generator of $D_j$
its degree in the graded resolution. This gives the polynomial
filtration on $Ae_I\otimes D_j$ with the basis degrees added.
Indeed the leading action of $X\in\mathcal Q_n$ is multiplication
by $2\langle X,q\rangle$ in the Gram variable $q$. The associated
graded resolution is therefore the free $A_n$-resolution of
$R_D$, with this identification of $S(\mathfrak p)$ and $A_n$.

We will use two elementary facts about these filtrations.
First, a filtered $(\mathfrak g,K)$-map between two such
multiplicity spaces lifts to a chain map of the same filtration
degree. The essential point is that any cycle can be lifted
without raising its filtration degree. Indeed, lift its highest
term by graded exactness, subtract, and repeat in lower degrees. The filtrations are bounded below.
Apply this procedure successively to the images of finite
generating spaces, averaging over $K$. The symbols of the lifts
give a map of free resolutions lifting the original symbol.

Second, take a good $K$-stable filtration on $E_K$, again giving
Lie algebra generators weight two. We use filtrations generated
by finitely many $K$-stable spaces in assigned integral degrees
under the enveloping algebra filtration. Write $M=\operatorname{gr} E_K$.
Its support is the usual associated variety. Indeed, if $F_j$
is this filtration, then $F_{2j}$ is a good filtration with
the usual Lie algebra degrees. In its associated graded module,
the sum of the spaces $F_{2j-1}/F_{2j-2}$ is a submodule.
The quotient is the sum of the $F_{2j}/F_{2j-1}$. The union
of the two supports is precisely the support of $M$.
For the complex \eqref{eq:finite-complex}, use the sum filtration
on $(D_j\otimes E_K)_K$. In the associated graded complex the
polynomial matrix $P(q)$ of each differential acts on
$(D_j\otimes M)_K$ by
\begin{equation}\label{eq:balance}
                         P(-z/2),\qquad z\in\mathfrak p^* ,
\end{equation}
where the coordinates of $z$ act on $M$ by the symbols of the
Lie algebra action. The same rule holds for the chain maps just
described. Indeed, transferring a generator by the antipode
contributes a minus sign, and $2\langle X,q\rangle$ is the
symbol on the free term. Actions on the finite-dimensional
factors and all commutator terms have lower degree. Compact
averaging identifies coinvariants with invariants throughout.

\begin{proof}[Proof of Theorem~\ref{thm:last}]
Let $N$ be a nonzero subrepresentation of $T_l(E)$. Choose $D$
with a nonzero vector in $(N\otimes D)^{K'}$. In
\eqref{eq:finite-complex} this vector is a cycle
\[
               \xi=\sum_b b\otimes v_b\in(D_l\otimes E_K)^K
\]
in a homogeneous basis of $D_l$. There are no incoming boundaries.

\subsubsection*{A filtration chosen by the cycle}
Give $v_b$ filtration degree $-\deg b$ and generate the filtration
of $E_K$ by these assignments. The spans for each assigned degree
are $K$-stable since $\xi$ is invariant. Together the vectors
generate $E_K$ by irreducibility. Even if individual classes
vanish, the classes in the assigned degrees generate $M$ by
construction. They are the coefficients of the degree-zero
symbol of $\xi$. At every
closed point $z$ of the support of $M$, the fibre
$M(z)=M/\mathfrak m_zM$ is nonzero by Nakayama's lemma,
where $\mathfrak m_z$ is the maximal ideal of the point. Hence the symbol has nonzero
value in $D_l\otimes M(z)$.

Since evaluation at $z$ need not commute with $K$, first
include the invariant subspaces in the full tensor products
and only then evaluate.
By \eqref{eq:balance} the resulting vector gives a nonzero class in
\[
  \operatorname{Tor}^{A_n}_l(\mathbb C_{-z/2},R_D)\otimes M(z)
\]
where $\mathbb C_{-z/2}$ is the residue field at $-z/2$.
Indeed it is a cycle and the resolution ends in degree $l$.
Compute the same Tor group by the coordinate Koszul resolution
of the residue field. Since compact averaging splits the
inclusion $R_D\hookrightarrow\mathbb C[X]\otimes D$ over
$A_n$, our class remains nonzero in
\begin{equation}\label{eq:shifted}
 H_l\bigl(\gamma+z/2\,;\mathbb C[X]\bigr)
                                 \otimes D\otimes M(z).
\end{equation}
Here $H_l$ denotes Koszul homology for the entries in any linear
coordinates of the Gram space.

\subsubsection*{The source rank}
Put $j=\operatorname{rank}z$. The fibre over $-z/2$ is empty
for $j>m$. Otherwise its codimension $c_j$ satisfies
\begin{equation}\label{eq:codim-shift}
       \dim_{\mathbb R}\mathcal Q_n-c_j=B_F((\delta-j)_+).
\end{equation}
In fact change bases to put the value of the Gram map in the form
$\operatorname{diag}(I_j,0)$. In the symmetric case the first
$j$ rows form an orthonormal frame, and the remaining rows must
lie in its orthogonal complement. In the product case the first
$j$ rows of $U$ and first $j$ columns of $V$ are dual frames.
The remaining rows and columns annihilate the opposite frame.
In either case the equations in the first $j$ rows or columns
of the Gram matrix are independent. The remaining equation is
the zero fibre for $(n-j,m-j)$. The number of remaining Gram
coordinates is $\dim_{\mathbb R}\mathcal Q_{n-j}$, and
$2(n-j)-(m-j)=\delta-j$. The computation in
Theorem~\ref{thm:bound} gives \eqref{eq:codim-shift}.

The regular sequence argument there applies to the shifted
equations as well. Thus \eqref{eq:shifted} forces
$B_F((\delta-j)_+)\geqslant B_F(\delta)$. Hence $z=0$, except
over $\mathbb R$ with $m$ odd, when $j\leqslant1$. If the
support of $M$ is the origin, $E$ is finite dimensional.
Otherwise its nonzero points are nilpotent of rank one.
Indeed the leading central symbols vanish on this support,
and include the traces of matrix powers. By the saturation formula
\eqref{eq:saturation} the largest source partition is
$(2,1^{n-2})$.

\subsubsection*{The other Gram map}
Let $a$ be an element of degree $r$ in the enveloping algebra
that annihilates $N_{K'\text{-fin}}$. We claim that its leading
symbol, evaluated at $-2\gamma'(x)$, kills the class
\eqref{eq:shifted}. Let $L$ be the finite-dimensional span
of the $K'$-translates of $a$ under the adjoint action. Use
the map of multiplicity spaces induced by
\[
          \mathcal P\longrightarrow\mathcal P\otimes L^*,
                  \qquad f\longmapsto [a'\mapsto a'f] .
\]
It changes $D$ to $D\otimes L^*$ and has filtration degree at most
$2r$. Differentiating the right action in \eqref{eq:matrix-action}
shows that its symbol evaluates degree-$r$ symbols at
$-2\gamma'(x)$. Indeed the right action differentiates the
Gaussian with the opposite sign from the left action. Since
$L$ kills $N_{K'\text{-fin}}$, the image of $\xi$ under the
lifted chain map is a boundary. The receiving complex also
ends in degree $l$, so this image is zero as a chain.

Pass to symbols by \eqref{eq:balance} and take the fibre at
$z$. Functoriality of Tor identifies the resulting map in
the Koszul description \eqref{eq:shifted} with multiplication
by these symbols. Evaluation on $a\in L$ proves the assertion.

Write $c=c_j$. The degree in \eqref{eq:shifted} is precisely
$\dim_{\mathbb R}\mathcal Q_n-c$. After taking $c$ regular linear
combinations of the equations, this top Koszul homology embeds
in the quotient ring by those combinations. Indeed, it is the
kernel of the last Koszul differential for the remaining
equations over that ring. All associated primes of the ring
have codimension $c$. With $D\otimes M(z)$ restored, our
class belongs to a finite direct sum of copies of this ring.
The cyclic submodule it generates is nonzero. Choose an
associated prime of this submodule. It is also an associated
prime of the direct sum, so it has codimension $c$. This prime contains
all the fibre equations, which kill Koszul homology. It also contains the pullbacks under
$-2\gamma'$ of all the annihilator symbols just considered,
since they kill the same class. Its zero set is therefore
a component of maximal dimension in the fibre, and
$-2\gamma'$ maps it into the annihilator variety of
$N_{K'\text{-fin}}$.

Take $z=0$ if $E$ is finite dimensional. In the symmetric case
every component of maximal dimension has general matrix $x$ of
rank $u$. Its column space is generically nondegenerate for the
standard symmetric form on $\mathbb C^n$, since left multiplication
by the connected group $\operatorname{GL}_n(\mathbb C)$ preserves
each component. Hence $x^tx$ has rank $u$ and square zero. In
the product case $\operatorname{rank}V$ is an integer nearest
$m/2$. Fix $V$ of rank $k$. Since $UV=0$, the map $U$ factors
through $\mathbb C^m/\operatorname{im}V$. All maps from this
quotient to $\mathbb C^n$ occur, so $VU$ induces a general
map from the quotient to $\operatorname{im}V$. It has rank
$\min(m-k,k)=u$ and square zero as an endomorphism of
$\mathbb C^m$. The orbit obtained in
either case is $(2^u,1^\epsilon)$. No larger orbit is possible
for $T_l(E)$, since a nonzero descent from a finite-dimensional
coefficient requires the zero source orbit.

Suppose now that $E$ is infinite dimensional. Take $z\ne0$ in
the support of $M$. Only the symmetric case with $m=2u+1$
remains, and we can write $-z/2=ww^t$ with $w^tw=0$.
For $u>0$ the general matrix $x$ on any component of maximal
dimension of this fibre has rank $u+1$, by the frame description
and the zero fibre calculation for $(n-1,2u)$. Its column
space contains $w$ and is generically nondegenerate. In fact
the connected group fixing the vector $w$ in
$\operatorname{GL}_n(\mathbb C)$ preserves each component and
acts transitively on the $(u+1)$-planes containing $w$.
To find one nondegenerate plane, take a vector $v$ with
$w^tv=1$. The form on the span of $w,v$ has determinant $-1$
since $w^tw=0$. Extend it by a nondegenerate $(u-1)$-plane
in its orthogonal complement. Thus $x^tx$ has rank $u+1$, its square
$(x^tw)(x^tw)^t$ has rank one, and its cube is zero. This gives
$(3,2^{u-1})$, the largest possible orbit by
Corollary~\ref{cor:maximum}. For $u=0$ there is just one orbit.

It remains to pass to the real locus in
Section~\ref{sec:products}. Over $\mathbb R$ every complex
nilpotent orbit contains a real Jordan matrix. Over $\mathbb C$
the two components of a covector vanishing on the compact
summand are transposes of one another in the two conjugate
coordinates. They have the same Jordan type, so the product
orbit contains a pair of identical real Jordan matrices.
Thus in both cases the calculated orbit occurs in $N$.
Taking $N=T_l(E)$ proves the assertion for the entire lift.
\end{proof}
\subsection{Duality for a single real column}\label{sec:column}

For odd target rank the relevant descent can leave a single
column. Over $\mathbb R$ the homology of this vector model
has a symmetry in all degrees. For real general linear groups
write $\sigma_d:=\operatorname{sgn}(\det)$ on $G_d$.

\begin{proposition}\label{prop:one-column}
Let $F=\mathbb R$, $s\geqslant2$ and $d=s(s-1)/2$. For every
Casselman--Wallach representation $Y$ of $G_s$ there are natural
isomorphisms of $G_1$-modules
\begin{equation}\label{eq:reversal}
 T_i^{s,1}(Y)^\vee
     \cong \sigma_1^s\otimes
            T_{d-i}^{s,1}(Y^\vee\otimes\sigma_s^s)
               \qquad(0\leqslant i\leqslant d).
\end{equation}
\end{proposition}

\begin{proof}
Let $P_e$ be the polynomial Gaussians of parity $e$ on
$\mathbb R^s$, where parity indices are taken modulo two. Put
$K=\operatorname O(s)$ and $A=A_s$. The associated graded module
is the parity space $M_e$ in $\mathbb C[x_1,\ldots,x_s]$, with
$q_{ij}$ acting by $x_ix_j$. Let $F_\bullet\to P_e$ be the
filtered resolution of Section~\ref{sec:fibre} for the character
$\sigma_1^e$ of $K_1$. It ends in degree $d$.

\subsubsection*{Transposing the resolution}
The following natural identifications for all
$(\mathfrak g,K)$-modules $M$ transpose a map between the
induced modules.
\[
       (Q(B)\otimes M)_{\mathfrak g,K}
       \cong (B\otimes M)_K
       \cong\operatorname{Hom}_{\mathfrak g,K}(Q(B^*),M).
\]
The left side denotes algebraic coinvariants. A map from
$Q(B)$ to $Q(C)$ induces a natural transformation between
the corresponding functors of $M$, hence a map from $Q(C^*)$
to $Q(B^*)$. Give a dual generator the negative of its old
degree. The resulting cochain complex $F^\dagger$ has
as its associated graded the $A$-dual of the graded resolution
with $q$ replaced by $-q$. Indeed the transpose transfers
enveloping algebra elements by the antipode, as in
\eqref{eq:balance}. The substitution $q\mapsto-q$ is absorbed
on graded modules by multiplying degree $a$ by $(\sqrt{-1})^a$.

We compute $\operatorname{Ext}_A^j(M_e,A)$ directly. Over
$B_0=\mathbb C[x_1^2,\ldots,x_s^2]$ the module $M_e$ is free
on the squarefree monomials of parity $e$. The remaining
variables of $A$ are the $d$ off-diagonal entries. On
$A\otimes_{B_0}M_e$ take the Koszul complex of
$q_{ij}\otimes1-1\otimes x_ix_j$ for $i<j$. It resolves $M_e$.
Each operator is monic in a new variable, so it is injective
even after quotienting by the preceding operators. Taking its
cokernel substitutes the commuting multiplication operator for
that variable. The same argument works for the transposed
operators. Thus only $\operatorname{Ext}^d$ survives. It is
$\operatorname{Hom}_{B_0}(M_e,B_0)$ with the transposed action,
tensored with the dual determinant line of the off-diagonal
variables.

Taking the coefficient of $x_1\cdots x_s$ in a product pairs
complementary squarefree monomials perfectly over $B_0$.
Consequently the last module is $M_{e+s}$ up to a grading shift
and a twist by $\sigma_s^s$. To check the twist, compare
the transported $K$-action with the usual one. At each
$k\in K$ their ratio is a graded $A$-automorphism.
In even parity it acts by a scalar on the generating line.
In odd parity the relations $q_{ii}x_j=q_{ij}x_i$ force
a common scalar on the $x_i$. The ratio is therefore
a character in either case.
A coordinate reflection acts by $-1$ on the coefficient line
and by $(-1)^{s-1}$ on the exterior line. Their product determines
the character since reflections are conjugate and generate $K$.

It follows that $F^\dagger$ is exact below $d$, and its last
cokernel $H$ has associated graded $M_{e+s}\otimes\sigma_s^s$
up to a shift. Indeed one removes leading cycles by graded exactness.
At the last arrow, if a preimage has higher degree than its
image, its leading term is a cycle. Subtract a boundary lifting
that term and repeat. The filtrations are bounded below, so
the image in each degree comes from the same filtration degree
in the source. This identifies the associated graded cokernel
with the cokernel of the graded arrow.

\subsubsection*{Recovering the filtered module}
To identify $H$ with $P_{e+s}\otimes\sigma_s^s$ we must
recover the lower terms of the relations. Fourier transformation
will leave just one scalar undetermined. A central element
will fix that scalar. Both modules admit a filtration-preserving
operator intertwining the Lie algebra action with
$\theta(X)=-X^t$. For $P_e$ take the Fourier transform with
kernel $\exp(-2i x^t y)$, normalized to fix the Gaussian.
It commutes with $K$ and multiplies the symbol in degree $a$
by $(-i)^a$. Lift it to the resolution of $P_e$ as a map to
the $\theta$-twist. On each homogeneous generator of degree
$a$ start with $(-i)^a$ times the generator. These maps already
commute with the differentials on symbols because $\theta$ is
minus the identity on $\mathfrak p$. Correct the lower terms
successively by strictness, as in Section~\ref{sec:fibre}.
After transposition the induced operator on $H$ is invertible
on symbols, hence also on $H$ by the bounded below filtration.
On $P_{e+s}\otimes\sigma_s^s$ we use its own Fourier transform.

The lowest generating $K$-space is either a line or the
standard representation of $K$, with the indicated twist. It
is irreducible, so we can normalize each operator to be the
identity there. On symbols $j$ steps above the generator it
acts by $(-1)^j$, counting one step for each factor from
$\mathfrak p$. We compare the relations in the modules induced
from this common generating space.

In odd parity the graded relations are generated in one step
by the kernel of
$\operatorname{Sym}^2 V_s\otimes V_s\to\operatorname{Sym}^3 V_s$.
Indeed exchanging the unpaired index with a member of a pair
generates all rearrangements. These relations have no lower
correction, since their lifts using $\mathfrak p$ have opposite
$\theta$-sign to the generator. In even parity the graded
relations are generated in two steps by the $2$ by $2$ minors of
the symmetric matrix. This time exchanging members of two
pairs generates all rearrangements. Lift the relations by
symmetrizing products in $\mathfrak p$. Their sign permits
only a correction in the generating line.

There is just one invariant quadratic relation up to scalar,
$\operatorname{tr}(q^2)-(\operatorname{tr}q)^2$. Indeed the
two trace polynomials span the quadratic invariants and agree
in rank one. Since the correction takes values in the generating
line, equivariance determines it from this one relation after
canceling the common character. Consider
\[
              Z=\sum_{a,b} E_{ab}E_{ba}
                          -\Bigl(\sum_a E_{aa}\Bigr)^2 ,
\]
where $E_{ab}$ are matrix units. The compact quadratic part
kills the generating line and the noncompact symbol is a
nonzero multiple of the displayed relation. On polynomial
Gaussians the action $E_{ab}=-x_b\partial_a-\delta_{ab}/2$
gives $Z=-s(s-1)/4$. The same scalar acts on $H$. In fact
$Z+s(s-1)/4$ acts on $F_\bullet$ by a map lifting zero,
hence null-homotopic. Transposition gives the action of its
antipode, which fixes this central element. This determines
the correction identically in the two modules. The resulting
relations generate each kernel by induction on the filtration,
proving the claim.

\subsubsection*{Duality}
Read $F^\dagger$ backwards as a projective resolution of $H$.
Term by term the dual of $(B\otimes Y_K)_K$ is
$(B^*\otimes (Y^\vee)_K)_K$ by admissibility, with transposed
arrows by the defining adjunction. Theorem~\ref{thm:cmp} now
gives \eqref{eq:reversal} on each parity, with the shift by $s$
accounting for the character of $K_1$.

For the full $G_1$-action, $t\in G_1$ acts on homology by the
endomorphism of the coefficient given by $tI_s$. Indeed
$(tI_s,t)$ acts trivially on the oscillator, and the diagonal
source action on relative homology is trivial for central
scalars by Cartan's formula and the compact projection.
Naturality thus gives the action on positive scalars as well.
\end{proof}

\subsection{Sharpness for infinite-dimensional inputs}

Let $E_{\leqslant j}$ be the largest subrepresentation of $E$
all of whose irreducible constituents have largest orbit of
rank at most $j$. It exists by finite length and exactness of
the Whittaker quotients. In particular $E_{\leqslant0}$ is the
largest finite-dimensional subrepresentation. Put $j=1$ when
$F=\mathbb R$ and $m$ is odd, and $j=0$ otherwise. Then
\begin{equation}\label{eq:small-source}
                T_l(E_{\leqslant j})\xrightarrow{\ \sim\ }T_l(E)
\end{equation}
for any Casselman--Wallach $E$. Injectivity follows from
vanishing in degree $l+1$. For surjectivity use the coefficients
$v_b$ of any top cycle as above. They generate a submodule of
$E_K$ to which the same filtration argument applies. The cycle
remains a cycle in this submodule, since compact projection
preserves the injection on chain spaces. The rank bound and
\eqref{eq:saturation} put the submodule in
$(E_{\leqslant j})_K$. This proves surjectivity on each compact
type and hence \eqref{eq:small-source}.

\begin{corollary}\label{cor:infinite}
Under the assumptions of Section~\ref{sec:last}, the largest
possible degree of nonzero theta homology for infinite-dimensional
irreducible inputs is $l$ over $\mathbb R$ with $m$ odd, and
$l-1$ in all other cases.
\end{corollary}

\begin{proof}
Over $\mathbb R$ with $m$ odd and $m\geqslant3$, take a witness
for $(3,2^{u-1})$ from Theorem~\ref{thm:profile}.
Theorem~\ref{thm:last} forces this input to be infinite dimensional.
For $m=1$ use the following consequence of Proposition~\ref{prop:one-column}.
Let $s=n$ and choose $E$ with
$\mathcal L(E^\vee\otimes\sigma_s^s)=R_{s-1}\sqcup\{\nu_1^{\sqrt{-1}}\}$,
with the sign character $\sigma_s$ as above. This $E$ is
infinite dimensional since the entries of its infinitesimal
character have different imaginary parts.
Theorem~\ref{thm:smallparameter} gives a nonzero degree-zero
group on the right of \eqref{eq:reversal}, as required.

In the remaining cases \eqref{eq:small-source} gives the upper
bound. Choose a character $\eta$ with $T_l(\eta)\ne0$ as in
Theorem~\ref{thm:bound}. Let $P$ be a minimal parabolic subgroup
of $G_n$ and let $I$ consist of smooth densities on $G_n/P$,
twisted by $\eta$. Integration gives an exact sequence
\[
                        0\longrightarrow J\longrightarrow I
                            \longrightarrow\eta\longrightarrow0 .
\]
We claim that $I$ has no finite-dimensional subrepresentation
and $J$ has no finite-dimensional constituent. Untwist by $\eta$.
In the dual, evaluation at the base flag spans a line stable
under the complexified Lie algebra of $P$, a Borel subalgebra.
In the module generated by this line, all other weights are
strictly lower by the triangular decomposition. Hence the
enveloping center preserves the line. Translates
of the evaluation separate sections, hence the center acts by
scalars on the space of densities. Integration then gives the
infinitesimal character of the trivial representation. The only finite-dimensional
possibilities are the trivial representation and, over $\mathbb R$,
the determinant sign. On the compact flag manifold the trivial
compact type occurs once and the sign is absent, by compact
Frobenius reciprocity. There is no invariant density, since
$n\geqslant2$ and the stabilizer has nontrivial modulus.

Now $T_l(I)=0$ by \eqref{eq:small-source}, so $T_l(\eta)$
injects into $T_{l-1}(J)$. A composition series of $J$ supplies
an infinite-dimensional irreducible witness.
\end{proof}
\subsection{Criteria for nonvanishing in the highest degree}

Retain the hypotheses of Theorem~\ref{thm:last} on the ranks,
and put $h=\lfloor\delta/2\rfloor$. Let $\operatorname{or}_h$
be the orientation character of $G_h/K_h$, namely
$\sigma_h^{h+1}$ over $\mathbb R$ and $\mathbf1_h$ over
$\mathbb C$. For an irreducible representation $A$ of $G_{h+1}$
write $\chi_A$ for its central character. We will use the
following two tests on $A$.
\begin{itemize}
\item Over $\mathbb R$ require
$R_h\subseteq\mathcal L(A^\vee\otimes\sigma_{h+1}^{h+1})$,
using the multiset notation of Section~\ref{sec:params}.
\item Over $\mathbb C$ require that $A$ be of the form
\begin{equation}\label{eq:complex-test}
  \frac{\det}{\lvert\det\rvert}\otimes
        \operatorname{Sym}^a V_{h+1}\otimes
        \overline{\operatorname{Sym}^b V_{h+1}^*},
             \qquad a,b\geqslant0 ,
\end{equation}
or its complex conjugate. Here $V_{h+1}$ is the defining
representation of the full group and $\lvert\det\rvert$ uses
the ordinary complex modulus.
\end{itemize}

\begin{theorem}\label{thm:tests}
For irreducible $E$ the following rules decide whether $T_l(E)$
is nonzero. In each case the space specified is the normalized
Whittaker quotient for the partition in Theorem~\ref{thm:last}.
Its nonvanishing is necessary and sufficient.
\begin{itemize}
\item If $m=2u$, use
$\operatorname{Hom}_{G_h}(\operatorname{or}_h,E)$,
where $G_h$ acts on the last $h$ coordinates. Only finite-dimensional
$E$ can contribute.
\item If $m=2u+1$ and $E$ is finite dimensional, decompose
\[
           E|_{G_u\times G_{h+1}}=\bigoplus_A B_A\boxtimes A .
\]
Use $\bigoplus_A B_A\boxtimes\chi_A$, summed over the $A$
passing the test for the field in question. This rule applies
also for $m=1$ and arbitrary irreducible $E$, with $A=E$.
\item If $m=2u+1\geqslant3$ and $E$ is infinite dimensional,
only the real case with largest source partition
$\lambda=(2,1^{n-2})$ can contribute. In that case use
\[
           \operatorname{Hom}_{G_h}
                (\operatorname{or}_h,\mathsf J_\lambda(E)),
\]
where $G_h$ acts on the $h$ added rows of length one.
\end{itemize}
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:last} it suffices to compute the indicated
models. The even case $\mu=(2^u)$ and the odd case
$\mu=(3,2^{u-1})$ both give residual ranks $(h,0)$ in
\eqref{eq:descent}. The degree is $\dim_{\mathbb R}(G_h/K_h)$.
In the top relative chain space the cycle condition says that
all noncompact directions kill the coefficient of a volume
element, since their brackets are compact. Compact invariance
requires the orientation character. This gives the two Hom
spaces with the commuting actions. In the latter case
$\mathsf J_\lambda(E)$ is finite dimensional by
Section~\ref{sec:products}.

For $(2^u,1)$ the residual ranks are $(s,1)$ with $s=h+1$.
The source orbit is zero and the restriction in the statement
is semisimple in finite dimension. Indeed, the split center of
$G_n$ acts by scalars, the block scalar directions in the derived
algebra are semisimple, and the component group is finite.
We must therefore compute $T_l^{s,1}(A)$.
The action of $G_1$ is by $\chi_A$, since $(tI_s,t)$ acts
trivially on the oscillator and central scalars act trivially
in diagonal homology, as in Proposition~\ref{prop:one-column}. Over $\mathbb R$,
\eqref{eq:reversal} and Theorem~\ref{thm:smallparameter} give
the asserted criterion. The nonzero space has dimension one,
since the degree-zero lift has scalar action and a unique
irreducible quotient of multiplicity one.

\subsubsection*{The complex vector calculation}
Now $F=\mathbb C$, $l=h^2+h$ and we may assume $A$ finite
dimensional by Theorem~\ref{thm:last}. Pullback by
$g\mapsto g^{-t}$ exchanges the two families in
\eqref{eq:complex-test}. Fourier transformation for the real
part of the bilinear pairing implements this pullback on the
oscillator together with inversion on $G_1$. We can thus assume
that the exponent of the positive real scalars on $A$ has
nonpositive real part.

As in the proof of Theorem~\ref{thm:bound}, all jets at zero
are acyclic. Their scalar exponents have real parts at most
$-s$. The stabilizer of the last basis vector is
$G_h\ltimes U$, where $U$ consists of matrices with ones on
the diagonal and arbitrary entries below the diagonal in the
last row, all other entries being zero. Shapiro's lemma gives
the coefficient $A\otimes\nu_h^{1/2}$ on this stabilizer.
Filter the relative chains by the number of exterior factors
from the Levi subgroup $G_h$. The resulting spectral sequence
first takes the homology of $U$ with this coefficient and then
the relative homology of $G_h$.

In each degree the homology of $U$ is a finite-dimensional
semisimple $G_h$-module, since the center of the Levi acts
semisimply on the chains. Only the trivial summands of this
module contribute to the relative homology of $G_h$. To see this,
resolve the trivial module. The center of the enveloping algebra then
acts on homology through the infinitesimal character of
that module. No other finite-dimensional simple module has this
infinitesimal character, and $G_h$ is connected.

The complexified Lie algebra of $G_s$ has two factors, one
holomorphic and one antiholomorphic. In either factor write
$\mathfrak u$ for the lower row of length $h$ and let $\alpha$ be the highest weight of the corresponding
factor of $A$ for the upper triangular Borel. Before twisting,
the required $\mathfrak{gl}_h$-weight is
$(-1/2,\ldots,-1/2)$. If this weight occurs in
$\mathfrak u$-homology, we claim the multiset identity
\[
           \{\alpha+\rho_s\}
             =\{\rho_h\}\sqcup\Bigl\{\sum_{k=1}^s\alpha_k\Bigr\},
    \qquad \rho_j=((j+1-2k)/2)_{k=1}^j .
\]
For this calculation enlarge the Levi by retaining the last
diagonal entry. Its weight must be
$\sum_k\alpha_k+h/2$ by the total scalar action. Project a
central element to the enveloping algebra of this Levi, ordering
the lower row first and the upper column last. All discarded
terms have a lower row factor on the left by block weight zero.
Thus the central element acts on coinvariants by its Levi
projection. Apply this identity termwise to a free enveloping algebra
resolution. By the Poincar\'e--Birkhoff--Witt theorem its
terms are free over $U(\mathfrak u)$, so it gives the same
central action in every homology degree. Acting on an upper
triangular highest weight vector gives the same central
eigenvalue before and after projection. Thus in Harish--Chandra
coordinates the projection adds $(1/2,\ldots,1/2,-h/2)$ to the Levi parameter. This is
the difference $\rho_s-(\rho_h,0)$. The asserted equality follows.

The entries on the left are distinct with integral pairwise
differences. The extra entry therefore lies strictly above
or below the consecutive string $\rho_h$. Equivalently the
only possibilities for $\alpha$ are
\[
   (1/2+a,1/2,\ldots,1/2)
       \quad\text{or}\quad
   (-1/2,\ldots,-1/2,-1/2-b),\qquad a,b\geqslant0 .
\]
In the first case the required type occurs exactly once in
the radical chains, in degree $h$. Indeed the restriction of
$\operatorname{Sym}^a V_s$ is the sum of the symmetric powers of
$V_h$ of degrees $0$ through $a$. With
$\bigwedge^j V_h^*$ one needs total scalar weight $-h$, which
forces degree zero in the symmetric power and $j=h$. In the
second case one needs weight zero in the dual symmetric powers
tensored with $\bigwedge^j V_h^*$, forcing both degrees zero.
These types survive in homology since no adjacent term contains
them.

The chain complex of $U$ is the tensor product of the
complexes for the two lower rows. If both highest weights
have positive entries, they violate the scalar inequality.
If both have negative entries, only degree zero contributes
from $U$, so the total degree is at most $h^2$. With opposite
signs, the second page is concentrated in $U$-homology
degree $h$. The top class of $G_h/K_h$ in degree $h^2$
therefore survives with multiplicity one. The two half-integral
determinant weights combine to give $\det/\lvert\det\rvert$
or its inverse. Undoing the Fourier transform if necessary
gives precisely \eqref{eq:complex-test} and its conjugate.
\end{proof}
\subsection{Unitary inputs}\label{sec:unitary}

\begin{corollary}\label{cor:unitary}
Suppose $2n-m\geqslant2$ and put $h=\lfloor(2n-m)/2\rfloor$.
The irreducible unitary representations $\pi$ with
$\Theta_l(\pi)\ne0$ are precisely the following.
\[
\begin{array}{c|cc}
      &m\ \text{even}&m\ \text{odd}\\ \hline
 \mathbb R & \sigma_n^{h+1}
           & \sigma_{n-1}^{h+1}\times_-\xi
                  \quad(\xi\ \text{any unitary character of }G_1)\\
 \mathbb C & \mathbf1_n
           & (\det/\lvert\det\rvert)^{\pm1}
\end{array}
\]
In every case the model at the largest target orbit is a line.
\end{corollary}

\begin{proof}
An irreducible finite-dimensional unitary input is a character.
For even $m$, the first test in Theorem~\ref{thm:tests} gives
the result. For odd $m$ over $\mathbb C$, the only characters
in \eqref{eq:complex-test} and its conjugate have $a=b=0$.
Over $\mathbb R$ no unitary character passes the odd test,
since the real parts of the exponents in $R_{h+1}$ and
$R_h$ differ by $1/2$ modulo $\mathbb Z$.

For odd $m\geqslant3$ over $\mathbb R$, the remaining
possibility is a source with largest orbit of rank one.
Here $n\geqslant3$, so $1<n/2$. By
Gourevitch and Sahi \cite[Remark~1.1.7, Definition~1.6.1 and Corollary~4.2.2]{GS},
the unitary representations of this rank are precisely
$\eta\times_-\xi$ for unitary characters on $G_{n-1}$ and
$G_1$. Lemma~\ref{lem:test} identifies the action of $G_{n-2}$
on the one-dimensional Whittaker quotient of the contragredient
with the restriction of
$\eta^{-1}$. Thus $\eta^{-1}|_{G_h}=\operatorname{or}_h$ is
the required condition. As $h\geqslant1$, the determinant on
$G_h$ is surjective, so this fixes $\eta=\sigma_{n-1}^{h+1}$.

For $m=1$ the real test says that $\pi\otimes\sigma_n^n$
has parameter $R_{n-1}$ together with one character. This
character is unitary by the central character of $\pi$.
The normalized product of $\mathbf1_{n-1}$ and that character
is irreducible \cite[Remark~1.1.7]{GS}. It has the indicated
parameter by Theorem~\ref{thm:smallparameter} and
\eqref{eq:square} applied in ranks $(1,n)$. Now $h+1=n$,
which gives the table also in this case.
\end{proof}

For each orbit allowed by Theorem~\ref{thm:profile}
there is a unitary input attaining its last degree, possibly
with a different infinitesimal character.
Let $i$ be that degree. The largest partition
$\eta_i$ in Corollary~\ref{cor:maximum} has the same endpoint,
by downward closure. At $i=0$ take unitary characters in
Lemma~\ref{lem:test}, since $2s-b\leqslant1$ implies
$s\leqslant b$ for nonnegative integers. At $i>0$ the
character giving equality for the residual pair is unitary
over $\mathbb C$ and for even $b$ over $\mathbb R$. For
$\mathbb R$ and $m\geqslant2$ the diagram $\eta_i$ has $b=0$,
since it is either $(m)$ or has $\epsilon=0$ in the formula
of that corollary. Indeed $c$ is even, so $m-u$ is even. Thus one can again use
unitary characters on all columns. Their normalized induction
is irreducible by Section~\ref{sec:products}.
The case $m=1$ follows from Corollary~\ref{cor:unitary} for
positive $i$.

\subsection{Reducibility just below the exact range}

When the bound is one, the first homology group detects
reducibility of the full lift.

\begin{corollary}\label{cor:boundary}
Let $m\geqslant n$ and let $\pi$ be irreducible and unitary. If $m\geqslant2n-1$,
then $\Theta(\pi)$ is irreducible. At $m=2n-2$ it is reducible
exactly for $\pi=\mathbf1_n$. Over $\mathbb R$ at $m=2n-3$
it is reducible exactly for $\pi=\mathbf1_{n-1}\times_-\xi$
with $\xi$ a unitary character of $G_1$.
In all the irreducible cases just listed,
$\Theta(\pi)\cong\pi^\vee\times_-\mathbf1_{m-n}$.
\end{corollary}

\begin{proof}
In these ranks the upper bound is at most one. Thus
\eqref{eq:kernel} reduces to $[N_\pi]=[\Theta_1(\pi)]$.
Reducibility is equivalent to nonvanishing in degree one.
Apply Theorem~\ref{thm:bound} and Corollary~\ref{cor:unitary}.
\end{proof}

\subsubsection*{Comparison with the analytic criterion}
Chen, Li, Long, Tang and Zou \cite[Theorem~4.7]{CLLTZ}
prove irreducibility for a unitary input in ranks
$n\leqslant m$ if either of the standard local factors
$L(s,\pi)$ and $L(s,\pi^\vee)$ is holomorphic at
$s=(1+m-n)/2$. This already gives the assertion for
$m\geqslant2n-1$. Indeed, the matrix coefficients of $\pi$ are
bounded, so the Godement--Jacquet integral
\cite[\S2, p.~595]{FSX}, with the power
$\lvert\det\rvert_F^{s+(n-1)/2}$ against Haar measure,
converges locally uniformly for
$\operatorname{Re}s>(n-1)/2$. With additive measure on the
matrix space the exponent of $\lvert\det\rvert_F$ is
$\operatorname{Re}s-(n+1)/2>-1$. To see integrability on a
ball, write the absolute determinant as the product of the
lengths of the successive orthogonal projections in
Gram--Schmidt orthogonalization, squaring these lengths over
$\mathbb C$. Integrate from the last column to the first.
The bound at each step is uniform in the preceding independent
columns, and rapid decay handles infinity by dilation.
At a pole of $L(s,\pi)$ in this half-plane, division by
$L(s,\pi)$ would make every normalized integral vanish.
This contradicts the nonvanishing of the normalized trilinear
form at every point \cite[Theorem~2.1]{FSX}.

Thus the analytic criterion applies for $m\geqslant2n-1$,
when $(1+m-n)/2\geqslant n/2$. The homological criterion
also shows exactly which unitary inputs give reducible lifts
in the cases just below this range.

\section{Computing the supports of the full and small lifts}\label{sec:support}

The bounds in Theorem~\ref{thm:interval} describe what is possible
with a given source orbit. For an individual input we can decide
occurrence from a finite presentation. By this we mean a
finite-dimensional $K$-stable generating space with the action of
$K$, together with finitely many relations over the enveloping
algebra. We compute the quotient map to the small lift as well,
since its kernel can carry the largest orbit of the full lift.

\begin{theorem}\label{thm:algorithm}
Let $1\leqslant n\leqslant m$. Assume that exact arithmetic and
zero tests are available in finite algebraic extensions of the
field generated by the input coefficients. For Langlands
parameters, whether given as input or enumerated in constructing
the small lift, assume also that we can test integrality and
compare real parts.

Given a finite presentation of $E_K$ and $i\geqslant0$, one can
determine $\operatorname{WO}(T_i^{n,m}(E))$ by finitely many
such operations and tests. For $E=\pi^\vee$ irreducible one can
also present
the small lift and the kernel of the quotient from the full
lift, and determine $\operatorname{WO}(\theta_{n,m}(\pi))$.
In the irreducible case one may start with Langlands data.
\end{theorem}

The empty occurrence set records a zero module. Taking the
maximal elements gives the Whittaker support.
All compact projections in the calculation take place in
finite-dimensional spaces. For instance, to find invariants,
solve the infinitesimal invariance equations and, for an
orthogonal group, impose invariance under one reflection.
By semisimplicity the complementary summand is the span of
the images of the Lie algebra operators and, in the orthogonal
case, the differences under that reflection.

\subsection{Presenting the homology}

Write $U:=U(\mathfrak g)$ and $U':=U(\mathfrak g')$. For a
finite-dimensional $K$-module $D$, recall $Q(D)$ from
Section~\ref{sec:fibre} and define $N(D)$ by taking compact
coinvariants as follows.
\[
 Q(D)=U\otimes_{U(\mathfrak k)}D,\qquad
 N(D):=(\mathcal P\otimes D)_K .
\]
The action of $K$ on $Q(D)$ is diagonal, using the adjoint
action on $U$. We identify compact invariants and coinvariants
by averaging. Resolve $E_K$ by modules $Q(D_j)$. To compute homology in
degree $i$ we need only construct the resolution through
degree $i+1$. At each step take the compact span of
a finite list of generators of the kernel. Such lists exist by
noetherianity and can be found by elimination as explained below.

The module $M_i:=T_i^{n,m}(E)_{K'\text{-fin}}$ is the $i$-th
homology of
\begin{equation}\label{eq:present}
                \cdots\longrightarrow N(D_1)
                              \longrightarrow N(D_0).
\end{equation}
Indeed apply relative chains to the tensor product of the
resolution with $\mathcal P$. The tensor identity identifies
$\mathcal P\otimes Q(D)$ with the module induced from
$\mathfrak k$ on $\mathcal P|_K\otimes D$. It is relatively
projective, since maps out of it are compact intertwiners on the
inducing space and locally finite compact modules are semisimple.
The homology is therefore concentrated in degree zero and equals
$N(D)$. Taking the resolution first gives the left side of
\eqref{eq:comparison}, proving the claim. In the differential an
entry $u\otimes v$ in the image of a generator transfers the
antipode of $u$ to the Gaussian factor, followed by compact
projection.

To construct $N(D)$ over $U'$, filter by polynomial degree and
give Lie algebra generators weight two. The leading noncompact
action is multiplication by the coordinates of $x^*x$, with the
sign and scalar from differentiating the right action. Compact
generators have zero symbol in this weight. Hence
\[
   \operatorname{gr}N(D)=(\mathbb C[X]\otimes D)^K
\]
as a module for $S(\mathfrak g')$ acting through the column Gram
map. The tensor argument of Section~\ref{sec:cone} with the two
sizes exchanged gives explicit generators. Embed $D$ in a finite
sum of tensor products of $V_n$ and $V_n^*$. A search in order
of tensor length terminates by the argument there. After removing
Gram factors, each variable must be paired with a tensor factor
of this sum. Pair any remaining tensor factors with one another.
Project to $D$ and take the finite $K'$-span.

The relations are polynomial syzygies, that is, vectors of
polynomials mapping to zero under the generator map. Introduce
both matrix and symbol variables and impose the equations
identifying symbols with their quadratics or zero. In the
graph of the generator map modulo these equations, eliminate
the output coordinates and then the matrix variables.

Lift generators by multiplying by the Gaussian, and a homogeneous
relation by Poincar\'e--Birkhoff--Witt symmetrization. Its value
now has smaller degree. Express the highest remaining term by
the graded generators and repeat until the value is zero. These
corrected relations generate the kernel by the same induction
on the leading term of any relation. The reduction also expresses
each image under \eqref{eq:present} in the new generators.

For elimination in either enveloping algebra use ordered
monomials with a degree order. The leading exponents add under
products because commutators have lower degree. Cancel least common
leading multiples of two relations in the same free summand and
adjoin any nonzero reduced remainder. Each addition strictly
enlarges the submodule of leading monomials. This must stop.
Indeed, among infinitely many additions to one summand we
could extract a subsequence with nondecreasing exponents,
one coordinate at a time. Each later monomial would then
already be a multiple of the first.

The resulting relations form a \emph{Gr\"obner basis}, meaning that their leading monomials generate the full
submodule of leading monomials. Indeed, consider a cancellation
of the largest monomial in a sum of left multiples.
Reordering errors are smaller and each leading cancellation
reduces to a multiple of a tested pair. A block order eliminating
the range summands of a graph computes kernels. Thus one obtains
generators for cycles and relations from the boundaries, taking
compact spans and computing the relations again whenever the
generators change. These spans are finite since the adjoint
action preserves each finite filtration piece. This gives the
promised presentation of $M_i$.

\subsection{Reading the orbits from the presentation}\label{sec:read}

Use the ordinary filtration by enveloping algebra degree on the
chosen $K'$-stable generating space, now giving each Lie algebra
generator degree one. Compute a Gr\"obner basis in degree
order and take the full highest homogeneous part of each
basis element. These parts present
$\operatorname{gr}M_i$, since reduction in degree order never
increases degree. Compact symbols act by zero, so this
is a presentation over $S(\mathfrak p')$ for the noncompact
summand $\mathfrak p'$ of $\mathfrak g'$. If the presentation
has $b$ generators, let $I_i$ be its \emph{zeroth Fitting ideal},
generated by the $b$ by $b$ minors of
the relation matrix. For $b=0$ we take the unit ideal.
The support is the zero locus of $I_i$, since the fibre is
nonzero exactly where the relations fail to span.

Identify $(\mathfrak p')^*$ by trace with complex symmetric
matrices over $\mathbb R$ and with arbitrary complex matrices
over $\mathbb C$. In the latter case the second Lie algebra
component is determined by the first and has the same nilpotent
partition. Finiteness under the center forces nilpotence on the
support, since the traces of powers are restrictions of leading
central symbols.

For each $\alpha\vdash m$ test the system over $\mathbb C$
\begin{equation}\label{eq:orbit-test}
       I_i(Z)=0,\qquad
       \operatorname{rank} Z^j=\sum_a\max(\alpha_a-j,0)
                              \quad(1\leqslant j\leqslant m).
\end{equation}
For rank $k$, set the minors of size $k+1$ equal to zero.
When $k>0$, also require some minor of size $k$ to be nonzero,
using an inverse variable for each choice of that minor.
By the weak Nullstellensatz such a system has a solution
exactly when its ideal does not contain $1$. This is a
Gr\"obner basis test.

Keep the successful partitions and all those dominated by one
of them. Indeed \eqref{eq:saturation} gives the annihilator
variety by saturating the support and taking its closure.
Complex nilpotent orbit closure is dominance, componentwise in
the two-factor case. On the real locus each partition gives
one orbit for the full group. The occurrence criterion in
Section~\ref{sec:products} now gives the stated rule.
This argument applies equally to the quotient constructed next.

\subsection{Recovering the small quotient}\label{sec:quotient}

Let $E=\pi^\vee$ be irreducible and $M=M_0$. We will recover
each submodule of $M$ from its multiplicity spaces on a finite
set of compact types.

\subsubsection*{The infinitesimal character}
By \eqref{eq:centers} the center of $U'$ acts on $M$ through
a single character $\chi$ even if $M$ is not semisimple.
To find $\Lambda(E)$ from the presentation, use the central
elements corresponding to the first $n$ power sums in each
complexified factor. One obtains them by symmetrizing trace
powers and correcting lower degrees by Harish--Chandra
projection. Reduce their actions on one nonzero generator.
The resulting scalar multiples give the power sums, so
Newton's identities determine the monic polynomial with roots
$\Lambda(E)$. Take these roots with multiplicity in a finite
splitting field. Adjoining the string
$\rho_r=((r-1)/2,(r-3)/2,\ldots,(1-r)/2)$ to these roots in
each factor gives the parameter of $\chi$, where $r=m-n$.

\subsubsection*{Choosing compact types}
Choose a sum $D$ of distinct $K'$-types such that every simple
Harish--Chandra module of character $\chi$ contains at least
one of them. A finite list is obtained by enumerating
the standard parameters with that character and using
Lemma~\ref{lem:type}. Over $\mathbb C$ match the two lists of
shifted entries with integral differences to give characters.
Over $\mathbb R$ a single entry gives a character with either
sign. Two entries of positive integral difference $l$ can form
a discrete series block of lowest rotation weight $l+1$ with
twist determined by their mean. These are the usual infinitesimal
characters of the blocks. For the two-dimensional block the gap
is the lowest $\mathfrak{sl}_2$ weight minus one. Once a gap
is known to be a positive integer, we recover its value by
testing equality with $1,2,\ldots$ in turn. Normalized induction
concatenates the lists. Thus only finitely many choices
and orderings occur, also for singular parameters.

Put
\[
 W:=\operatorname{Hom}_{K'}(D,M),\qquad
 \mathcal A:=(U'\otimes\operatorname{End}(D^*))^{K'} .
\]
The algebra $\mathcal A$ acts on $W$ under the identification
$W\cong(M\otimes D^*)^{K'}$. There is an inclusion-preserving bijection
\begin{equation}\label{eq:lattice}
 \{\text{Harish--Chandra submodules of }M\}
   \longleftrightarrow
 \{\mathcal A\text{-submodules of }W\}.
\end{equation}
Indeed, from a stable subspace $W_0$ generate the submodule
by the values $f(D)$ for $f\in W_0$. A map from $D$ into this
submodule is a sum of maps $v\mapsto u f(av)$ with $u\in U'$
and $a\in\operatorname{End}(D)$, by expanding on a basis of $D$.
For an intertwiner we may average the sum. Averaging
$u\otimes a^t$ gives an element of $\mathcal A$, so the resulting
intertwiner lies in $W_0$. Conversely, each submodule is
generated by its chosen compact types. Otherwise the quotient
by the submodule they generate would contain a chosen type.
Exactness of projection onto a compact type would lift it
to the original submodule, a contradiction.

\subsubsection*{How many operators suffice}

We use \eqref{eq:operatorbound} with $G_m$ in place of $G_n$.
For each $K'$-module $B$ below, fix an embedding into a
finite sum of tensor products of $V_m$ and $V_m^*$ with at most
$d(B)$ factors in each product.

Let $D_0'$ be the finite compact generating space in a presentation
of $M$. The associated graded module of $M$ is a quotient of
$S(\mathfrak p')\otimes D_0'$. On this quotient all functions
$X\mapsto\operatorname{tr}(X^r)$ with $r>0$ act by zero.
They are restrictions of invariant polynomials on
$\mathfrak g'$, using one copy in the complex case, and their
symmetrizations are central with scalar action. Apply
\eqref{eq:operatorbound} to $D_0'\otimes D^*$. Lift the resulting
generators by symmetrization, reduce in the presentation and keep
a maximal independent set. This gives a basis of $W$, by exactness
of compact projection and induction on the filtration degree.

To compute the image of $\mathcal A$, first move the compact
Lie algebra factors to the right in each ordered monomial. On intertwiners
$f:D\to M$ these factors act by precomposition on $D$, so they
can be absorbed into $\operatorname{End}(D^*)$. This reordering
can be made equivariantly, using symmetrization separately on
the compact and noncompact factors. It remains to consider
symmetrizations of
$(S(\mathfrak p')\otimes\operatorname{End}(D^*))^{K'}$.

If a leading term has a factor $\operatorname{tr}(X^r)$ with
$r>0$, subtract
the product of its central lift and the symmetrization of the
remaining tensor. Their leading symbols agree after setting
compact variables to zero. Terms containing a compact variable
have smaller noncompact degree after reordering and absorption,
and the central lift acts by a scalar. Induction on degree now
shows that operators of degree at most
\[
                             (m-1)d(D)
\]
linearly span the image algebra. Here we used
\eqref{eq:operatorbound} for $\operatorname{End}(D^*)$ embedded
using at most $2d(D)$ tensor factors. The same bound works
for any module with this scalar infinitesimal character.

\subsubsection*{The radical and the quotient map}
Write $A_W$ for the computed image algebra in
$\operatorname{End}(W)$. Its \emph{Jacobson radical} $J$ is the
ideal annihilating every simple $A_W$-module. To compute it,
take the kernel of the trace pairing
\[
         (a,b)\longmapsto\operatorname{tr}_{A_W}(L_{ab}),
              \qquad L_c(x)=cx .
\]
Indeed, compute the trace along a composition series of
$A_W$ as a left module over itself. Each element of $J$ kills
all the simple factors, and every simple module occurs. On
the semisimple quotient $A_W/J$ the pairing is therefore a
sum of matrix trace pairings with positive integer multiplicities.
These pairings are nondegenerate in characteristic zero.

Since $W/JW$ is semisimple and $J$ kills every simple module,
$JW$ is the intersection of the maximal submodules of $W$.
By \eqref{eq:lattice} the intersection of the maximal
submodules of $M$ is generated by the values of the maps in
$JW$. Howe duality gives the full lift a simple head
\cite[\S2.2]{GX}. This intersection is therefore the kernel
of the map to the small lift. Setting the generators of the
kernel equal to zero presents the small lift, and elimination
gives a presentation of the kernel itself. Applying \eqref{eq:orbit-test} to the
quotient gives its support.

\subsection{Starting from Langlands data}

The same calculation supplies the initial presentation if
we are given the Langlands data of the simple head of a standard
module $I$. Work now on the source side, with its infinitesimal
character $\chi$ and the corresponding sum $D$ of compact
types. Compute $\operatorname{Hom}_K(D,I)$ by compact Frobenius
reciprocity. To evaluate the operators within the degree bound, restrict
inducing functions to $K$. At $k\in K$, use a fixed linear
splitting to write $\operatorname{Ad}(k^{-1})X=A+B$ with $A$
compact and $B$ in the parabolic Lie algebra. Differentiating
$f(\exp(-tX)k)$ differentiates the compact argument in
direction $-A$ and applies the differential of the normalized
inducing representation at $B$. Dependence on $k$ is again
through compact matrix coefficients.

In a real discrete series block each Lie algebra factor moves
a rotation weight by at most two. For example, take the
$\mathfrak{sl}_2$ raising and lowering operators $e,f$ with
$[e,f]$ the weight operator. From a lowest vector $v$ of
positive weight $k_0$ we obtain
$f e^j v=-j(k_0+j-1)e^{j-1}v$ for $j>0$ by commuting $f$
past the $e$'s. Reflection gives the negative weights. Thus
a bounded number of differentiations requires only finitely
many weights, and finite tensor decomposition suffices for
each compact projection.
Taking the radical quotient gives the multiplicity space
$W_{\mathrm{hd}}$ of the simple head.

For each basis map in $W_{\mathrm{hd}}$ take one copy of
\[
              Q_\chi(D):=Q(D)/(\ker\chi)Q(D).
\]
The central ideal is generated by central generators minus
their scalar values. These modules are finitely generated
and finite under the center, hence of finite length
\cite[Theorem~2.2.2]{AGS}. A map from $D$ into the head extends
uniquely to $Q(D)$ by the defining property of induction. It
factors through $Q_\chi(D)$ since the center acts through
$\chi$. The chosen maps therefore give a map from the direct
sum onto the head, which is simple and contains a chosen
compact type. We only need to compute this map on the selected
types. Indeed every intertwiner into a summand is
obtained by applying invariant operators to its tautological
generator map, by the averaging argument of \eqref{eq:lattice}.
Reduce the images of that generator under the bounded list
of operators and retain a basis. The same operators applied
to the corresponding vector of $W_{\mathrm{hd}}$ give the
images of this basis. The kernel on the selected types
generates the entire kernel by \eqref{eq:lattice}. Adding its
relations presents the head. To start with $\pi$ and present
$\pi^\vee$, take the contragredient of each inducing block
and put the resulting real exponents in nonincreasing order.
This completes the proof of Theorem~\ref{thm:algorithm}.

\section{Cancellation in rank two}\label{sec:two}

In the smallest counterexample of Proposition~\ref{prop:family},
the full lift has a regular Whittaker functional that does not
factor through the small lift. We construct this functional
over both fields. Over $\mathbb R$ we also identify the
kernel of the quotient map with the first theta homology.
Thus the regular functional detects a constituent whose class
cancels in the Euler--Poincar\'e characteristic.

\subsection{The two Whittaker models}

For $G_2$ there are only two partitions to test. The model
at $(1,1)$ is the entire continuous dual. At $(2)$ it consists
of the continuous linear forms $\ell$ satisfying
$\ell(u(t)v)=\psi(t)\ell(v)$, where
$u(t)=\left(\begin{smallmatrix}1&t\\0&1\end{smallmatrix}\right)$.

\begin{proposition}\label{prop:two}
Let $n=m=2$ and let $V$ be the standard representation on
$\mathbb C^2$, with $G_2$ acting by its given matrices over either
field. The dimensions of the two models are
\[
\begin{array}{c|cc}
 & (1,1)&(2)\\ \hline
 V^\vee & 2 & 0\\
 \Theta(V)&\infty&1 .
\end{array}
\]
In particular, no target orbit gives the model of $V^\vee$ at
its maximal orbit, even if the choice may depend on $V$.
The Whittaker supports of $V^\vee$ and $\Theta(V)$ are
$\{(1,1)\}$ and $\{(2)\}$, respectively.
\end{proposition}

\begin{proof}
A nonzero regular functional gives infinitely many independent
linear forms by diagonal conjugation, since the conjugates
transform by distinct characters of the same unipotent group.
This proves the first row. For the second row it therefore
suffices to show that the regular model is a line.

Write the two columns of a matrix as $x,y$. The upper unipotent
subgroup on the target acts by replacing $y$ with $y+tx$.
Fourier transformation in $y$, with kernel $\psi(-\xi y)$,
turns this action into multiplication by $\psi(t\xi x)$. The
Jacobian cancels the source factor $\lvert\det g\rvert_F^{-1}$
in \eqref{eq:matrix-action}. By the definition of the coinvariants,
a regular functional on $\Theta(V)$ is thus a $V$-valued
tempered distribution $T$ satisfying
\[
 T\bigl(\phi(g^{-1}x,\xi g)\bigr)=gT(\phi),\qquad
 T\bigl(\psi(t\xi x)\phi\bigr)=\psi(t)T(\phi).
\]
Here $\xi$ is a row vector. The value of the functional on a
tensor with $v^\vee\in V^\vee$ is $v^\vee(T(\phi))$.

Differentiating in all real directions of $t$ shows that every real
coordinate of $\xi x-1$ annihilates $T$. Consequently, on compactly
supported tests $T$ factors through restriction to
\[
 Z=\{(x,\xi)\mid \xi x=1\}\cong G_2/H,\qquad
 H=\{\operatorname{diag}(1,a)\mid a\in F^\times\}.
\]
Indeed, the defining functions are part of a coordinate system
along $Z$, so a test vanishing there is locally a sum of their
multiples by Taylor's formula. Away from $Z$ one of the functions
is locally invertible. Local extensions and a partition of
unity also show that restriction to $Z$ is onto on compactly
supported smooth functions.

The equivariance now leaves at most one dimension. To see this,
lift the distribution on $Z$ to $G_2$ by integrating tests along
the right $H$-cosets. Local sections, a test of integral one on $H$ and a
partition of unity give surjectivity on tests. Multiplying the lifted
distribution by the matrix $g^{-1}$ makes it left invariant,
hence equal to a constant vector times Haar measure. Both groups
are unimodular, so right $H$-invariance of the original lift forces
the vector to lie in $V^H=\mathbb C e_1$. Compactly supported
tests determine $T$ by density.

A nonzero distribution with the required properties is
\[
 T(\phi)=\int \phi(x,\xi)\,x\,\delta_F(\xi x-1)\,dx\,d\xi ,
\]
where $\delta_F$ denotes point mass at zero in the real vector
space underlying $F$. Both the equation and the product measure
are invariant under $(x,\xi)\mapsto(gx,\xi g^{-1})$. To check
continuity, put $d=[F:\mathbb R]$. At fixed $x\ne0$ the measure
in $\xi$ is Euclidean measure on an affine $d$-plane multiplied
by $\lVert x\rVert^{-d}$. Bounding the test function by a Schwartz
seminorm times $(1+\lVert x\rVert)^{-N}(1+\lVert\xi\rVert)^{-N}$ gives, for
$N>d+1$, a constant times
\[
 \int_0^\infty r^d(1+r)^{-N}\,dr
\]
as a bound for the integral of the norm. A nonnegative test
positive at $(e_1,e_1^*)$ with sufficiently small support makes
the real part of the first component positive.
\end{proof}

The equal-rank correspondence of Fang, Sun and Xue
\cite[Theorem~1.2 and the preceding paragraph]{FSX}
identifies the small lift in this example with $V^\vee$. Its regular
model vanishes. Thus the regular functional just constructed
does not descend to the irreducible quotient. The same dimensions
hold on the metaplectic covers, since the scalar in the oscillator
cancels the source twist in the coinvariants and is trivial on
the target unipotent subgroup.
\subsection{The real lift as a nonsplit extension}\label{sec:example}

The regular functional in Proposition~\ref{prop:two} detects
the kernel of the quotient onto the small lift. Over $\mathbb R$
we can identify this kernel and the first theta homology with
the same irreducible representation.

\begin{proposition}\label{prop:circle}
Let $V=\mathbb C^2$ be the standard representation of
$\operatorname{GL}_2(\mathbb R)$. The full lift $\Theta(V)$ is
the space of smooth odd functions on the circle, with action
on unit rows $u=(\cos\theta,\sin\theta)$ given by
\begin{equation}\label{eq:circle}
 (hF)(u)=\lvert\det h\rvert\,\lVert uh\rVert^{-3}
                                      F(uh/\lVert uh\rVert).
\end{equation}
There is a nonsplit exact sequence
\[
              0\longrightarrow R\longrightarrow\Theta(V)
                        \longrightarrow V^\vee\longrightarrow0 ,
\]
where $R$ consists of the odd functions with Fourier coefficients
at $1$ and $-1$ equal to zero. It is irreducible and
$\Theta_1(V)\cong R$.
\end{proposition}

\begin{proof}
For a test function $f$ on the matrix space and $e\in V^\vee$
consider the map
\begin{equation}\label{eq:circle-map}
 f\otimes e\longmapsto
        \left[u\longmapsto\int_{\mathbb R^2} f(xu)e(x)\,dx\right].
\end{equation}
A change of column variable gives source invariance and
\eqref{eq:circle}. Differentiation under the integral gives
continuity into the smooth functions. The map is onto. Indeed,
choose a smooth function $\chi$ of compact support in
$(0,\infty)$ with
$\int\lVert x\rVert^2\chi(\lVert x\rVert)\,dx=1$. On the rank-one
locus set $f_i(xu)=F(u)x_i\chi(\lVert x\rVert)$. The two choices
$(x,u)$ and $(-x,-u)$ give the same value. These functions have
compact support away from zero on the smooth rank-one stratum,
so a tubular neighborhood gives compactly supported smooth
extensions. Sum their tensors with the coordinate covectors.

\subsubsection*{Multiplicity one on the circle}
Only odd weights occur on the target, by $-I$. For row $a$
write $z_a=x_{a1}+i x_{a2}$ and $w_a=x_{a1}-i x_{a2}$, choosing
the orientation of rotations so that the $z_a$ have weight one.
A monomial of weight $j>0$ is a degree-$j$ monomial in the $z_a$
times factors $z_a w_b$. These factors are linear combinations
of the Gram entries $q_{ab}$ and $\Delta=z_1w_2-z_2w_1$.
The identities
\[
 \Delta z_1=2q_{12}z_1-2q_{11}z_2,\qquad
 \Delta z_2=2q_{22}z_1-2q_{12}z_2
\]
remove all $\Delta$ factors. Thus the weight space is generated
over the Gram ring by $\operatorname{Sym}^j(V^*)$ in degree $j$.
A reflection supplies the opposite weight.

Write $D_j$ for the two-dimensional orthogonal type of weights
$\pm j$. A target reflection interchanges the two weights, so the
multiplicity space for $D_j$ identifies with the weight-$j$
space. Modulo the ideal of positive Gram degree this space
is a quotient of $\operatorname{Sym}^j(V^*)$. For odd $j$ the
source standard compact type occurs once in this symmetric
power, by the list of weights $j,j-2,\ldots,-j$. Thus the
degree-zero term of the minimal resolution in
\eqref{eq:finite-complex}, with coefficient $V^\vee$, bounds
the multiplicity of $D_j$ in the lift by one.

Every odd type occurs once on the circle, so surjectivity of
\eqref{eq:circle-map} forces equality for each type.
The kernel on the lift has no compact-finite vectors and is
therefore zero. The open mapping theorem gives a topological
isomorphism.

\subsubsection*{The extension}
The map $F\mapsto\int F(u)u\,du$ is onto $V^\vee$ and has
kernel $R$. Its equivariance follows from the angular Jacobian
$\lvert\det h\rvert/\lVert uh\rVert^2$ of the normalized right
action. On $v_j=e^{ij\theta}$, $j$ odd, the derivative of
$H=\operatorname{diag}(1,-1)$ is
\begin{equation}\label{eq:angular}
       d\Theta(H)v_j=-\frac{j+3}{2}v_{j+2}
                          +\frac{j-3}{2}v_{j-2}.
\end{equation}
Indeed the radial and angular velocities of $u\exp(tH)$ at zero
are $\cos(2\theta)$ and $-\sin(2\theta)$. The coefficients from $\pm3$ to $\pm1$ vanish.
For consecutive odd weights in either $j\geqslant3$ or
$j\leqslant-3$ the coefficients in both directions are nonzero.
Reflection exchanges the two sets. Any nonzero closed
subrepresentation of $R$ thus contains every one of its Fourier
modes, proving irreducibility. An equivariant splitting would
have to send $V^\vee$ to the span of $v_1,v_{-1}$ by compact
equivariance. This span is not stable under $H$, since the
coefficient from $1$ to $3$ is nonzero.

\subsubsection*{The ideal and the radical}
For the filtration of the full Harish--Chandra module $M$
generated by $D_1$, let $x,y$ be the symbols of the noncompact
directions of weights $2,-2$ respectively. The trace direction
acts by a scalar, so its symbol is zero.
In \eqref{eq:angular}, the terms that increase $\lvert j\rvert$ give
\[
        \operatorname{gr} M\cong\mathbb C[x]\oplus\mathbb C[y],
\]
with generators the classes of $v_1,v_{-1}$, respectively.
Terms decreasing $\lvert j\rvert$ have lower filtration degree,
as do the terms between weights $1$ and $-1$. Thus $y$ kills
the first summand and $x$ the second. The zeroth Fitting ideal on this plane is $(xy)$,
giving the whole symmetric nilpotent cone. The quotient has
only the origin in its support.

In \eqref{eq:lattice} it suffices to take $D=D_1\oplus D_3$,
since the two types meet both composition factors. The image
algebra on the two multiplicity spaces is
\[
               \begin{pmatrix}\mathbb C&0\\
                               \mathbb C&\mathbb C\end{pmatrix}.
\]
It contains both projections and preserves the second line.
The coefficient from $1$ to $3$ supplies the lower left entry
by compact averaging as in \eqref{eq:lattice}. The radical is
the strictly lower triangular part, whose image generates $R$.

Finally Theorem~\ref{thm:bound} excludes degrees above one.
In equal ranks the Euler identity of Geng and Xue
\cite[Theorem~1.2 with $t=n$]{GX} in the normalization
\eqref{eq:matrix-action} gives
\[
           [\Theta_1(V)]=[\Theta(V)]-[V^\vee]=[R].
\]
The homology has finite length, so the last equality gives
length one with sole constituent $R$. Thus $\Theta_1(V)\cong R$.
\end{proof}
\appendix
\section{Laplace transforms on the positive cone}\label{sec:tube}

The Laplace transform used in Section~\ref{sec:free} turns
restriction to polynomial Gaussians into Taylor expansion.
For a triangular subgroup this gives a direct comparison of
the two cochain complexes with character coefficients.
We retain $\mathcal Q,C,A$ and $\Omega=C^\circ$ from
Section~\ref{sec:free}. Use the inner product
$\langle q,y\rangle=\operatorname{Re}\operatorname{tr}(qy)$,
extended complex bilinearly, and set
\[
 \mathcal T:=\Omega+i\mathcal Q,\qquad
 w(z):=1+\lVert z\rVert+\lVert(\operatorname{Re}z)^{-1}\rVert .
\]
Real parts are taken in the real form $\mathcal Q$. In the
Hermitian case this means the Hermitian part of a matrix.
Write $\mathcal H(\mathcal T)$ for the holomorphic functions
bounded by a constant times some power of $w$. This space is
closed under differentiation by Cauchy estimates on balls of
radius $c/w(z)$ for small fixed $c>0$. Put
$e_z(q)=\exp(-\langle z,q\rangle)$ as before.

\begin{lemma}\label{lem:tube}
The Laplace transform $T\mapsto[z\mapsto T(e_z)]$ identifies
$\mathcal S(C)'$ with $\mathcal H(\mathcal T)$ as vector spaces.
Under this identification restriction to the algebraic dual of
$Ae_I$ is Taylor expansion at the identity $I$.
\end{lemma}

\begin{proof}
The dual of $\mathcal S(C)$ consists of tempered distributions
supported in $C$. Indeed, such a distribution kills functions
flat on $C$ by localization and finite order on compact sets,
followed by approximation with compact cutoffs.

For $z=R+iY$ let $a$ be the smallest eigenvalue of $R$. Extend
$e_z$ from $C$ by multiplying the ambient exponential by
\[
 \zeta\left(\langle R,q\rangle
       -\tfrac a2\bigl(\sqrt{1+\lVert q\rVert^2}-1\bigr)\right),
\]
where $\zeta$ is smooth, zero below $-2$ and one above $-1$.
Use the Frobenius norm. On $C$ one has
$\langle R,q\rangle\geqslant a\lVert q\rVert$. On the support
of the cutoff the exponential is bounded by $e^2$ and, for
$\lVert q\rVert\geqslant2$, by
$e^2\exp(-a\lVert q\rVert/4)$. Thus all Schwartz seminorms
of the extension are polynomially bounded in $w(z)$.
For $\lVert\operatorname{Re}(z'-z)\rVert<a/8$ the same cutoff
still gives exponential decay for $e_{z'}$. Keeping it fixed
gives holomorphy in the Schwartz topology. Differentiation at $I$
gives the polynomial moments times $e_I$, with sign
$(-1)^j$ in order $j$.

Conversely, given $L\in\mathcal H(\mathcal T)$, take the inverse
Fourier transform $T_R$ of $Y\mapsto L(R+iY)$ with forward
kernel $\exp(-i\langle Y,q\rangle)$. It is bounded on tests by
a fixed Schwartz seminorm times a polynomial in
$1+\lVert R\rVert+\lVert R^{-1}\rVert$. The Cauchy--Riemann
equations give $\partial_H T_R=-\langle H,q\rangle T_R$.
Thus on compact tests $T=\exp(\langle R,q\rangle)T_R$ is
independent of $R$. At this stage $T$ is a distribution
on compactly supported tests. We check its support before
estimating its growth at infinity.

Near any point outside $C$ one has
$\langle H,q\rangle<-\epsilon$ for some $H>0$, by self-duality
of the cone. Take $R=I+tH$. On a compact set in this
neighborhood, each derivative of the exponential is bounded
by $e^{-\epsilon t}$ times a polynomial in $t$. This decay
dominates the polynomial bound on $T_R$. Letting $t\to\infty$
shows that $T$ vanishes there.

For tests supported in the ball of radius $B\geqslant1$
about zero, take $R=I/B$. The positive exponential and its
required derivatives are uniformly bounded on that ball, so
$T$ satisfies an estimate of fixed order with a bound
polynomial in $B$. Apply the estimate with $B=2^{j+1}$ after
multiplying a Schwartz function by a smooth cutoff supported
where $2^{j-1}\leqslant\lVert q\rVert\leqslant2^{j+1}$. Take
the cutoffs to be dilates of one function forming a partition
of unity outside the unit ball for $j\geqslant0$. A fixed
Schwartz seminorm with sufficiently many powers of
$1+\lVert q\rVert$ bounds the contribution of each such annulus
by a constant times $2^{-j}$. Summation proves temperedness.
Hence
$T_R=e_RT$ as tempered distributions, using the extension above.
Its Fourier transform is $T(e_{R+iY})$ by integrating first
against Schwartz functions of $Y$. Fourier inversion proves
both surjectivity and uniqueness.
\end{proof}

\subsection{A triangular frame}\label{sec:frame}

Write the upper minimal parabolic as $MB$, with $M$ the compact
diagonal group and $B$ the upper triangular subgroup with positive
real diagonal entries. Let $\mathfrak b$ be the complexified Lie
algebra of $B$. The action $(gf)(q)=f(g^{-1}q(g^{-1})^*)$ on
$\mathcal S(C)$ preserves $Ae_I$ infinitesimally.

\begin{lemma}\label{lem:frame}
For any character $\xi$ of $\mathfrak b$ factoring through the
diagonal, restriction induces a quasi-isomorphism
\[
 C^\bullet(\mathfrak b,\mathcal S(C)'\otimes\xi)
 \longrightarrow
 C^\bullet(\mathfrak b,(Ae_I)^*\otimes\xi).
\]
Each complex has one-dimensional cohomology in degree zero
and no other cohomology. Here $(Ae_I)^*$ is the full linear dual.
\end{lemma}

\begin{proof}
On Laplace transforms the untwisted dual action is
$L(z)\mapsto L(g^*zg)$. Its vector fields
\[
              \mathcal V_H(z)=H^*z+zH,\qquad H\in\operatorname{Lie}(B),
\]
extended complex linearly in $H$, give a holomorphic frame on
$\mathcal T$. Both the frame and its inverse have polynomial
growth in $w$. To see this, every leading block of $z$ has
positive Hermitian part, with inverse norm bounded by
$\lVert(\operatorname{Re}z)^{-1}\rVert$. Elimination gives
$z=l d u$ with $l,u$ lower and upper unitriangular and $d$
invertible diagonal. Schur complements give polynomial bounds
for the factors and their inverses.

In the symmetric case $l=u^t$ and the left infinitesimal matrix
is $H^t$. In the Hermitian case the two triangular matrices have
independent off-diagonal entries after complexification and the
same diagonal. Multiplying the vector field on the left by
$l^{-1}$ and on the right by $u^{-1}$ conjugates the two
infinitesimal matrices within these spaces. At $d$ the diagonal
entries of the field are $2d_i H_{ii}$, and each free off-diagonal
entry is multiplied by one pivot. This proves the frame assertion,
also for formal series at $I$.

Let $\Delta_j$ be the leading minor of order $j$. The logarithm
of $\Delta_j$ vanishing at $I$ has imaginary part bounded by
$j\pi/2$. Indeed, take the trace of the principal matrix logarithm
of the block, whose eigenvalues have positive real parts.
Both $\Delta_j$ and its inverse have polynomial growth. The derivatives
$\mathcal V_H\log\Delta_j=2\sum_{i\leqslant j}H_{ii}$
span the diagonal characters. Thus some product
$a(z)=\prod_j\Delta_j(z)^{s_j}$ satisfies $\mathcal V_H\log a=\xi(H)$,
and the argument bound gives $a,1/a\in\mathcal H(\mathcal T)$.

Multiplication by $a$ removes the twist. Via the frame the
differentials are now the holomorphic and formal de Rham
differentials, since the vector fields respect brackets.
By Lemma~\ref{lem:tube} the comparison is Taylor expansion.
The radial homotopy from $I$ preserves the growth condition.
Indeed $w(I+t(z-I))\leqslant C_0(1+w(z))$ for $0\leqslant t\leqslant1$
by the lower eigenvalue bound. On a form of positive degree $j$
integrate the contraction with $z-I$ at $I+t(z-I)$ against
$t^{j-1}\,dt$. The same integration term by term gives the
formal homotopy. On constants the comparison is the identity.
The minor powers and the homotopies respect $M$, which fixes $I$.
\end{proof}

\newcommand{\etalchar}[1]{$^{#1}$}
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}